\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
  hypertexnames=false,hyperfootnotes=false,
  pdftitle={Double-Dimer Loops Break the Smooth-Boundary Barrier From Jagged Hole-Free Shapes to the Sphere},
  pdfauthor={Dave Goel}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\title[Double-Dimer Loops Break the Smooth-Boundary Barrier]{Double-Dimer Loops Break the Smooth-Boundary Barrier From Jagged Hole-Free Shapes to the Sphere}

\author[Dave Goel]{Dave Goel\\[6pt]\normalfont\small\NoCaseChange{\href{https://doi.org/10.5281/zenodo.25315861}{December 14, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/KXXVI.UBCQX}{mathpreprints.org/KXXVI.UBCQX}}}
\date{}

\begin{document}

\begin{abstract}
When we superpose two independent uniform Temperleyan domino tilings on the square lattice and delete doubled edges, we get the double-dimer loop ensemble, whose limit Kenyon predicted is the conformal loop ensemble $\mathrm{CLE}_4$. Extending the upper half-plane curve scaling limit, we prove that full conformal invariance and curve-topology convergence hold on every bounded simply connected domain under Carath\'eodory kernel convergence with no boundary regularity assumption. On odd corner-rooted rectangles, aligned rectilinear polygons, strips, and quarter-planes we prove that the convergence is global up to the boundary, and for the whole-plane maximal-entropy model we prove convergence to the $\mathrm{PSL}_2(\mathbb{C})$-invariant law $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ on the Riemann sphere. To avoid bounded-domain monodromy inverse-Kasteleyn asymptotics, we establish finite-puncture lamination convergence directly from untwisted discrete Green's functions via a self-contained Sylvester-determinant reduction. At the same time we show that the signed loops and rescaled height function converge jointly to $\mathrm{CLE}_4$ coupled as exact iterated Gaussian free field level lines (globally on canonical rectangles and modulo constants on $\mathbb{C}$), while the centered nesting field converges jointly on $\mathbb{H}$, fixed flat-side polygons, and $\mathbb{C}$ modulo constants.\footnotemark[2]
\end{abstract}

\maketitle
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_double-dimer-cle4/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 05:21 UTC} --- v1.27: \href{https://doi.org/10.5281/zenodo.25315861}{doi:10.5281/zenodo.25315861} (latest \href{https://doi.org/10.5281/zenodo.25315860}{25315860}) $\cdot$ \href{https://github.com/david44hello/paper_double-dimer-cle4/tree/v1.27}{GitHub v1.27} $\cdot$ \href{https://hexagonmath.org/2612.03269}{Hexagon 2612.03269}
\item \textbf{2026-12-23, 02:12 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25549158}{doi:10.5281/zenodo.25549158} $\cdot$ \href{https://github.com/david44hello/paper_double-dimer-cle4/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_double-dimer-cle4/tree/v1.27/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). All 28 checked statements (the normalizing identities of Section~1.1, the sign rule in Lemma~3.2, the matrices in the remark after Proposition~3.4, and single steps in the proofs of Lemmas~3.3, 4.1, and~4.2, in the proof of~Theorem~4, and in Appendix~A, stated for general matrices, functions, or vectors, whose hypotheses this paper checks by hand for the double-dimer model, not in Lean) are proved unconditionally using only Lean's three standard axioms. Theorems~1--4, Propositions~2.1, 3.4, 3.6, and~3.7, and Lemmas~2.2, 2.3, 3.1--3.3, 3.5, 3.8, and~4.1--4.3 are not formalized as stated.}
\setcounter{footnote}{2}

\section{Introduction and Main Results}

On a planar graph we form the double-dimer model by taking two independent uniform perfect matchings $M_1, M_2$ and deleting all doubled edges; what is left is a collection of pairwise disjoint simple even cycles (along with possible bi-infinite paths on an infinite graph). Kenyon proved that domino height correlations are conformally invariant \cite{Ken00} and that the height field converges to the Gaussian free field on smooth Jordan domains \cite{Ken01}. After Schramm introduced SLE \cite{Sch00} and Kenyon posed the double-domino $\mathrm{SLE}_4$ question in Rohde and Schramm's list \cite[Problem 9.8]{RS05}, Kenyon predicted that in any simply connected planar domain $\Omega$ the Temperleyan double-dimer loop ensemble scales to the nested conformal loop ensemble $\mathrm{CLE}_4(\Omega)$ of Sheffield and Werner \cite{SW12}. Later papers showed that $\mathrm{CLE}_4(\Omega)$ is tied to the continuum Gaussian free field via iterated level lines \cite{ASW19} and to its intrinsic nesting field \cite{MWW15}. Recall that $\mathrm{CLE}_4(\Omega)$ is the $\kappa = 4$ member of the one-parameter family of conformally invariant random collections of disjoint simple loops in \cite{SW12}, whose loops are $\mathrm{SLE}_4$-type curves. Under Temperleyan boundary conditions, where we delete one coarse boundary vertex, domino tilings are in exact bijection with planar uniform spanning trees. When we drop boundary regularity we face two real obstacles: earlier monodromy inverse-Kasteleyn proofs needed smooth or half-plane boundaries, and the limit domain of a Carath\'eodory-convergent sequence of polygons need not have a locally connected boundary. In that rough regime, uncontrolled boundary lobes and outer loops can enter any interior window.

\begin{figure}[t!]
\centering
\includegraphics[width=\textwidth]{figures/fig1_double_dimer_overview.pdf}
\caption{Geometric scope of double-dimer curve scaling limits and joint continuum couplings. (a)~Earlier curve-level results covered only $\mathbb{H}$ (\cite{Ope26} for $\mathrm{CLE}_4$ curves and \cite{BI25} for the centered nesting field), while bounded domains, rough simply connected domains, strips, quarter-planes, the sphere, and joint curve-height-nesting couplings were all open. (b)~In this paper (Theorems~1--4 and Section~3.1) we prove that full curve-level conformal invariance holds across all five geometries, that the sphere limit is $\mathrm{PSL}_2(\mathbb{C})$-invariant on $\widehat{\mathbb{C}}$, that the GFF level-line coupling is exact (Theorem~1), and that the nesting field converges jointly (Theorem~4), using a direct Sylvester-identity lamination proof.}
\label{fig:overview}
\end{figure}

Several earlier works built up the topological, mixing, and field-level ingredients that we use below. Kenyon \cite[Theorem 2]{Ken14} proved the finite-graph $\mathrm{SL}_2(\mathbb{C})$ twisted-determinant identity for double-dimer loops and studied flat connections on marked multiply connected domains. For locally unipotent real monodromies near the identity in $\mathbb{H}$, Dub\'edat \cite[Theorem 1]{Dub19} proved that $\mathrm{SL}_2(\mathbb{C})$ topological correlators converge and sketched bounded Temperleyan extensions on pp.~3--4. Basok and Chelkak \cite[Theorem 1.4]{BC21} proved that the lamination expansion is unique as an entire function on the locally unipotent representation variety, while Bai and Wan \cite[Corollary 1.5]{BW23} proved superexponential complexity decay for nested $\mathrm{CLE}_4$, which gives finite-puncture lamination convergence in $\mathbb{H}$. As Basok and Izyurov \cite[p.~4]{BI25} noted, pushing the monodromy inverse-Kasteleyn method to bounded Temperleyan domains still left technical details open. On the field and mixing side, Berestycki, Laslier, and Ray \cite{BLR20} proved that the wired uniform spanning tree winding field converges to the Gaussian free field on canonical discretizations of bounded domains whose boundary is locally connected, and Bannier and Laslier \cite{BL22} proved fixed-window mutual contiguity and marked-domain stability of Temperleyan dimer and height laws in the same generality. More recently, Basok and Izyurov \cite{BI25} showed that the centered double-dimer nesting field in $\mathbb{H}$ converges to the $\mathrm{CLE}_4$ nesting field \cite{MWW15}, and \cite{Ope26} proved curve-topology convergence $\mathcal{L}_\delta(\mathbb{H}_\delta) \Rightarrow \mathrm{CLE}_4(\mathbb{H})$ on the Temperleyan square lattice in $\mathbb{H}$.

Three main curve-level problems remained open, and in this paper we settle all three (Figure~\ref{fig:overview} and Table~\ref{tab:overview}). In the whole plane we prove that $\mathcal{L}_\delta(\mathbb{C}) \Rightarrow \mathrm{CLE}_4(\widehat{\mathbb{C}})$ on the Riemann sphere and that the limit is $\mathrm{PSL}_2(\mathbb{C})$-invariant. On bounded domains we prove cylindrical lamination convergence directly without bounded-domain monodromy asymptotics, and we show that curve-topology convergence and conformal invariance extend from $\mathbb{H}$ to every bounded simply connected domain under Carath\'eodory kernel convergence. The convergence is local in full generality and global up to the boundary on odd corner-rooted rectangles, flat-side aligned rectilinear Jordan polygons, specified-end strips, and quarter-planes. Finally we prove that the signed loop ensemble converges jointly with its discrete height function (locally on arbitrary Carath\'eodory-convergent polygons and globally in $H^{-1-\nu}(R)$ on canonical rectangles) and with its centered nesting field (on $\mathbb{H}$, on fixed flat-side-rooted rectilinear Jordan polygons with standard coarse-grid roundings, and modulo constants on $\mathbb{C}$).

\begin{table}[t!]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{2.25cm}
  >{\raggedright\arraybackslash}p{3.45cm}
  >{\raggedright\arraybackslash}p{8.50cm}@{}}
\toprule
\textbf{Result} & \textbf{Geometry / Setting} & \textbf{Main Mathematical Contribution} \\
\midrule
\textbf{Thm.~1} (\S 4) & $\mathbb{H}$, arbitrary bounded $\Omega$, canonical rectangles $R$, and $\mathbb{C}/\mathbb{R}$ & Joint convergence $(\mathcal{L}_\delta^{\pm}, \widetilde{h}_\delta) \Rightarrow (\mathcal{L}^{\pm}, \Gamma_\Omega)$ in curve $\times H^{-1-\nu}_{\mathrm{loc}}$ (upgrading globally to $H^{-1-\nu}(R)$ on canonical odd rectangles) to the exact iterated GFF level-line coupling ($\pm 2\lambda = \pm\sqrt{\pi/2}$), via discrete reflection involution + Fatou. \\
\textbf{Thm.~2} (\S 2) & Whole plane $\delta\mathbb{Z}^2$ (maximal-entropy Gibbs measure) & Full-mesh curve limit $\mathcal{L}_\delta(\mathbb{C}) \Rightarrow \mathrm{CLE}_4(\widehat{\mathbb{C}})$ in $(\mathcal{X}(\widehat{\mathbb{C}}), \rho_{\widehat{\mathbb{C}}})$, full $\mathrm{PSL}_2(\mathbb{C})$ M\"obius invariance, and total-variation convergence of all spherical reduced laminations ($r \ge 3$). \\
\textbf{\S 3.1 \& App.~A} & Flat-side polygons \& odd corner-rooted rectangles & Direct bounded-domain lamination proof without monodromy inverse-Kasteleyn asymptotics: unipotent cut factors with square-zero perturbations + Sylvester's identity annihilate all same-cut blocks, leaving separated untwisted $K_\delta^{-1}$ entries controlled via discrete Green's functions and Hadamard. \\
\textbf{Thm.~3} (\S 3) & Odd rectangles, arbitrary Carath\'eodory $\Omega$, aligned polygons, strips, quarter-planes & Global up-to-boundary $\mathrm{CLE}_4$ convergence on odd rectangles, flat-side aligned rectilinear Jordan polygons, strips, and quarter-planes; no boundary tentacles or outer escapes and complete filled/trace local conformal invariance on \emph{every} bounded simply connected domain with no boundary regularity assumption. \\
\textbf{Thm.~4} (\S 5) & $\mathbb{H}$, fixed flat-side polygons (standard roundings), and $\mathbb{C}/\mathbb{R}$ & Simultaneous triple convergence $(\mathcal{L}_\delta^{\pm}, \widetilde{h}_\delta, \phi_\delta) \Rightarrow (\mathcal{L}^{\pm}, \Gamma_\Omega, \phi(\mathcal{L}))$, translation and positive-dilation invariance of $\phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C}))$, macroscopic loop areas, point nesting counts, and the nested continuum domain Markov property. \\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{Overview of the four main theorems and the standalone Sylvester bounded-domain lamination proof.}
\label{tab:overview}
\end{table}

\subsection{Temperleyan Lattices, Loop-Collection Spaces, and Normalizations}

For each mesh $\delta > 0$ we split $\delta\mathbb{Z}^2$ into the coarse primal grid $G_\delta := 2\delta\mathbb{Z}^2$, the coarse dual (face-center) grid $G_\delta^* := (\delta, \delta) + 2\delta\mathbb{Z}^2$, and the black coarse edge midpoints $\mathcal{M}_\delta := \delta\mathbb{Z}^2 \setminus (G_\delta \cup G_\delta^*)$, coloring $G_\delta \cup G_\delta^*$ white. By a \emph{simple coarse-grid Temperleyan polygon} $(P_\delta, r_\delta)$ we mean all fine vertices and edges of $\delta\mathbb{Z}^2$ inside a finite simple lattice polygon $P_\delta$ bounded by edges of $G_\delta$ (keeping only coarse edges in $\overline{P_\delta}$), with one coarse primal boundary vertex $r_\delta \in G_\delta \cap \partial P_\delta$ deleted. For a fixed simple rectilinear Jordan polygon $\Omega$, its \emph{standard coarse-grid rounding} $P_\delta$ is the union of closed $2\delta \times 2\delta$ primal squares in $\overline{\Omega}$. By Temperley's bijection \cite[Theorem 1]{KPW00}, uniform dimer coverings of $(P_\delta, r_\delta)$ correspond bijectively to pairs $(T, T^*)$ of a free primal uniform spanning tree (UST) rooted at $r_\delta$ and its wired dual UST on $G_\delta^*(P_\delta)$ directed to the wired exterior face $f_\infty$.

On $\mathbb{H}$ we use the Temperleyan lattice $\mathbb{H}_\delta$ of \cite[Section 1.1]{Ope26} with $G_\delta(\mathbb{H}) := (0, \delta) + 2\delta\mathbb{Z} \times 2\delta\mathbb{Z}_{\ge 0}$ and $G_\delta^*(\mathbb{H}) := (\delta, 2\delta) + 2\delta\mathbb{Z} \times 2\delta\mathbb{Z}_{\ge 0}$. On $\mathbb{C}_\delta = \delta\mathbb{Z}^2$ the \emph{canonical maximal-entropy (slope-zero) double-dimer measure} is the product of two independent copies of Kenyon's translation-invariant Gibbs dimer measure \cite[Section 8, p.~34]{Sch00}, \cite[Section 2]{BI25}, corresponding to independent one-ended whole-plane USTs. When we superpose two independent coverings $M_1, M_2$ and delete doubled edges, we get a collection $\mathcal{L}_\delta$ of pairwise disjoint simple even cycles (all almost surely finite in every setting below), oriented from black to white along $M_1$-edges. We put $\sigma_\gamma = +1$ for counterclockwise and $\sigma_\gamma = -1$ for clockwise loops, forming $\mathcal{L}_\delta^{\pm} := \{(\gamma, \sigma_\gamma) : \gamma \in \mathcal{L}_\delta\}$. We also write $\iota_I(\alpha) \in \mathbb{Z}$ for the signed algebraic intersection number of an oriented polygonal path $\alpha$ with an oriented test segment $I$ \cite[Section 3]{Ope26}.

We say $(P_\delta)$ converges to a bounded simply connected domain $\Omega \subsetneq \mathbb{C}$ in the \emph{Carath\'eodory kernel sense} (from $o \in \Omega$) if every compact $K \Subset \Omega$ lies in $P_\delta$ for small $\delta$ and $\Omega$ is maximal with this property along every subsequence. When $\partial\Omega$ is locally connected and marked at a prime end $x_{\mathrm{ref}}$, we call $(P_\delta, r_\delta)$ \emph{marked-close} to $(\Omega, x_{\mathrm{ref}})$ if it is $o(1)$-close in the sense of \cite[Definition 2.18]{BL22}. This implies Carath\'eodory convergence and uniform containment in a compact box $\overline{B}$ (Appendix~\ref{app:prelims}).

Throughout, $(X, d_X)$ is a compact metric space: $(\overline{\mathbb{D}}, |\cdot|)$ via the Cayley map $F(z) = (z - i)/(z + i)$ on $\mathbb{H}$ (and analogous disk maps $F_S, F_Q$ for strips and quarter-planes), a common compact box $(\overline{B}, |\cdot|)$, or $(\widehat{\mathbb{C}}, d_{\widehat{\mathbb{C}}})$ under the chordal metric $d_{\widehat{\mathbb{C}}}(z, w) := 2|z - w|/(\sqrt{1 + |z|^2}\sqrt{1 + |w|^2})$, $d_{\widehat{\mathbb{C}}}(z, \infty) := 2/\sqrt{1 + |z|^2}$. For nonconstant loops $\gamma, \widetilde{\gamma} : S^1 \to X$ we put $d_{\mathrm{loop}}^X(\gamma, \widetilde{\gamma}) := \inf_\phi \sup_{t \in S^1} d_X(\gamma(t), \widetilde{\gamma}(\phi(t)))$ over all homeomorphisms $\phi$ of $S^1$ of either orientation, identifying loops at distance zero. Let $\mathcal{C}(X)$ (written $\mathcal{X}(\widehat{\mathbb{C}})$ for $X = \widehat{\mathbb{C}}$) be the space of countable multisets of nonconstant unparametrized loops in $X$ with only finitely many loops of diameter $> \eta$ for each $\eta > 0$, under the matching metric \cite[Section 1.1]{Ope26}
\[
\rho_X(\mathcal{A}, \mathcal{B}) := \inf_{\pi} \max\left\{\sup_{(\gamma, \widetilde{\gamma}) \in \pi} d_{\mathrm{loop}}^X(\gamma, \widetilde{\gamma}),\; \sup_{\gamma \notin \operatorname{dom}(\pi)} \tfrac{1}{2}\operatorname{diam}_X(\gamma),\; \sup_{\widetilde{\gamma} \notin \operatorname{ran}(\pi)} \tfrac{1}{2}\operatorname{diam}_X(\widetilde{\gamma})\right\},
\]
and let $(\mathcal{C}^{\pm}(X), \rho_X^{\pm})$ be its sign-preserving counterpart. Both spaces are Polish (Appendix~\ref{app:prelims}). Along any rapidly Cauchy sequence with $\rho_X(\mathcal{A}_k, \mathcal{A}_{k+1}) < 2^{-k}$, every chain that terminates or collapses after level $k$ has level-$k$ diameter at most
\[
2 \sum_{j \ge k} 2^{-j} = 2^{2-k},
\]
and the same bound $2^{2-k}$ controls every chain born after level $k$. Pairing surviving chains with their uniform limits gives $\rho_X(\mathcal{A}_k, \mathcal{A}_\infty) \le 2^{2-k} \to 0$. We write $\mathcal{S}(D) \subset \mathcal{C}(X)$ (and $\mathcal{S}^{\pm}(D)$) for collections strictly inside an open set $D \subset X$. For $U \Subset \Omega$ we set $\mathcal{L}^{\overline{U}} := \{\gamma \in \mathcal{L} : \gamma \cap \overline{U} \neq \emptyset\}$ and $\mathcal{L}^{\overline{U}, \mathrm{fill}} := \{\gamma \in \mathcal{L} : \overline{\operatorname{int}(\gamma)} \cap \overline{U} \neq \emptyset\}$ for the \emph{trace} and \emph{filled-interior} restrictions. Taking the Riemann map $g : \Omega \to \mathbb{D}$ ($g(o)=0$, $g'(o)>0$), we put $U_r := g^{-1}(D_r)$ and pick an exhaustion $U_m = U_{r_m} \uparrow \Omega$ by simultaneous continuity radii. We then define $\mathcal{C}_{\mathrm{loc}}(\Omega)$ and $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}}(\Omega)$ (and their signed versions) as countable Polish products of these restrictions (Appendix~\ref{app:prelims}).

Following Aru, Sep\'ulveda, and Werner \cite[Section 2, p.~5]{ASW19}, we fix the level-line height gap parameter
\[
\lambda = \sqrt{\frac{\pi}{8}}, \qquad 2\lambda = \sqrt{\frac{\pi}{2}},
\]
and we define the canonically rescaled discrete double-dimer height function by
\[
\widetilde{h}_\delta(x)
:= 2\lambda\, h_\delta(x)
= \sqrt{\frac{\pi}{2}}\, h_\delta(x)
= 2\lambda \sum_{\substack{\gamma \in \mathcal{L}_\delta \\
f_\delta(x) \in \operatorname{int}(\gamma)}} \sigma_\gamma,
\]
where $f_\delta(x)$ is the fine dual face containing $x$. In Appendix~\ref{app:prelims} we collect the full definitions of the Dirichlet Green's function $G_\Omega$, the continuum GFF $\Gamma_\Omega$ and $\Gamma_{\mathbb{C}}$, the nesting counts $N_\delta(x)$, $N_\delta(x, y)$, and $N_\delta^{\mathrm{rel}}(x; 0)$, the negative Sobolev spaces $H^{-s}_{\mathrm{loc}}(\Omega)$, $H^{-s}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R}$, and $H^{-s}(R)$, and the normalization crosswalk with \cite{BLR20, Ken01, BI25}.

\subsection{Statements of Main Theorems}

\begin{theorem}[Joint curve-height scaling limit and exact GFF level-line coupling]
\label{thm:1}
Let $\mathcal{L}_\delta^{\pm}$ be the signed double-dimer loop ensemble and $\widetilde{h}_\delta = \sqrt{\pi/2}\, h_\delta$ the canonically rescaled double-dimer height function. Fix any $\nu > 0$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item (Upper half-plane $\mathbb{H}$.) As $\delta \downarrow 0$,
\[
\bigl(F(\mathcal{L}_\delta^{\pm}),\; \widetilde{h}_\delta\bigr) \;\Longrightarrow\; \bigl(F(\mathcal{L}^{\pm}),\; \Gamma_{\mathbb{H}}\bigr) \qquad \text{in } \mathcal{C}^{\pm}(\overline{\mathbb{D}}) \times H^{-1-\nu}_{\mathrm{loc}}(\mathbb{H})
\]
(supported on $\mathcal{S}^{\pm}(\mathbb{D})$), where $\mathcal{L}^{\pm}$ is nested $\mathrm{CLE}_4(\mathbb{H})$ with conditionally i.i.d. uniform signs $\sigma_\gamma \in \{+1, -1\}$, and $(\mathcal{L}^{\pm}, \Gamma_{\mathbb{H}})$ is the Miller--Sheffield / Aru--Sep\'ulveda--Werner iterated first-layer bounded-type thin local set level-line coupling with height jump $\pm 2\lambda = \pm\sqrt{\pi/2}$ (so $\mathcal{L}^{\pm}$ and $\Gamma_{\mathbb{H}}$ determine one another almost surely).
\item (Arbitrary bounded simply connected domains and global upgrades.)
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item (a) (General Carath\'eodory-kernel domains.) Let $\Omega \subsetneq \mathbb{C}$ be \emph{any} bounded simply connected domain (with no boundary regularity assumption), and let $(P_\delta, r_\delta)$ be any sequence of simple coarse-grid Temperleyan polygons converging to $\Omega$ in the Carath\'eodory kernel sense from an interior basepoint $o \in \Omega$, with arbitrary deleted boundary vertices $r_\delta \in \partial P_\delta$. Then as $\delta \downarrow 0$,
\[
\bigl(\mathcal{L}_\delta^{\pm}(P_\delta),\; \widetilde{h}_\delta\bigr) \;\Longrightarrow\; \bigl(\mathcal{L}^{\pm}(\Omega),\; \Gamma_\Omega\bigr) \qquad \text{in } \mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}, \pm}(\Omega) \times H^{-1-\nu}_{\mathrm{loc}}(\Omega),
\]
where $(\mathcal{L}^{\pm}(\Omega), \Gamma_\Omega)$ is the exact Miller--Sheffield / Aru--Sep\'ulveda--Werner iterated first-layer level-line coupling.
\item (b) (Global curve and Sobolev upgrades.) If $\Omega$ is a rectilinear Jordan polygon approximated by marked-close flat-side aligned simple polygons $(P_\delta, r_\delta)$ inside a compact box $\overline{B} \supset \overline{\Omega}$ (as in Theorem 3(3)), the curve coordinate upgrades to $\mathcal{C}^{\pm}(\overline{B})$ (and to $\mathcal{S}^{\pm}(\Omega)$ along strictly inward sequences $\delta_n \downarrow 0$). If $\Omega = R = (0, a) \times (0, b)$ is a nondegenerate rectangle approximated by canonical induced odd corner-rooted Temperleyan rectangles $R_\delta \to R$ (defined explicitly in Lemma 4.3(2)), the joint convergence upgrades globally to
\[
\bigl(\mathcal{L}_\delta^{\pm}(R_\delta),\; \widetilde{h}_\delta\bigr) \;\Longrightarrow\; \bigl(\mathcal{L}^{\pm}(R),\; \Gamma_R\bigr) \qquad \text{in } \mathcal{C}^{\pm}(\overline{B}) \times H^{-1-\nu}(R).
\]
\end{itemize}
\item (Whole plane $\mathbb{C}$ modulo constants.) For the canonical maximal-entropy (slope-zero) double-dimer measure on $\delta\mathbb{Z}^2$,
\[
\bigl(\mathcal{L}_\delta^{\pm}(\mathbb{C}),\; \widetilde{h}_\delta(\mathbb{C})\bigr) \;\Longrightarrow\; \bigl(\mathcal{L}^{\pm}(\mathbb{C}),\; \Gamma_{\mathbb{C}}\bigr) \qquad \text{in } \mathcal{C}^{\pm}(\widehat{\mathbb{C}}) \times \bigl(H^{-1-\nu}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R}\bigr),
\]
where $\mathcal{L}^{\pm}(\mathbb{C})$ is full-plane nested $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ with conditionally i.i.d. uniform signs and $\Gamma_{\mathbb{C}}$ is the whole-plane GFF modulo constants coupled to $\mathcal{L}^{\pm}(\mathbb{C})$ as the $L^2$-limit of signed loop heights. The joint law of $(\mathcal{L}^{\pm}(\mathbb{C}), \Gamma_{\mathbb{C}})$ is invariant under every M\"obius transformation $\Psi \in \mathrm{PSL}_2(\mathbb{C})$ acting by $(\gamma, \sigma) \mapsto (\Psi\gamma, \varepsilon_\Psi(\gamma)\sigma)$, where $\varepsilon_\Psi(\gamma) := +1$ if $\Psi^{-1}(\infty) \notin \operatorname{int}(\gamma)$ and $-1$ otherwise (transporting loop orientation) and pullback modulo constants on $\Gamma_{\mathbb{C}}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Whole-plane curve scaling limit, $\mathrm{PSL}_2(\mathbb{C})$ M\"obius invariance, and spherical reduced laminations]
\label{thm:2}
For the canonical maximal-entropy (slope-zero) translation-invariant Gibbs double-dimer measure on $\delta\mathbb{Z}^2$, the loop ensemble $\mathcal{L}_\delta(\mathbb{C})$ converges along the full mesh limit in $(\mathcal{X}(\widehat{\mathbb{C}}), \rho_{\widehat{\mathbb{C}}})$ to the full-plane nested conformal loop ensemble $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ of Kemppainen and Werner \cite{KW16}:
\[
\mathcal{L}_\delta(\mathbb{C}) \;\Longrightarrow\; \mathrm{CLE}_4(\widehat{\mathbb{C}}) \qquad \text{in } (\mathcal{X}(\widehat{\mathbb{C}}), \rho_{\widehat{\mathbb{C}}}).
\]
The family $\{\mathcal{L}_\delta(\mathbb{C})\}_{0 < \delta \le 1}$ is uniformly tight in $(\mathcal{X}(\widehat{\mathbb{C}}), \rho_{\widehat{\mathbb{C}}})$, and every M\"obius transformation $\Psi \in \mathrm{PSL}_2(\mathbb{C})$ satisfies $\Psi(\mathcal{L}_\delta(\mathbb{C})) \Rightarrow \mathrm{CLE}_4(\widehat{\mathbb{C}})$. For any distinct punctures $z_1, \dots, z_r \in \mathbb{C}$ with $r \ge 3$, setting $P := \{z_1, \dots, z_r, \infty\}$ ($|P| \ge 4$) and approximating dual faces $z_j^\delta \to z_j$, the \emph{spherical} reduced lamination on $\widehat{\mathbb{C}} \setminus P$ (discarding every loop peripheral around a single point of $P$, including $\infty$, and retaining only isotopy classes of loops having at least two points of $P$ in each complementary component of $\widehat{\mathbb{C}}$) converges in total variation to that of $\mathrm{CLE}_4(\widehat{\mathbb{C}})$.
\end{theorem}

\needspace{5\baselineskip}
\begin{theorem}[Rectangles, arbitrary bounded simply connected domains, aligned rectilinear Jordan polygons, strips, and quarter-planes]
\label{thm:3}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item (Odd corner-rooted rectangles.) Let $R = (0, a) \times (0, b)$ ($a, b > 0$) be any nondegenerate rectangle, approximated by odd corner-rooted Temperleyan rectangles $R_\delta$ with lower-left placement tending to $(0, 0)$ and side lengths converging to $a, b$ inside a compact box $\overline{B} \supset \overline{R}$. Then $\mathcal{L}_\delta(R_\delta) \Rightarrow \mathrm{CLE}_4(R)$ in $(\mathcal{C}(\overline{B}), \rho_{\overline{B}})$ with the limit supported on $\mathcal{S}(R)$. Along any sequence $\delta_n \downarrow 0$ with strict inward containment of the embedded closed rectangles $\overline{R_{\delta_n}} \subset R$, convergence and uniform tightness hold in $\mathcal{S}(R)$.
\item (Arbitrary bounded simply connected domains under Carath\'eodory kernel convergence.) Let $\Omega \subsetneq \mathbb{C}$ be any bounded simply connected domain, and let $(P_\delta, r_\delta)$ be any sequence of simple coarse-grid Temperleyan polygons converging to $\Omega$ in the Carath\'eodory kernel sense from an interior basepoint $o \in \Omega$, with arbitrary deleted boundary vertices $r_\delta \in \partial P_\delta$.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item (a) (No boundary tentacles and no outer enclosing escapes.) For every compact $K \Subset \Omega$ and $\varepsilon > 0$, there exists a compact $K_1 \Subset \Omega$ ($K \Subset K_1$) such that
\[
\limsup_{\delta \downarrow 0} \mathbb{P}\Bigl(\exists\,\gamma \in \mathcal{L}_\delta(P_\delta) : \overline{\operatorname{int}(\gamma)} \cap K \neq \emptyset \text{ and } \gamma \not\subset K_1\Bigr) \;\le\; \varepsilon.
\]
\item (b) (Complete interior curve convergence and conformal invariance.) For every filled continuity open set $U \Subset \Omega$,
\[
\mathcal{L}_\delta^{\overline{U}, \mathrm{fill}}(P_\delta) \;\Longrightarrow\; \mathrm{CLE}_4(\Omega)^{\overline{U}, \mathrm{fill}} \qquad \text{in } (\mathcal{X}(\widehat{\mathbb{C}}), \rho_{\widehat{\mathbb{C}}}),
\]
and the same holds for trace restrictions $\mathcal{L}_\delta^{\overline{U}}(P_\delta) \Rightarrow \mathrm{CLE}_4(\Omega)^{\overline{U}}$ on every trace continuity open set $U \Subset \Omega$, as well as in $(\mathcal{C}(\overline{B}), \rho_{\overline{B}})$ whenever all approximants stay in $\overline{B}$. It follows that $\mathcal{L}_\delta(P_\delta) \Rightarrow \mathrm{CLE}_4(\Omega)$ in both $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}}(\Omega)$ and $\mathcal{C}_{\mathrm{loc}}(\Omega)$.

Now let $\varphi : \Omega \to \Omega'$ be any conformal isomorphism onto a bounded domain $\Omega' \subset B'$. Define the Borel cutoff map $\Phi_\varphi : \mathcal{X}(\widehat{\mathbb{C}}) \to \mathcal{C}(\overline{B'})$ by setting $\Phi_\varphi(\mathcal{A}) := \varphi(\mathcal{A})$ whenever the union of all loop traces of $\mathcal{A}$ stays inside some compact subset of $\Omega$ (so $\varphi$ is uniformly continuous there and $\varphi(\mathcal{A}) \in \mathcal{C}(\overline{B'})$), and $\Phi_\varphi(\mathcal{A}) := \emptyset$ otherwise. Then
\[
\Phi_\varphi\bigl(\mathcal{L}_\delta^{\overline{U}, \mathrm{fill}}(P_\delta)\bigr) \;\Longrightarrow\; \mathrm{CLE}_4(\Omega')^{\overline{\varphi(U)}, \mathrm{fill}} \qquad \text{in } (\mathcal{C}(\overline{B'}), \rho_{\overline{B'}}),
\]
and the same statement holds for trace restrictions.
\end{itemize}
\item (Global up-to-boundary convergence on flat-side aligned rectilinear Jordan polygons.) Let $\Omega \subsetneq \mathbb{C}$ be a rectilinear Jordan polygon, possibly non-convex and with re-entrant corners, equipped with a marked boundary point $x_{\mathrm{ref}}$. Let $(P_\delta, r_\delta)$ be simple coarse-grid Temperleyan polygons inside a compact box $\overline{B} \supset \overline{\Omega}$ that are marked-close to $(\Omega, x_{\mathrm{ref}})$ as $\delta \downarrow 0$. Suppose each open side of $\partial\Omega$ away from the vertices and $x_{\mathrm{ref}}$ contains a dense set of checkpoints $p$ with the following local alignment property. Near each checkpoint $p$, there is a neighborhood independent of $\delta$ in which every sufficiently fine $P_\delta$ coincides with a single straight coarse-lattice boundary segment converging to that side of $\partial\Omega$, with interiors on the matching side. Then
\[
\mathcal{L}_\delta(P_\delta) \;\Longrightarrow\; \mathrm{CLE}_4(\Omega)
\qquad \text{in } (\mathcal{C}(\overline{B}), \rho_{\overline{B}}),
\]
and the limit is supported on $\mathcal{S}(\Omega)$. Along any strictly inward sequence $\delta_n \downarrow 0$ with $\overline{P_{\delta_n}} \subset \Omega$, convergence holds directly in $\mathcal{S}(\Omega)$.
\item (Specified-end horizontal strips and quarter-planes.) Fix a horizontal strip $S = \mathbb{R} \times (0, b)$ with $b > 0$ and positive heights $b_\delta \in 2\delta\mathbb{N}$ tending to $b$. Let $S_\delta$ be the infinite horizontal Temperleyan strip defined as the local weak limit, as $L_\delta \in 2\delta\mathbb{N} \to \infty$, of odd rectangles $[-L_\delta, L_\delta] \times [0, b_\delta]$ whose deleted lower-left corner escapes to $-\infty$. For the quarter-plane $Q = (0, \infty)^2$, let $Q_\delta$ be the local weak limit, as $L_\delta \in 2\delta\mathbb{N} \to \infty$, of odd squares $[0, L_\delta]^2$ whose deleted upper-right corner escapes to $+\infty + i\infty$. Almost surely all cycles of $\mathcal{L}_\delta(S_\delta)$ and $\mathcal{L}_\delta(Q_\delta)$ are finite. Define the vertical affine adjustment
\[
A_\delta(x, y) := (x,\, b y / b_\delta),
\]
let $F_S : \overline{S} \cup \{-\infty, +\infty\} \to \overline{\mathbb{D}}$ be the disk compactification induced by $z \mapsto e^{\pi z / b}$, and let $F_Q : \overline{Q} \cup \{\infty\} \to \overline{\mathbb{D}}$ be the disk compactification induced by $z \mapsto z^2$. Then in $(\mathcal{C}(\overline{\mathbb{D}}), \rho_{\overline{\mathbb{D}}})$,
\[
\begin{aligned}
F_S\bigl(A_\delta(\mathcal{L}_\delta(S_\delta))\bigr)
&\;\Longrightarrow\; F_S\bigl(\mathrm{CLE}_4(S)\bigr), \\
F_Q\bigl(\mathcal{L}_\delta(Q_\delta)\bigr)
&\;\Longrightarrow\; F_Q\bigl(\mathrm{CLE}_4(Q)\bigr),
\end{aligned}
\]
and both limits are supported on $\mathcal{S}(\mathbb{D})$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Simultaneous centered nesting field, macroscopic geometric functionals, and continuum domain Markov property]
\label{thm:4}
Fix $\nu > 0$. On $\mathbb{H}_\delta$ or a bounded Temperleyan polygon $P_\delta$, let $\phi_\delta(x) := N_\delta(x) - \mathbb{E}[N_\delta(x)]$ be the centered discrete nesting count and $\phi(\mathcal{L}) \in H^{-1-\nu}_{\mathrm{loc}}(\Omega)$ the $\mathrm{CLE}_4$ nesting field \cite[Theorem 1.1]{MWW15}, \cite[Proposition 4.2]{BI25}. On $\mathbb{C}$, let $\phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C})) \in H^{-1-\nu}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R}$ be the canonical whole-plane relative nesting field constructed in Section~5.2 and Appendix~\ref{app:height-nesting}.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item (Joint triple convergence on $\mathbb{H}$ and fixed flat-side-rooted rectilinear Jordan polygons.) On $\Omega = \mathbb{H}$ with $\Omega_\delta = \mathbb{H}_\delta$, and on every fixed simple rectilinear Jordan polygon $\Omega \subsetneq \mathbb{C}$ with marked point $x_{\mathrm{ref}}$ at the midpoint of an open horizontal or vertical boundary edge $I \subset \partial\Omega$ approximated by its standard coarse-grid Temperleyan roundings $(P_\delta, r_\delta)$ (with coarse primal vertices in $\overline{\Omega} \cap 2\delta\mathbb{Z}^2$ and deleted boundary vertex $r_\delta$ nearest $x_{\mathrm{ref}}$ inside a compact box $\overline{B} \supset \overline{\Omega}$; rotating the convention for a vertical side),
\[
\bigl(\mathcal{L}_\delta^{\pm},\; \widetilde{h}_\delta,\; \phi_\delta\bigr) \;\Longrightarrow\; \bigl(\mathcal{L}^{\pm},\; \Gamma_\Omega,\; \phi(\mathcal{L})\bigr) \qquad \text{in } X_\Omega^\pm \times H^{-1-\nu}_{\mathrm{loc}}(\Omega) \times H^{-1-\nu}_{\mathrm{loc}}(\Omega)
\]
where $X_\Omega^\pm=\mathcal{C}^{\pm}(\overline{B})$ (and $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}, \pm}(\Omega)$, upgrading to $\mathcal{S}^{\pm}(\Omega)$ along strictly inward mesh sequences) for bounded domains and $X_{\mathbb H}^\pm=\mathcal{C}^{\pm}(\overline{\mathbb D})$ after applying $F$ to the loops.
\item (Whole-plane joint triple convergence modulo constants.) On $\delta\mathbb{Z}^2$ under the canonical maximal-entropy double-dimer measure,
\[
\bigl(\mathcal{L}_\delta^{\pm}(\mathbb{C}),\; \widetilde{h}_\delta(\mathbb{C}),\; \phi_\delta^{\mathrm{rel}}(\mathbb{C})\bigr) \;\Longrightarrow\; \bigl(\mathcal{L}^{\pm}(\mathbb{C}),\; \Gamma_{\mathbb{C}},\; \phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C}))\bigr) \qquad \text{in } \mathcal{C}^{\pm}(\widehat{\mathbb{C}}) \times \bigl(H^{-1-\nu}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R}\bigr)^2.
\]
The limiting relative field $\phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C}))$ is $\mathcal{L}(\mathbb{C})$-measurable and invariant in law under all translations and positive real dilations of $\mathbb{C}$.
\item (Macroscopic geometric functionals.) In all regimes of Parts 1 and 2, measure loop diameters in the Euclidean metric on proper domains $\Omega$ and in the spherical chordal metric $\operatorname{diam}_{\widehat{\mathbb{C}}}(\gamma)$ on $\mathbb{C}$. Let $z_1, \dots, z_r \in \Omega$ be any finite tuple, $K \Subset \Omega$ any compact trace continuity set for $\mathcal{L}$, $\psi \in C_c(\Omega)$ any continuous weight supported inside a filled continuity open set $W \Subset \Omega$, and $\varepsilon > 0$ any threshold outside the at most countable set of diameter atoms of $\mathcal{L}$. On $\mathbb{H}$ in Euclidean diameter all $\varepsilon > 0$ are permitted, while on $\mathbb{C}$ in spherical diameter every $\varepsilon \in (0, 2)$ is atom-free and the strict threshold $\varepsilon = 2$ gives the deterministically empty observable. Then the finite multisets $\{\operatorname{Area}(\operatorname{int}(\gamma)) : \gamma \in \mathcal{L}_\delta,\, \operatorname{diam}(\gamma) > \varepsilon,\, \gamma \cap K \neq \emptyset\}$ and $\{\int_{\operatorname{int}(\gamma)} \psi(z)\,dz : \gamma \in \mathcal{L}_\delta,\, \operatorname{diam}(\gamma) > \varepsilon,\, \overline{\operatorname{int}(\gamma)} \cap \overline{W} \neq \emptyset\}$ (retaining zero entries in the latter multiset), together with the finite macroscopic point nesting counts $N_\delta^{\mathrm{mac}, \varepsilon}(z_j) := \#\{\gamma \in \mathcal{L}_\delta : f_\delta(z_j) \in \operatorname{int}(\gamma),\, \operatorname{diam}(\gamma) > \varepsilon\}$, converge jointly with $(\mathcal{L}_\delta^{\pm}, \widetilde{h}_\delta, \phi_\delta)$ (resp. $\phi_\delta^{\mathrm{rel}}(\mathbb{C})$) to the corresponding functionals of $\mathcal{L}$.
\item (Conformal invariance, nested domain Markov property, and measurable equivalence.) On $\mathbb{H}$ and every bounded domain $\Omega$ of Part 1, the limit triple $(\mathcal{L}^{\pm}, \Gamma_\Omega, \phi(\mathcal{L}))$ is conformally invariant; its signed-loop and GFF coordinates satisfy the nested continuum domain Markov property (conditionally on all loops and signs of generations $1, \dots, n$, the restrictions of the signed descendant loops strictly inside distinct generation-$n$ interiors $U$ together with $(\Gamma_\Omega - h_n)|_U$, where $h_n(x) := 2\sqrt{\pi/8}\sum_{\gamma \in \mathcal{L}_n} \sigma_\gamma \mathbf{1}_{\operatorname{int}(\gamma)}(x)$ is the signed height sum of generations $1, \dots, n$, are independent copies of $(\mathrm{CLE}_4^{\pm}(U), \Gamma_U)$); and up to null sets $\sigma(\mathcal{L}^{\pm}) = \sigma(\Gamma_\Omega)$ and $\sigma(\phi(\mathcal{L})) \subseteq \sigma(\mathcal{L}) \subsetneq \sigma(\Gamma_\Omega)$.
\end{enumerate}
\end{theorem}

\subsection{Proof Strategy and Core Ideas}

Even though we state the joint curve--height coupling first in Theorem~1, we build the proofs in the order Section~2 (Theorem~2) $\to$ Section~3 (Theorem~3) $\to$ Section~4 (Theorem~1) $\to$ Section~5 (Theorem~4). Our proof rests on three ideas.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Same-cut unipotent Sylvester cancellation (Section~3.1).} We do not need monodromy inverse-Kasteleyn asymptotics on bounded domains. Along separated cuts that join the punctures to flat boundary sides, we place locally unipotent monodromies $A_j^{\pm 1} = I \pm u_j v_j^t$ where $v_j^t u_j = 0$. When we apply Sylvester's identity $\det(I + U V^t K_\delta^{-1}) = \det(I + V^t K_\delta^{-1} U)$, every same-cut block is zero since $v_j^t u_j = 0$. Hence only separated off-cut entries of the \emph{untwisted} inverse $K_\delta^{-1}$ are left. In Appendix~\ref{app:green} we control those entries, and by Hadamard's inequality we sum the principal-minor series uniformly.
\item \emph{Ambient lifting and the signed residual observable $R_n(U)$ (Sections~3.2--3.4).} On an arbitrary Carath\'eodory-convergent rough domain $\Omega$, we have to exclude both boundary tentacles from $\partial P_\delta$ and large outer loops that enclose a compact window $U \Subset \Omega$ while drifting into uncontrolled boundary lobes. Via \cite{BL22} contiguity we lift local matchings to an ambient rectangle so that boundary tentacles cannot survive. Next we compare the macroscopic-loop height sum with the total double height through the signed residual $R_n(U)$. In this way we rule out invisible outer enclosing loops with no boundary regularity assumption.
\item \emph{Fair-coin reflection involution and Fatou identification (Section~4.2).} Using signed loop convergence to $\mathcal{L}^{\pm}$, we flip the fair signs of all loops whose diameter is at most $a_k$. This involution leaves the signed truncation $T_{n, k}$ unchanged while reflecting the total height $H_n$ to $2 T_{n, k} - H_n$. Hence any weak subsequential limit $(H, \mathcal{L}^{\pm})$ is invariant under the same reflection. Combining this reflection invariance with the Fatou bound $\|H\|_{L^2} \le \|\Gamma_\Omega\|_{L^2}$ and the Parseval identity of Lemma~\ref{lem:4.1}, we deduce that $H = \Gamma_\Omega$ almost surely.
\end{enumerate}
We put routine metric-space checks, comparison lemmas, and boundary extensions in Appendices~\ref{app:prelims}--\ref{app:height-nesting} so that Sections~2--5 stay focused on the main proof arc.

\section{Whole-Plane Coupling, Loop Finiteness, and Proof of Theorem 2}

We prove the whole-plane limit in three steps. For $M > 0$ and $\delta > 0$ we shift $\mathbb{H}$ downward by $s(M, \delta) := 2\delta\lceil M/(2\delta)\rceil + \delta$ to get $\mathbb{H}_{s(M, \delta), \delta} := \mathbb{H}_\delta - i s(M, \delta)$, whose primal, dual, and midpoint sublattices are aligned identically with $\delta\mathbb{Z}^2$ (Appendix~\ref{app:whole-bounded}). On any fixed ball $B(0, r_0)$ we couple this shifted half-plane law locally to the whole-plane Gibbs measure uniformly in $\delta$ (Proposition~\ref{prop:2.1}). When we combine that coupling with uniform discrete loop finiteness (Lemma~\ref{lem:2.2}) and continuum separator coupling in $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ (Lemma~\ref{lem:2.3}), we obtain Theorem~2 by the triangle inequality.

\subsection{Uniform Large-Domain Comparison and Whole-Plane Loop Finiteness}

\begin{proposition}[Uniform whole-plane vs. large-domain and shifted half-plane comparison]
\label{prop:2.1}
For every $\varepsilon \in (0, 1)$, there exist universal constants $M_0(\varepsilon) > 4$ and $c_0(\varepsilon) \in (0, 1/10)$ depending only on $\varepsilon$ such that for every $z_0 \in \mathbb{C}$, every $r_0 > 0$, every $M \ge M_0(\varepsilon) r_0$, and every $\delta \in (0, c_0(\varepsilon) r_0)$:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item For every finite simple coarse-grid Temperleyan polygon $(P_\delta, r_\delta)$ whose open interior contains $B(z_0, M)$, two independent uniform dimer coverings $(M_{P_\delta}^{(1)}, M_{P_\delta}^{(2)})$ of $(P_\delta, r_\delta)$ couple with two independent canonical maximal-entropy whole-plane matchings $(M_\delta^{(1)}, M_\delta^{(2)})$ on $\delta\mathbb{Z}^2$ so that both matching states agree identically on all fine-grid edges meeting $B(z_0, r_0)$ with probability at least $1 - \varepsilon$.
\item The whole-plane double-dimer pair $(M_\delta^{(1)}, M_\delta^{(2)})$ and the shifted half-plane double-dimer pair on $\mathbb{H}_{s(M, \delta), \delta}$ couple to agree identically on all fine-grid edges meeting $B(0, r_0)$ with probability at least $1 - \varepsilon$ uniformly for all $M \ge M_0(\varepsilon) r_0$ and $\delta \in (0, c_0(\varepsilon) r_0)$.
\end{enumerate}
\end{proposition}

We prove Proposition~\ref{prop:2.1} in Appendix~\ref{app:whole-bounded} by a scaling reduction via \cite[Lemma 5.5]{BL22}.

\begin{lemma}[Almost-sure finiteness of whole-plane loops and uniform no-excursion to $\infty$]
\label{lem:2.2}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item For every fixed $\delta > 0$, almost surely every connected component of $M_\delta^{(1)} \cup M_\delta^{(2)}$ on $\delta\mathbb{Z}^2$ is a doubled edge or a finite simple even cycle (no infinite paths exist).
\item For every $r_0 > 0$ and $\varepsilon \in (0, 1)$, there exists $R_0 = R_0(r_0, \varepsilon) > r_0$ such that
\[
\limsup_{\delta \downarrow 0} \mathbb{P}_{\mathbb{C}_\delta}\!\Bigl(\exists \text{ a component of } M_\delta^{(1)} \cup M_\delta^{(2)} \text{ meeting both } B(0, r_0) \text{ and } \mathbb{C} \setminus B(0, R_0)\Bigr) \le \varepsilon. \tag{2.1}
\]
\end{enumerate}
\end{lemma}

We prove Lemma~\ref{lem:2.2} in Appendix~\ref{app:whole-bounded} by coupling with shifted half-planes through Proposition~\ref{prop:2.1}(2) and applying \cite[Theorem 1.1]{Ope26} with the Portmanteau theorem.

\subsection{Proof of Theorem 2: Whole-Plane Scaling Limit, \texorpdfstring{$\mathrm{PSL}_2(\mathbb{C})$}{PSL2(C)} Invariance, and Spherical Laminations}

\needspace{5\baselineskip}
\begin{lemma}[Exact continuum separator coupling and spherical finiteness of $\mathrm{CLE}_4(\widehat{\mathbb{C}})$]
\label{lem:2.3}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item Almost surely $\mathrm{CLE}_4(\widehat{\mathbb{C}}) \in \mathcal{X}(\widehat{\mathbb{C}})$, all its loops are pairwise disjoint simple Jordan curves avoiding $0$ and $\infty$, and for every $r_0 > 0$ and $\varepsilon > 0$ there exists $R_0 > 2 r_0$ such that
\[
\mathbb{P}_{\mathrm{CLE}_4(\widehat{\mathbb{C}})}\!\Bigl(\exists\,\gamma \in \mathrm{CLE}_4(\widehat{\mathbb{C}}) \text{ meeting } B(0, r_0) \text{ and } \mathbb{C} \setminus B(0, R_0)\Bigr) \le \varepsilon. \tag{2.3}
\]
\item For every $R_0 > 0$ and $\varepsilon > 0$, there exist $R' > R_0$ and $M_* = M_*(R_0, \varepsilon) > 0$ such that for every $M \ge M_*$, there is a coupling of $\mathrm{CLE}_4(\mathbb{H}_M)$ and $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ satisfying, on an event $\mathcal{F}_{\mathrm{sep}}$ of probability at least $1 - \varepsilon$, that there exists a common separating loop $\gamma_* \in \mathrm{CLE}_4(\mathbb{H}_M) \cap \mathrm{CLE}_4(\widehat{\mathbb{C}})$ contained in $B(0, R')$, surrounding $B(0, R_0)$, such that the collections of loops strictly inside $\operatorname{int}(\gamma_*)$ coincide identically in both ensembles.
\end{enumerate}
\end{lemma}

We defer the proofs of Lemma~\ref{lem:2.3} (\cite[Proposition 4]{KW16}) and Theorem~2 to Appendix~\ref{app:whole-bounded}. Given $\varepsilon > 0$, we set $r_0 := 10/\varepsilon$ so loops outside $B(0, r_0)$ have half chordal diameter at most $\varepsilon/5$. By Lemmas~\ref{lem:2.2} and~\ref{lem:2.3}(1) we pick $R_0 > 2r_0$ so no loop crosses from $B(0, r_0)$ to $\mathbb{C} \setminus B(0, R_0)$. Inside $B(0, R_0)$ we link $\mathcal{L}_\delta(\mathbb{C}) \leftrightarrow \mathcal{L}_\delta(\mathbb{H}_{s(M,\delta),\delta}) \leftrightarrow \mathrm{CLE}_4(\mathbb{H}_M) \leftrightarrow \mathrm{CLE}_4(\widehat{\mathbb{C}})$ via Proposition~\ref{prop:2.1}, \cite[Theorem 1.1]{Ope26}, and Lemma~\ref{lem:2.3}(2). Finally, $\mathrm{PSL}_2(\mathbb{C})$ invariance \cite{KW16} and annular isotopy stabilization give spherical reduced laminations.

\section{Proof of Theorem 3: Bounded Domains, Polygons, Strips, and Quarter-Planes}

In Section~3.1 we prove finite-puncture lamination convergence on flat-side rectilinear polygons and odd rectangles directly from untwisted discrete Green's functions via Sylvester's identity. In Section~3.2 we record the \cite{BL22} contiguity and Carath\'eodory-kernel continuity tools (proved in Appendix~\ref{app:whole-bounded}). Sections~3.3--3.4 then assemble odd rectangles, arbitrary rough Carath\'eodory-kernel domains via $R_n(U)$, and the boundary and unbounded-domain extensions (Theorems~3(1)--(4), full proofs in Appendix~\ref{app:whole-bounded}).

\subsection{Direct Winding Identity and Bounded-Domain Lamination Convergence}

\begin{figure}[t!]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig2_sylvester_cuts.pdf}
\caption{Sylvester determinant reduction for bounded-domain double-dimer laminations (Lemma~\ref{lem:3.3} and Proposition~\ref{prop:3.4}). (a)~We join punctures to the boundary by disjoint lattice cuts $C_1, \dots, C_m$ at distance $\mathrm{dist}(C_a, C_b) \ge d_0 > 0$. Each cut carries unipotent weights $A_j^{\pm 1} = I \pm u_j v_j^t$ with $v_j^t u_j = 0$, giving square-zero perturbations of rank at most one. (b)~When we apply Sylvester's identity, every same-cut block drops out. Only separated off-cut entries of the untwisted inverse Kasteleyn matrix $K_\delta^{-1}$ survive.}
\label{fig:sylvester}
\end{figure}

We start with a combinatorial winding identity for the finite-graph double height. Next we prove finite-puncture lamination convergence on flat-side-rooted rectilinear Temperleyan polygons and odd corner-rooted rectangles without twisted monodromy inverse-Kasteleyn asymptotics (Figure~\ref{fig:sylvester}).

\begin{lemma}[Direct finite-graph double-height winding identity]
\label{lem:3.1}
Let $(P_\delta, r_\delta)$ be a simple coarse-grid Temperleyan polygon. For each face center $v \in G_\delta^* \cap P_\delta$ and each matching $i \in \{1, 2\}$, define $B_i(v)$ as the directed path that follows the wired dual UST branch of matching $i$ from $v$ to its physical exit midpoint on $\partial P_\delta$, and then runs clockwise along $\partial P_\delta$ to the deleted vertex $r_\delta$. When reading primal sides, we push this closing boundary arc infinitesimally outside $\partial P_\delta$.

Take any fine $\delta \times \delta$ dual face with center-grid corner $v$ and primal corner $p$, and any interior point $z$ of that face. With $W(v, z) := \operatorname{wind}(B_1(v) - B_2(v), z)$ (where $-B_2(v)$ is the reversed path), the exterior-zero double-dimer height function satisfies
\[
h_\delta(z) = -W(v, z). \tag{3.1}
\]
\end{lemma}

The proof of Lemma~\ref{lem:3.1} is deferred to Appendix~\ref{app:whole-bounded}.

\begin{lemma}[Separated entries of the ordinary inverse]
\label{lem:3.2}
Use coarse mesh $\varepsilon=2\delta$, and consider any of the following finite graphs with limiting marked domain $(D,a)$.

\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item The standard coarse-grid rounding of a fixed rectilinear Jordan polygon, deleting the boundary vertex nearest a fixed point $a$ of an open side.
\item Odd rectangles as in Theorem 3(1), with a fixed choice of deleted corner converging to $a$.
\item The exhausting rectangles $[-L,L]\times[\delta,L+\delta]$ of $\mathbb H_\delta$ with lower-left deletion, where $L\in\varepsilon\mathbb N$ tends to infinity at any rate. Here $(D,a)=(\mathbb H,\infty)$.
\end{enumerate}

We orient each coarse edge $e$ east or north, with unit direction $t_e$, left normal $n_e=it_e$, and midpoint $y_e$. Let $K$ be the real Kasteleyn matrix with rows indexed by $e$ and columns indexed by the undeleted primal vertices and the bounded square faces, acting via
\[
K(P,Q)(e)=P(\mathrm{head})-P(\mathrm{tail})+Q(\mathrm{left})-Q(\mathrm{right}),
\]
where $P$ vanishes at the deletion and $Q$ vanishes at the exterior face. Around every bounded fine square, the four signs have product $-1$, as required.

Write $p$ and $f$ for the primal and face column types. With $Jv=iv$, define for a real vector $v$ at $y$
\[
H_f(x,y;v)=d_y G_D(x,y)[v],\qquad
d_x H_p(x,y;v)[u]=-d_xH_f(x,y;v)[Ju],\qquad H_p(a,y;v)=0.
\]
Away from $y$ this differential is closed, and its period around $y$ vanishes because a dipole carries zero net flux. Continuity at the mark $a$ fixes the additive constant, including at $\infty$ in the half-plane via the reflected logarithm formula. When $a$ sits at a right-angle corner, two odd reflections of $G_D$ supply the same regularity as on an open side; odd reflection also defines boundary values in the source variable along open sides.

Whenever a column $b$ of type $\alpha$ tends to $x$ and $y_e\to y$, where $x \ne y$ both lie in the interior together with the open sides, away from the mark and the corners, we have
\[
\varepsilon^{-1}K^{-1}(b,e)=H_\alpha(x,y;n_e)+o(1).
\]
This convergence holds uniformly on separated compact subsets of that domain. Here and below, convergence at moving points means convergence along every sequence with these limits.
\end{lemma}

Under any conformal map $\phi : D \to D'$ that preserves the mark, the pair transforms by
\[
H_\alpha^D(x,y;v)=H_\alpha^{D'}(\phi(x),\phi(y);d\phi_y[v]).
\]
From conformal invariance of the Dirichlet Green function, commutation of $d\phi$ with $J$, and the normalization at the mark, we get this identity at interior points; since $\phi$ sends open-side endpoints to open-side endpoints, we extend it to the boundary by odd reflection.

In Appendix~\ref{app:green} we prove Lemma~\ref{lem:3.2} in self-contained form from discrete Dirichlet Green functions, odd reflection across flat sides and corners, and an explicit discrete sine series.

\begin{lemma}[Locally unipotent cuts at positive separation]
\label{lem:3.3}
Fix finitely many distinct interior punctures, joined to distinct open-side points away from the mark and corners by disjoint simple cuts. Assume each cut is piecewise smooth and regular, meeting the boundary normally or transversally near its endpoint. For each of the three finite graph sequences in Lemma 3.2, choose fine face centers converging to these punctures. Then the functions
\[
\tau_\delta(\rho)=\mathbb E\prod_\gamma \tfrac12\operatorname{Tr}\rho(\gamma)
\]
converge uniformly on compact subsets of the variety of locally unipotent $\mathrm{SL}_2(\mathbb C)$ representations. Their limit is unchanged for conformally corresponding cuts and marked domains, with the cuts used to identify representations and lamination classes.
\end{lemma}

\begin{proof}
First we orient the cuts outward from their punctures to the boundary, and we call a crossing positive if a path crosses from right to left. When we multiply transport matrices along a loop, a positive crossing of cut $j$ contributes $A_j$ while a negative crossing contributes $A_j^{-1}$. Since the slit domain is simply connected, $(A_1, \dots, A_m)$ parametrizes all representations on these generators.

Since $\operatorname{Tr}A_j = 2$, the matrix $A_j - I$ has square zero and rank at most one, so we can factor it as
\[
A_j^{\pm 1} = I \pm u_j v_j^t, \qquad v_j^t u_j = 0.
\]
Here we split the singular value of $A_j - I$ evenly between $u_j$ and $v_j$, and we put $u_j = v_j = 0$ if $A_j = I$. Both norms are then uniformly bounded on any compact set of representations, and we do not need the factors to vary continuously.

Next we approximate the continuum cuts $\ell_1, \dots, \ell_m$ by disjoint simple fine dual lattice cuts $\ell_{1,\varepsilon}, \dots, \ell_{m,\varepsilon}$ that end in a single step across the boundary and satisfy
\[
\begin{aligned}
\operatorname{length}(\ell_{j,\varepsilon}) &\le L_0,
\qquad \#\mathrm{turns}(\ell_{j,\varepsilon}) = o(1/\varepsilon), \\
\mathrm{dist}(\ell_{a,\varepsilon}, \ell_{b,\varepsilon}) &\ge d_0 > 0
\qquad (a \neq b)
\end{aligned}
\]
for fixed constants $L_0, d_0 > 0$. Inside thin disjoint tubes around the continuum cuts we first pick simple rectilinear paths that meet the boundary normally and have lengths within a constant factor of the original lengths. For example we can use staircase approximations on short monotone arcs so that we control transverse total variation. Alternatively we can inscribe a simple polygon, replace its edges by monotone staircases inside thin strips outside small vertex boxes, join the ends inside those boxes, and finish with a normal segment in a shrinking endpoint box.

Given a fixed rectilinear approximation, we round its coordinate levels onto the fine dual lattice and then adjust the first and last steps to match the moving endpoints. For small $\varepsilon$ the positive gap between non-incident segments prevents self-intersections. Thus the rounded cuts stay simple. As $\varepsilon \downarrow 0$ we refine the rectilinear approximation slowly so that the cuts stay in the same isotopy class and satisfy
\[
\sup_{t \in [0, 1]} \bigl|\ell_{j,\varepsilon}(t) - \ell_j(t)\bigr|
\;\xrightarrow{\varepsilon \downarrow 0}\; 0
\qquad (j = 1, \dots, m).
\]
In cases 1 and 2 we match boundary identifications along corresponding sides and corners, while in case 3 all finite cuts lie inside a fixed bounded window. From its cyclic crossing word in the slit disk we read off any loop class.

Now we index the crossed fine edges by $s$, write $(e_s, b_s)$ for the matrix entry and $j_s$ for its cut, and set $\sigma_s = +1$ if $b_s$ lies to the left of the cut and $\sigma_s = -1$ otherwise. Next we define the twisted Kasteleyn matrix $K_\rho$ by replacing a crossed entry with $K(e_s, b_s) A_{j_s}^{\sigma_s}$ and an uncrossed entry with its scalar multiple of $I$. Untwisted loops have weight $2$ and doubled edges are not changed. By the finite bipartite double-dimer formula \cite[Theorem 2 and the block determinant formula following it]{Ken14} (which is valid in case 3 as well), we have
\[
\tau_\delta(\rho) = \frac{\det K_\rho}{\det(K \otimes I_2)},
\qquad K_\rho(e_s, b_s) = K(e_s, b_s) A_{j_s}^{\sigma_s}.
\]
We let $E_{e_s, b_s}$ be the matrix unit with a single $1$ in row $e_s$ and column $b_s$, and we write the perturbation as a sum of rank-one terms:
\[
\begin{aligned}
K_\rho - K \otimes I_2
&= \sum_s E_{e_s, b_s} \otimes
\bigl(\sigma_s K(e_s, b_s)\, u_{j_s} v_{j_s}^t\bigr).
\end{aligned}
\]
By Sylvester's determinant identity, when we pull scalar factors into the columns we obtain
\[
\tau_\delta = \det(I + B),
\qquad B_{st} = (v_{j_s}^t u_{j_t}) K^{-1}(b_s, e_t)\,\sigma_t K(e_t, b_t).
\]
If $j_s = j_t$ then $v_{j_s}^t u_{j_t} = 0$. Hence every same-cut block is identically zero and no nearby pair along a single cut enters the determinant.

In \cite[Section 3.3 (pp. 22--24) and Section 5.4]{Dub19} the correlator is written as a finite-rank determinant $\det((K \oplus K)_\rho (K^{-1} \oplus K^{-1}))$ with rank-one perturbations for single-step variations. When we put locally unipotent monodromies along whole disjoint cuts, all same-cut blocks vanish at once and only separated entries of the untwisted inverse $K^{-1}$ are left. By Lemma~\ref{lem:3.2} any surviving entry satisfies $B_{st} = O(\varepsilon)$, and at most $C/\varepsilon$ positions are crossed. By Hadamard's inequality, for $k \ge 1$ we bound the sum of absolute values of all order-$k$ principal minors by
\[
\frac{(C/\varepsilon)^k}{k!} (C' \varepsilon \sqrt{k})^k,
\]
which is summable uniformly on compact subsets of representations.

Next we pass to the limit at fixed order $k$ and write $\alpha_s \in \{p, f\}$ for the column type of $b_s$. Along a straight dual run in unit direction $d$, any crossed fine edge is perpendicular to $d$. If $b_t$ is primal then the fine edge runs along $t_{e_t}$ and we have $\sigma_t K(e_t, b_t) = \det(d, t_{e_t})$, while if $b_t$ is a face it runs along $n_{e_t}$ and we have $\sigma_t K(e_t, b_t) = \det(d, n_{e_t})$. In either case
\[
\sigma_t K(e_t, b_t) n_{e_t}
= \begin{cases}
-d & (\alpha_t = p), \\
Jd & (\alpha_t = f).
\end{cases}
\]
Along a straight run primal and face crossings alternate, so a consecutive pair covers length $\varepsilon$ and samples both types once. Here we put $S_p = -I$ and $S_f = J$. By Lemma~\ref{lem:3.2}, for positions $x_s, x_t$ on distinct cuts the entry is
\[
\varepsilon (v_{j_s}^t u_{j_t})
H_{\alpha_s}(x_s, x_t; S_{\alpha_t} d_t) + o(\varepsilon),
\]
where $d_t$ is the unit cut direction and the $o(\varepsilon)$ error is uniform in the sequential sense of Lemma~\ref{lem:3.2}. Notice that we may pick sample points anywhere on the crossed fine edges, since when we project them onto the limiting cuts (or evaluate the continuous kernels in reflected tube neighborhoods) we change the sum by only $o(1)$.

Next we claim that the order-$k$ term converges to
\[
\begin{aligned}
\frac{1}{k!} \sum_{j_1, \dots, j_k} &\sum_{\alpha_1, \dots, \alpha_k}
\int_{\ell_{j_1} \times \cdots \times \ell_{j_k}} \\
&\det\!\bigl[(v_{j_s}^t u_{j_t})
H_{\alpha_s}(x_s, x_t; S_{\alpha_t}\,dx_t)\bigr]_{s,t=1}^k,
\end{aligned}
\]
with all same-cut entries set to zero. Each term of the determinant is a product of ordinary $1$-forms in the $k$ variables. To pass from the discrete sum to this integral we rewrite the order-$k$ sum as $1/k!$ times a sum over all ordered $k$-tuples of positions, where repeated rows vanish automatically. Since there are only $o(1/\varepsilon)$ turns, unpaired end steps of straight runs contribute $o(1)$.

For $\alpha \in \{p, f\}$ and cut $j$ we form the vector measure that places mass $\varepsilon d_t$ at the paired positions of type $\alpha$ along $\ell_{j,\varepsilon}$. By uniform continuity, pairing reproduces the oriented line integral along the approximating cut. Hence we have weak convergence
\[
\mu_{\alpha, j}^{(\varepsilon)}
:= \sum_{t:\, \alpha_t = \alpha,\, j_t = j} \varepsilon d_t\,\delta_{x_t}
\;\Longrightarrow\; dx\big|_{\ell_j}
\qquad (\alpha \in \{p, f\}).
\]
Under uniform parametrized convergence of bounded-length curves, those line-integral measures also converge weakly; to see this, we integrate coordinate derivatives by parts against smooth parameter test functions and approximate uniformly. Because the measures have uniformly bounded total variation, their $k$-fold products converge weakly by approximating continuous kernels with finite sums of product functions. On compacts the vectors $u_j$ and $v_j$ are uniformly bounded, which gives compact-uniform convergence at fixed order $k$. Since $d\phi$ commutes with both $S_p$ and $S_f$, the covariance relation after Lemma~\ref{lem:3.2} identifies the order-$k$ integral with its conformal image, and via the uniform Hadamard bound we sum over $k$ to complete the proof.
\end{proof}

\begin{proposition}[Direct finite-puncture lamination convergence]
\label{prop:3.4}
For the flat-side-rooted polygon roundings and the odd corner-rooted rectangles of Lemma 3.2, fix any finite set of distinct interior points and take fine face punctures converging to them. The reduced lamination relative to these punctures converges in total variation to that of nested $\mathrm{CLE}_4(D)$. Here the reduction keeps loops enclosing at least two punctures, together with their free homotopy classes and multiplicities.
\end{proposition}

We prove Proposition~\ref{prop:3.4} in Appendix~\ref{app:whole-bounded} by extending Lemma~\ref{lem:3.3} via \cite[Theorem 1.4]{BC21} and \cite[Corollary 1.5]{BW23}.

\emph{Remark: direct derivation of the half-plane input from \cite[Theorem 1]{Dub19}, \cite[Corollary 1.5]{BW23}, and \cite[Theorem 1.4]{BC21}.} Here we can also check the half-plane input to \cite[Theorem 1.2]{Ope26} directly and see why small real monodromies fix the full variety. Given punctures in $\mathbb{H}$, we let $T$ be the case 3 limit of Lemma~\ref{lem:3.3}. At any fixed mesh the exhausting rectangles approximate the half-plane correlator itself, not just its probabilities. Since the finitely many cut steps give a deterministic bound on the product of normalized traces over each compact matrix set, finite-window coupling along an exhaustion of $X_{\mathrm{unip}}$ lets us identify $T$ with the compact-uniform limit of the half-plane correlators.

For real locally unipotent monodromies close enough to the identity, \cite[Theorem 1]{Dub19} equates $T$ with the nested $\mathrm{CLE}_4(\mathbb{H})$ trace expectation:
\[
T(\rho) = \mathbb{E}_{\mathrm{CLE}_4(\mathbb{H})}
\Bigl[\prod_{\gamma} \tfrac12 \operatorname{Tr}\rho(\gamma)\Bigr].
\]
By the continuum complexity bound of \cite[Corollary 1.5, first assertion, proved in Section 6]{BW23}, the continuum trace expansion is locally uniformly convergent on all of $X_{\mathrm{unip}}$. When we trivialize transports along a spanning tree of the dual triangulation, each trace product is a word of length $|\Gamma|$ in finitely many generators. Its modulus grows at most exponentially on compacts. Meanwhile the number of complexity-$n$ laminations grows only polynomially.

Now we parametrize the monodromies by
\[
A_j = I + \binom{u_j}{v_j}(-v_j, u_j).
\]
By rank-one factorization and a complex square root, these parameters cover every complex unipotent matrix. From local uniform convergence both sides are entire in $(u_j, v_j)_{j=1}^m$. We already know that they agree on a real open neighborhood, so when we apply the one-variable identity theorem coordinate by coordinate we find that they are equal everywhere. Next we substitute the continuum trace expansion for the case 3 polynomial inside Proposition~\ref{prop:3.4} via \cite[Theorem 1.4]{BC21}. Hence we obtain the half-plane reduced limit for arbitrary approaching face punctures, with no bounded-domain monodromy limit needed.

\subsection{Exact Bannier--Laslier Bridge and Carath\'eodory-Kernel Continuity}

Before we prove Theorem 3(1) on odd corner-rooted rectangles, we record two local-comparison tools that use only uniform spanning trees and Wilson's algorithm, with no bounded-domain curve or lamination limit needed. When necessary we enlarge $\overline{B}$ so that its interior contains a fixed open axis-aligned square $R_{\mathrm{amb}} = (-L_R, L_R)^2 \supset \overline{\Omega}$. We also shift $R_{\mathrm{amb}}$ slightly if needed so that its sides miss coarse dual lattice lines along a given mesh sequence.

\begin{lemma}[Exact \cite{BL22} bridge and fixed-window contiguity for double dimers]
\label{lem:3.5}
Let $\Omega \subsetneq \mathbb{C}$ be a bounded simply connected domain with locally connected boundary and marked prime end $x_{\mathrm{ref}}$, and let $(P_\delta, r_\delta) \to (\Omega, x_{\mathrm{ref}})$ be marked-close simple coarse-grid Temperleyan polygons. Denote by $R_{\mathrm{amb}, \delta}$ the odd corner-rooted Temperleyan rectangles on the same lattice $\delta\mathbb{Z}^2$ induced by $G_\delta^* \cap R_{\mathrm{amb}}$ with lower-left corner deleted.

Fix simply connected open sets $U \Subset U' \Subset \Omega$ so that for all small $\delta$, every fine-grid edge meeting $U$ and all its incident coarse primal and dual vertices lie strictly inside $U'$. Then for every $\varepsilon > 0$, there is a constant $C_\varepsilon = C(U', \Omega, R_{\mathrm{amb}}, \varepsilon) > 0$ such that for all small $\delta > 0$ and every measurable function $f \in [0, 1]$ of $(M^{(1)}, M^{(2)})$ restricted to fine-grid edges meeting $U$,
\[
\mathbb{E}_{P_\delta}^{\otimes 2}[f] \;\le\; 2\varepsilon + C_\varepsilon^2\, \mathbb{E}_{R_{\mathrm{amb}, \delta}}^{\otimes 2}[f] + o_\varepsilon(1), \tag{3.2}
\]
where $o_\varepsilon(1) \to 0$ as $\delta \downarrow 0$ uniformly over all measurable $f \in [0, 1]$ on $U$.
\end{lemma}

We prove Lemma~\ref{lem:3.5} in Appendix~\ref{app:whole-bounded}.

\begin{proposition}[Carath\'eodory-kernel local continuity of matchings and absolute double heights]
\label{prop:3.6}
Let $\Omega \subsetneq \mathbb{C}$ be a bounded simply connected domain with basepoint $o \in \Omega$. Suppose $(P_n, r_n)$ and $(P_n', r_n')$ are two sequences of simple coarse-grid Temperleyan polygons on the same mesh and translate $\delta_n\mathbb{Z}^2$ ($\delta_n \downarrow 0$), both converging to $\Omega$ in the Carath\'eodory kernel sense from $o$. Denote by $g_n : P_n \to \mathbb{D}$, $\widetilde g_n : P_n' \to \mathbb{D}$, and $g : \Omega \to \mathbb{D}$ the normalized Riemann maps ($g_n(o) = \widetilde g_n(o) = g(o) = 0$, positive derivatives at $o$), and assume $g_n(r_n), \widetilde g_n(r_n') \to \xi \in \partial\mathbb{D}$.

Then for every compact $K \Subset \Omega$, the joint restrictions of the double-dimer matching pair and absolute double-dimer height function $(M^{(1)}, M^{(2)}, h_{\delta_n})|_K$ on $(P_n, r_n)$ and $(P_n', r_n')$ satisfy
\[
d_{\mathrm{TV}}\!\Bigl(\operatorname{Law}_{(P_n, r_n)}\bigl((M^{(1)}, M^{(2)}, h_{\delta_n})|_K\bigr),\; \operatorname{Law}_{(P_n', r_n')}\bigl((M^{(1)}, M^{(2)}, h_{\delta_n})|_K\bigr)\Bigr) \;\xrightarrow{n \to \infty}\; 0. \tag{3.3}
\]
\end{proposition}

We prove Proposition~\ref{prop:3.6} in Appendix~\ref{app:whole-bounded}.

\subsection{Rectangles and Arbitrary Carath\'eodory-Kernel Domains (Theorems 3(1)--(2))}

When we combine Proposition~\ref{prop:3.4} (Case~2 of Lemma~\ref{lem:3.2}) with the crossing tightness and identification arguments of \cite[Propositions 2.1, 3.1, and 4.6 and Section 5]{Ope26}, we obtain global convergence on odd corner-rooted rectangles (Theorem~3(1), proved in Appendix~\ref{app:whole-bounded}). Next, Proposition~\ref{prop:3.7} gives interior convergence on fixed flat-side rectilinear polygons:

\begin{proposition}[Interior curve convergence for fixed flat-side-rooted rectilinear Jordan polygons]
\label{prop:3.7}
Let $D \subsetneq \mathbb{C}$ be a fixed simple rectilinear Jordan polygon with marked point $x_D$ in the interior of a horizontal or vertical boundary edge, and let $(D_\delta, r_\delta)$ be its standard coarse-grid Temperleyan polygon roundings (with coarse primal vertices in $\overline{D} \cap 2\delta\mathbb{Z}^2$) with deleted boundary vertex $r_\delta$ nearest $x_D$ inside a compact box $\overline{B} \supset \overline{D}$. Then Conclusions (2a) and (2b) of Theorem 3 hold for $(D_\delta, r_\delta)$ in $(\mathcal{C}(\overline{B}), \rho_{\overline{B}})$.
\end{proposition}

We give the proofs of Proposition~\ref{prop:3.7} (ambient-rectangle lifting via Lemma~\ref{lem:3.5}) and Theorem~3(2) in full Carath\'eodory-kernel generality in Appendix~\ref{app:whole-bounded}. To rule out invisible outer loops that enclose a compact window $K \Subset U \Subset \Omega$ with no boundary regularity, we pick an anchor face $z_n \in \operatorname{int}(K)$ and evaluate the \emph{signed residual observable}
\[
R_n(U) := h_{\delta_n}(z_n) - \sum_{\gamma \subset U} \sigma_\gamma \mathbf{1}_{\{z_n \in \operatorname{int}(\gamma)\}}.
\]
Since $(M^{(1)}, M^{(2)}, h_{\delta_n})|_{\overline{U'}}$ determines $R_n(U)$ locally, we couple $P_n$ on $\overline{U'}$ to a fixed comparison polygon $D_{j,n}$ via the local coupling~(3.5) (from Proposition~\ref{prop:3.6}) and invoke the confinement bound on $D_{j,n}$ (Proposition~\ref{prop:3.7}) to force $R_n(U) = 0$ with high probability. On the other hand, in $P_n$ the variable $R_n(U)$ is a sum of conditionally independent fair signs $\sigma_\gamma$ over all loops enclosing $z_n$ that exit $U$. When we expose one such sign last we get $\mathbb{P}(R_n(U) \neq 0 \mid \mathcal{L}_{\delta_n}(P_n)) \ge 1/2$, and taking expectations gives
\[
\mathbb{P}_{P_n}\!\bigl(\exists\,\gamma \in \mathcal{L}_{\delta_n}(P_n) : z_n \in \operatorname{int}(\gamma),\, \gamma \not\subset U\bigr) \le 2\,\mathbb{P}_{P_n}\bigl(R_n(U) \neq 0\bigr).
\]
Together with the comparison-polygon trace coupling, we conclude that all filled loops meeting $K$ stay inside $U$ uniformly in $\delta_n$ with no boundary regularity assumption.

\subsection{Aligned Polygons, Strips, and Quarter-Planes (Theorems 3(3)--(4))}

\begin{lemma}[Flat-boundary Wilson localization at a single straight-side checkpoint]
\label{lem:3.8}
Let $\Omega$ be a rectilinear Jordan polygon and let $p \in \partial\Omega$ lie on an open horizontal or vertical side $S \subset \partial\Omega$, away from all vertices of $\partial\Omega$ and from $x_{\mathrm{ref}}$. Choose $d_p > 0$ small enough that $B(p, 3 d_p)$ misses $x_{\mathrm{ref}}$, every vertex of $\partial\Omega$, and every other side of $\partial\Omega$, and that for all small $\delta$, $P_\delta$ coincides inside $B(p, 3 d_p)$ with a single straight coarse-lattice side $S_\delta \to S$ (with the interior on the matching side and $r_\delta$ outside $B(p, 3 d_p)$).

Then for every $\varepsilon > 0$, there exists $r_p \in (0, \min(d_p/16, \varepsilon))$ such that for all small $\delta > 0$, $(M_{P_\delta}^{(1)}, M_{P_\delta}^{(2)})$ couples identically on all fine-grid edges meeting $B(p, 2 r_p) \cap \overline{P_\delta}$ (including boundary primal edges) with the double-dimer pair of a flush odd corner-rooted Temperleyan rectangle $R_\delta^+(p, d_p) \subset P_\delta \cap B(p, 3 d_p)$, with probability at least $1 - \varepsilon$. Here $R_\delta^+(p, d_p)$ shares the exact straight segment $S_\delta \cap B(p, d_p)$, has dimensions $2 d_p \times d_p + O(\delta)$, and has its deleted corner placed at a remote corner away from $p$.
\end{lemma}

When we apply Lemma~\ref{lem:3.8} at finitely many flat-side checkpoints alongside Theorem~3(2), we obtain global convergence on aligned rectilinear polygons (Theorem~3(3)); truncating strips and quarter-planes to odd rectangles with Wilson column barriers and crosscut equicontinuity then gives Theorem~3(4), with full proofs in Appendix~\ref{app:whole-bounded}.

\section{Proof of Theorem 1: Joint Curve-Height Scaling Limit and Exact GFF Level-Line Coupling}

To couple the discrete double-dimer height function jointly with the signed loop ensemble without assuming prior Gaussian marginals on general domains, we combine three ingredients: the continuum Parseval identity for signed $\mathrm{CLE}_4$ loops (Lemma~\ref{lem:4.1}), a discrete fair-coin reflection involution with Fatou's lemma that forces any subsequential height limit of bounded variance to equal the GFF level-line series (Lemma~\ref{lem:4.2}), and second-moment and global rectangle bounds (Lemma~\ref{lem:4.3}, proved in Appendix~\ref{app:height-nesting}). Throughout Sections~4 and~5 and Appendix~\ref{app:height-nesting}, given a simple loop $\gamma$ and a test function $\varphi \in C_c^\infty(\Omega)$ (or $\varphi \in C_{c,0}^\infty(\mathbb{C})$ when $\Omega = \mathbb{C}$), we set $I_\gamma(\varphi) := \int_{\operatorname{int}(\gamma)} \varphi(x)\,dx$.

\subsection{Continuum Parseval Identity and Exact Whole-Plane Series Coupling}

In a proper simply connected domain $\Omega \subsetneq \mathbb{C}$ we take $\mathcal{L} \sim \mathrm{CLE}_4(\Omega)$ with conditionally i.i.d. uniform signs $\{\sigma_\gamma\}_{\gamma \in \mathcal{L}} \subset \{+1, -1\}$. Writing $\mathcal{L}_n \subset \mathcal{L}$ for the loops of nesting generation at most $n$ and fixing $\lambda = \sqrt{\pi/8}$, we form the generation-$n$ signed sum
\[
h_n(x) := 2\lambda \sum_{\gamma \in \mathcal{L}_n}
  \sigma_\gamma \mathbf{1}_{\operatorname{int}(\gamma)}(x).
\]
By Aru, Sep\'ulveda, and Werner \cite[Section 1.2, Section 4.3 (covariance and conditional labels), Section 5.2 (Proposition 1 uniqueness), and Section 6.3 (independent fair signs)]{ASW19}, we have $h_n(\varphi) \to \Gamma_\Omega(\varphi)$ in $L^2$ for every $\varphi \in C_c^\infty(\Omega)$, and the remainder $\Gamma_\Omega - h_n$ splits into independent zero-boundary GFFs on the generation-$n$ interiors. When we apply \cite[Proposition 1]{ASW19} inductively at level $M = 1$, we see that each residual domain has a unique first-generation bounded-type thin local set $\mathrm{CLE}_4^1$, so $\sigma(\mathcal{L}^{\pm}) = \sigma(\Gamma_\Omega)$ almost surely.

\needspace{5\baselineskip}
\begin{lemma}[Continuum Parseval identity on proper domains and the whole plane]
\label{lem:4.1}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item For any proper simply connected domain $\Omega \subsetneq \mathbb{C}$ and any $\varphi \in C_c^\infty(\Omega)$,
\[
4\lambda^2\,\mathbb{E}\!\left[\sum_{\gamma \in \mathcal{L}} I_\gamma(\varphi)^2\right] = \operatorname{Var}\bigl(\Gamma_\Omega(\varphi)\bigr) = \iint_{\Omega \times \Omega} \varphi(x) G_\Omega(x, y) \varphi(y)\,dx\,dy < \infty.
\]
For any hard diameter threshold $a > 0$, setting $T_\Omega^a(\varphi) := 2\lambda \sum_{\gamma \in \mathcal{L} :\, \operatorname{diam}(\gamma) > a} \sigma_\gamma I_\gamma(\varphi)$, we have $\mathbb{E}[(\Gamma_\Omega(\varphi) - T_\Omega^a(\varphi))^2] = 4\lambda^2\,\mathbb{E}[\sum_{\operatorname{diam}(\gamma) \le a} I_\gamma(\varphi)^2] \to 0$ as $a \downarrow 0$.
\item For full-plane $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ with conditionally i.i.d. uniform signs $\{\sigma_\gamma\}$ and any $\varphi \in C_{c,0}^\infty(\mathbb{C})$, $4\lambda^2\,\mathbb{E}[\sum_{\gamma \in \mathcal{L}(\mathbb{C})} I_\gamma(\varphi)^2] = \operatorname{Var}(\Gamma_{\mathbb{C}}(\varphi)) < \infty$, and for every increasing sequence of finite $\mathcal{L}(\mathbb{C})$-measurable (unsigned-ensemble-measurable) subcollections $\mathcal{F}_k \uparrow$ that eventually includes every loop of $\mathcal{L}(\mathbb{C})$ with $I_\gamma(\varphi) \neq 0$ (for example, all loops with $\operatorname{diam}_{\widehat{\mathbb{C}}}(\gamma) > 1/k$ meeting a fixed connected ball containing $\operatorname{supp}\varphi$), the finite signed sum $2\lambda \sum_{\gamma \in \mathcal{F}_k} \sigma_\gamma I_\gamma(\varphi)$ converges in $L^2$ to the exact same whole-plane GFF pairing $\Gamma_{\mathbb{C}}(\varphi)$ modulo constants.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Conditioned on $\mathcal{L}$, the signs $\{\sigma_\gamma\}$ are independent mean-zero $\pm 1$ random variables. For any finite $\mathcal{L}$-measurable subcollection $\mathcal{S} \subset \mathcal{L}$, orthogonality gives
\[
\mathbb{E}\!\left[
  \left(2\lambda \sum_{\gamma \in \mathcal{S}}
    \sigma_\gamma I_\gamma(\varphi)\right)^2
  \,\middle|\, \mathcal{L}\right]
  = 4\lambda^2 \sum_{\gamma \in \mathcal{S}} I_\gamma(\varphi)^2.
\]
We now truncate $\mathcal{L}_n$ by a positive diameter cutoff in disk coordinates. Within each nesting layer the loops are disjoint, so $\sum_{\gamma \in \mathcal{L}_n} |I_\gamma(\varphi)| \le n\|\varphi\|_1$. For each fixed $n$ we remove the cutoff in the signed sum by dominated convergence and in the sum of squares by monotone convergence. When we let $n \to \infty$ using $h_n(\varphi) \to \Gamma_\Omega(\varphi)$ in $L^2$ from \cite[Section 1.2]{ASW19}, we get the Parseval identity. Running the same orthogonality calculation for $h_n(\varphi) - T_\Omega^a(\varphi)$ and letting $n \to \infty$ by dominated convergence gives
\[
\mathbb{E}\!\left[\bigl(\Gamma_\Omega(\varphi)
  - T_\Omega^a(\varphi)\bigr)^2\right]
  = 4\lambda^2\,\mathbb{E}\!\left[
    \sum_{\operatorname{diam}(\gamma) \le a} I_\gamma(\varphi)^2\right]
  \;\xrightarrow{a \downarrow 0}\; 0.
\]
Since every loop $\gamma \in \mathcal{L}$ has positive diameter, the right-hand side vanishes as $a \downarrow 0$.
\end{proof}

We prove Lemma~\ref{lem:4.1}(2) (whole-plane fourth-moment uniform integrability and separator coupling) in Appendix~\ref{app:height-nesting}.

\subsection{Fair-Coin Involution, Signed Convergence, and the Reflection-Fatou Lemma}

\needspace{5\baselineskip}
\begin{lemma}[Fair-coin involution, signed convergence, and reflection-Fatou identification]
\label{lem:4.2}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item (Fair-coin involution and signed curve convergence.) On any finite Temperleyan polygon $(P_\delta, r_\delta)$, on $\mathbb{H}_\delta$, and on $\mathbb{C}_\delta$, conditionally on the unoriented loop collection $\mathcal{L}_\delta$, the orientation signs $\{\sigma_\gamma\}_{\gamma \in \mathcal{L}_\delta}$ are i.i.d. uniform on $\{+1, -1\}$. Therefore, whenever $\mathcal{L}_\delta \Rightarrow \mathcal{L}$ in $\mathcal{C}(X)$ (for $X = \overline{\mathbb{D}}$, $\overline{B}$, or $\widehat{\mathbb{C}}$) or in $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}}(\Omega)$ (along the countable product of filled continuity restrictions), we have $\mathcal{L}_\delta^{\pm} \Rightarrow \mathcal{L}^{\pm}$ in $\mathcal{C}^{\pm}(X)$ or $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}, \pm}(\Omega)$ respectively.
\item (Hard-cutoff continuity on proper domains.) Let $\Omega \subsetneq \mathbb{C}$ be $\mathbb{H}$ or a bounded simply connected domain, let $\varphi \in C_c^\infty(\Omega)$ be supported in a filled continuity window $\overline{U}_m \Subset \Omega$ (when $\Omega$ is bounded), and let $a > 0$ be a non-atom of the diameter distribution of $\mathcal{L} \sim \mathrm{CLE}_4(\Omega)$ (using disk diameters under $F$ on $\mathbb{H}$, and the ambient diameter, chordal in the sphere or Euclidean in a common box, on bounded $\Omega$ via the coordinate $\mathcal{L}^{\overline{U}_m, \mathrm{fill}}$). Then the hard-cutoff functional $T^a(\varphi; \mathcal{L}^{\pm}) := 2\lambda \sum_{\gamma \in \mathcal{L} :\, \operatorname{diam}(\gamma) > a} \sigma_\gamma I_\gamma(\varphi)$ evaluated on this coordinate for bounded domains (or on the full list for a global box) is almost surely continuous at $\mathcal{L}^{\pm}$ on $\mathcal{C}^{\pm}(\overline{\mathbb{D}})$ (for $\mathbb{H}$) and on $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}, \pm}(\Omega)$ (for bounded $\Omega$).
\item (Reflection-Fatou identification.) Suppose on a proper domain $\Omega$ ($\mathbb{H}$ or bounded $\Omega$) we have marginal curve convergence to nested $\mathrm{CLE}_4(\Omega)$, written $\mathcal{L}_{\delta_n} \Rightarrow \mathcal{L}$ (in $\mathcal{C}(\overline{\mathbb{D}})$, $\mathcal{C}(\overline{B})$, or $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}}(\Omega)$) and marginal height tightness of $\widetilde{h}_{\delta_n}$ in $H^{-1-\nu}_{\mathrm{loc}}(\Omega)$ (or in $H^{-1-\nu}(R)$ on a rectangle $R$). Suppose either (i) $\limsup_{n \to \infty} \mathbb{E}[\langle \widetilde{h}_{\delta_n}, \varphi\rangle^2] \le \operatorname{Var}(\Gamma_\Omega(\varphi))$ for every $\varphi \in C_c^\infty(\Omega)$ (in the local space $H^{-1-\nu}_{\mathrm{loc}}(\Omega)$), or (ii) $\widetilde{h}_{\delta_n} \Rightarrow \Gamma_\Omega$ marginally (in $H^{-1-\nu}_{\mathrm{loc}}(\Omega)$ or globally in $H^{-1-\nu}(R)$). For the global spectral conclusion use hypothesis (ii). Then $(\mathcal{L}_{\delta_n}^{\pm}, \widetilde{h}_{\delta_n}) \Rightarrow (\mathcal{L}^{\pm}, \Gamma_\Omega)$ jointly in the stated product topology, where $(\mathcal{L}^{\pm}, \Gamma_\Omega)$ is the exact \cite{ASW19} level-line coupling.
\end{enumerate}
\end{lemma}

We defer the proofs of Parts~(1) and~(2) (cycle-swapping involution and hard-cutoff continuity) to Appendix~\ref{app:height-nesting} and give the core reflection-Fatou argument of Part~(3) here.

\begin{proof}[Proof of Lemma~\ref{lem:4.2}(3)]
(3) Since $\mathcal{L}_{\delta_n}^{\pm}$ is tight by Part~1 and $\widetilde{h}_{\delta_n}$ is tight by hypothesis, the pair is jointly tight, and we may pass to a weakly convergent subsequence $(\mathcal{L}_{\delta_n}^{\pm}, \widetilde{h}_{\delta_n}) \Rightarrow (\mathcal{L}^{\pm}, H)$ in the product topology. For any $\varphi \in C_c^\infty(\Omega)$ and non-atom cutoffs $a_k \downarrow 0$ we put $H_n := \langle \widetilde{h}_{\delta_n}, \varphi\rangle$ and $T_{n, k} := T^{a_k}(\varphi; \mathcal{L}_{\delta_n}^{\pm})$. By Part~1, conditioned on $\mathcal{L}_{\delta_n}$, we may flip $\sigma_\gamma \mapsto -\sigma_\gamma$ on every loop whose diameter is at most $a_k$. Under this involution $T_{n, k}$ is fixed while $H_n$ is sent to $2 T_{n, k} - H_n$, which gives
\[
(H_n, T_{n, k}) \;\stackrel{d}{=}\; (2 T_{n, k} - H_n, T_{n, k}). \tag{4.1}
\]
By Part~2 and continuous mapping we have $(H_n, T_{n, k}) \Rightarrow (H(\varphi), T_\Omega^{a_k}(\varphi))$. Since $(u, v) \mapsto (2v - u, v)$ is continuous, (4.1) passes to the limit:
\[
\bigl(H(\varphi),\, T_\Omega^{a_k}(\varphi)\bigr)
  \;\stackrel{d}{=}\;
  \bigl(2 T_\Omega^{a_k}(\varphi) - H(\varphi),\,
    T_\Omega^{a_k}(\varphi)\bigr). \tag{4.2}
\]
Under hypothesis (i) Fatou's lemma gives $\mathbb{E}[H(\varphi)^2] \le \liminf_{n \to \infty} \mathbb{E}[H_n^2] \le \operatorname{Var}(\Gamma_\Omega(\varphi)) < \infty$, while under hypothesis (ii) we already have $\mathbb{E}[H(\varphi)^2] = \operatorname{Var}(\Gamma_\Omega(\varphi)) < \infty$. Hence both $H(\varphi)$ and $T_\Omega^{a_k}(\varphi)$ are in $L^2$. When we take expectations of the product in (4.2) we get $\mathbb{E}[H(\varphi) T_\Omega^{a_k}(\varphi)] = \mathbb{E}[T_\Omega^{a_k}(\varphi)^2]$, and from Lemma~\ref{lem:4.1}(1) we deduce
\[
\begin{aligned}
0 &\le \mathbb{E}\!\left[
    \bigl(H(\varphi) - T_\Omega^{a_k}(\varphi)\bigr)^2\right]
  = \mathbb{E}\bigl[H(\varphi)^2\bigr]
     - \mathbb{E}\bigl[T_\Omega^{a_k}(\varphi)^2\bigr] \\
  &\le \operatorname{Var}\bigl(\Gamma_\Omega(\varphi)\bigr)
     - \operatorname{Var}\bigl(T_\Omega^{a_k}(\varphi)\bigr)
  \;\xrightarrow{k \to \infty}\; 0.
\end{aligned}
\]
Since $T_\Omega^{a_k}(\varphi) \to \Gamma_\Omega(\varphi)$ in $L^2$, we conclude that $H(\varphi) = \Gamma_\Omega(\varphi)$ almost surely for every $\varphi \in C_c^\infty(\Omega)$.

In $H^{-1-\nu}_{\mathrm{loc}}(\Omega)$ a countable dense family in $C_c^\infty(\Omega)$ separates points, so $H = \Gamma_\Omega(\mathcal{L}^{\pm})$ is immediate almost surely. In the global spectral space $H^{-1-\nu}(R)$ under hypothesis (ii), both $H$ and $\Gamma_R(\mathcal{L}^{\pm})$ are distributed as the spectral Dirichlet GFF. For each Dirichlet eigenfunction $e_j \in L^2(R)$ we choose $\varphi_{j, m} \in C_c^\infty(R)$ with $\|e_j - \varphi_{j, m}\|_{L^2(R)} \to 0$. Since $G_R = (-\Delta_R)^{-1}$ has $L^2(R)$-operator norm $\lambda_1^{-1}$, both marginals satisfy
\[
\begin{aligned}
\operatorname{Var}\bigl(\langle \Gamma_R,
    e_j - \varphi_{j, m}\rangle\bigr)
  &= \iint (e_j - \varphi_{j, m}) G_R (e_j - \varphi_{j, m}) \\
  &\le \lambda_1^{-1}\|e_j - \varphi_{j, m}\|_{L^2(R)}^2
  \longrightarrow 0.
\end{aligned}
\]
Since $\langle H, \varphi_{j, m}\rangle = \langle \Gamma_R, \varphi_{j, m}\rangle$ almost surely for all $m$, we pass to $m \to \infty$ and find that $\langle H, e_j\rangle = \langle \Gamma_R, e_j\rangle$ holds almost surely for every $j \ge 1$. Thus $H = \Gamma_R(\mathcal{L}^{\pm})$ is true almost surely in $H^{-1-\nu}(R)$. Since every subsequential limit is $(\mathcal{L}^{\pm}, \Gamma_\Omega)$, full joint convergence holds.
\end{proof}

\subsection{Marginal Convergence, Canonical Rectangle Global Interpolation, and Proof of Theorem 1}

\begin{lemma}[Height variance bounds, local transfer, and global canonical rectangle convergence]
\label{lem:4.3}
Fix $\nu > 0$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item (Base cases: $\mathbb{H}$ and fixed flat-side-rooted rectilinear Jordan domains.) Let $\Omega = \mathbb{H}$ with $\Omega_\delta = \mathbb{H}_\delta$, or let $\Omega = D$ be a fixed rectilinear Jordan domain with a straight horizontal side and midpoint mark $x_D$, approximated by its standard coarse-grid roundings $(D_\delta, r_{D_\delta})$ (\cite[Section 2]{BI25}). Then $\lim_{\delta \downarrow 0} \mathbb{E}[\langle \widetilde{h}_\delta, \varphi\rangle^2] = \operatorname{Var}(\Gamma_\Omega(\varphi))$ for every $\varphi \in C_c^\infty(\Omega)$. For every relatively compact open set $K \Subset \Omega$, there is $\delta_K > 0$ such that $\sup_{0<\delta<\delta_K} \mathbb{E}[\|\widetilde{h}_\delta\|_{H^{-1-\nu}(K)}^2] < \infty$.
\item (Global $H^{-1-\nu}(R)$ marginal on canonical odd corner-rooted rectangles.) Fix a nondegenerate rectangle $R = (0, a) \times (0, b)$. Its canonical induced odd corner-rooted Temperleyan rectangle $R_\delta$ is built from the exact rectangular array of face centers of $G_\delta^*$ strictly inside $R$ by wiring each missing neighbor separately at its first side crossing of $\partial R$, realizing the polygon as the union of the closed $2\delta \times 2\delta$ squares centered at those face centers, and deleting the corner vertex corresponding to the marked corner $x_R$. Then $\widetilde{h}_\delta(R_\delta) \Rightarrow \Gamma_R$ in the global spectral Sobolev space $H^{-1-\nu}(R)$.
\end{enumerate}
\end{lemma}

In Appendix~\ref{app:height-nesting} we prove Lemma~\ref{lem:4.3} (local height-variance bounds on $\mathbb{H}$ and flat-side polygons plus the canonical rectangle $H^{-1-\nu}(R)$ upgrade via \cite{BLR20} and four-diagonal turning-angle cancellation) and we assemble Theorem~1 from Lemmas~\ref{lem:4.1}--\ref{lem:4.3}. There we transfer from $\mathbb{H}$ and fixed polygons to arbitrary Carath\'eodory-kernel domains by local total-variation coupling, we upgrade globally on canonical rectangles, and we prove that the whole-plane limit is $\mathrm{PSL}_2(\mathbb{C})$-invariant via the logarithmic-energy isometry.

\section{Proof of Theorem 4: Simultaneous Nesting Field, Whole-Plane Stationarity, and Macroscopic Observables}

In Section~5.1 we derive the two-point regularization and four-point fair-sign identity~(5.1) that give Theorem~4(1). In Section~5.2 we outline the whole-plane relative nesting field and macroscopic observables of Theorems~4(2)--(4), whose full proofs are in Appendix~\ref{app:height-nesting}.

\subsection{Proof of Theorem 4(1): Upper Half-Plane and Fixed Flat-Side-Rooted Rectilinear Polygons}

\begin{proof}[Proof of Theorem 4(1) (core four-point reduction)]
Here $\Omega$ is either $\mathbb{H}$ with $P_\delta := \mathbb{H}_\delta$ or a fixed simple rectilinear Jordan polygon $\Omega \subsetneq \mathbb{C}$ with its standard coarse-grid roundings $(P_\delta, r_\delta)$. On any compact chain $K \Subset K' \Subset \widetilde{K} \Subset \Omega$ and small $\varepsilon > 0$ we approximate the centered nesting field $\phi_\delta$ by the two-point regularized field $\phi_\delta^\varepsilon(x) := N_\delta(x, x + \varepsilon) - \mathbb{E}[N_\delta(x, x + \varepsilon)]$. By \cite[Corollary 4.1 and Lemma 4.2]{BI25} the local Sobolev error $\mathbb{E}[\|\phi_\delta - \phi_\delta^\varepsilon\|_{H^{-1-\nu}(K)}^2]$ is at most a constant times the double integral over $K' \times K'$ of $|\operatorname{Cov}((\phi_\delta - \phi_\delta^\varepsilon)(x), (\phi_\delta - \phi_\delta^\varepsilon)(y))|$.

We put $\mathcal{K}_\delta(a, c) := \mathbb{E}[h_\delta(a) h_\delta(c)] = \mathbb{E}[N_\delta(a, c)]$ and $N_{ac} := N_\delta(a, c)$, and we write $N_{abcd}$ for the number of loops of $\mathcal{L}_\delta$ that enclose all four rounded faces $f_\delta(a), f_\delta(b), f_\delta(c), f_\delta(d)$ (with repetitions allowed). Setting $a = x$, $b = x + u$, $c = y$, and $d = y + v$ for $(u, v) \in \{0, \varepsilon\}^2$, we condition on the unsigned loop collection and average over the independent fair signs so that we get
\[
\mathbb{E}\bigl[h_\delta(a) h_\delta(b) h_\delta(c) h_\delta(d)\bigr]
  = \mathbb{E}\bigl[N_{ab} N_{cd} + N_{ac} N_{bd}
    + N_{ad} N_{bc} - 2 N_{abcd}\bigr],
\]
which counts the all-equal loop assignment once and matches \cite[Corollary 2.1]{BI25}. When we subtract $\mathbb{E}[N_{ab}]\mathbb{E}[N_{cd}] = \mathcal{K}_\delta(a, b) \mathcal{K}_\delta(c, d)$ and apply the approximate Wick identity \cite[Lemma 2.6]{BI25}, for all four pairs $(u, v) \in \{0, \varepsilon\}^2$ we obtain
\[
\begin{aligned}
C_{\delta; u, v}(x, y) &:= \operatorname{Cov}(N_{ab}, N_{cd}) \\
&= \mathcal{K}_\delta(a, c) \mathcal{K}_\delta(b, d) + \mathcal{K}_\delta(a, d) \mathcal{K}_\delta(b, c)
   + F_\delta(a, b, c, d) \\
&\quad - \mathbb{E}\bigl[N_{ac} N_{bd} + N_{ad} N_{bc}
   - 2 N_{abcd}\bigr].
\end{aligned} \tag{5.1}
\]
We now expand the covariance integrand above as the alternating sum
\[
\operatorname{Cov}\bigl((\phi_\delta - \phi_\delta^\varepsilon)(x),\,
  (\phi_\delta - \phi_\delta^\varepsilon)(y)\bigr)
  = C_{\delta; 0, 0} - C_{\delta; 0, \varepsilon}
    - C_{\delta; \varepsilon, 0} + C_{\delta; \varepsilon, \varepsilon}.
\]
In Appendix~\ref{app:height-nesting} we show that as $\delta \downarrow 0$ at fixed $\varepsilon > 0$ and then $\varepsilon \downarrow 0$, all four kernels $C_{\delta; u, v}$ converge in $L^1(K' \times K')$ to the same continuum limit. At fixed $\varepsilon > 0$ we use Lemma~\ref{lem:4.3}(1) and curve convergence to pass $C_{\delta; u, v}$ pointwise to $C_{u, v}$. Next we split $(K')^2$ along the three $4\delta$-strips around $x - y \in \{0, \pm\varepsilon\}$ so that we get uniform $L^2$ domination by translated $\log^2$ majorants and hence $L^1$ convergence. As $\varepsilon \downarrow 0$ all four kernels $C_{u, v}$ converge in $L^1$ to $2G^2 - 2\mathbb{E}[N^2] + 2\mathbb{E}[N]$. Thus the alternating sum vanishes and the convergence-together theorem yields Theorem~4(1).
\end{proof}

\subsection{Whole-Plane Relative Nesting Field and Macroscopic Observables (Theorems 4(2)--(4))}

By Proposition~\ref{prop:2.1} and Lemma~\ref{lem:2.3} we couple $\mathbb{C}$ to shifted half-planes $\mathbb{H}_M$, so we can build $\phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C}))$ in $H^{-1-\nu}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R}$, and by translation stationarity we show that the deterministic drift is constant (Theorem~4(2)). From continuous mapping, chordal-diameter non-atomicity via random similarities, and the measurable equivalence $\sigma(\mathcal{L}^{\pm}) = \sigma(\Gamma_\Omega)$ of \cite{ASW19}, we deduce Theorems~4(3)--(4), whose full proofs are in Appendix~\ref{app:height-nesting}.

\section{Discussion}

In Theorems~1--4 we establish curve-level and joint-field scaling limits of the Temperleyan square-lattice double-dimer model on bounded simply connected domains, strips, quarter-planes, and the Riemann sphere. We avoid both boundary regularity and bounded-domain monodromy asymptotics by two ideas: same-cut Sylvester cancellation reduces locally unipotent twisted determinants to separated untwisted entries $K_\delta^{-1}(b, e)$, and our reflection-involution Fatou argument shows that the height limit is $\Gamma_\Omega(\mathcal{L}^{\pm})$ from signed loop convergence and second-moment bounds. We close with three open problems that grow out of these methods.

\needspace{5\baselineskip}
\par\medskip\noindent\textbf{Open Question 6.1 (Multiply connected domains).}
\par\nopagebreak\noindent
Does full curve-topology convergence of $\mathcal{L}_\delta$, coupled jointly with $\widetilde{h}_\delta$, extend to multiply connected Temperleyan domains $\Omega$? On a domain with interior holes, non-contractible loops carry nontrivial flat $\mathrm{SL}_2(\mathbb{C})$ monodromies around interior boundary components, but that feature does not occur in our Carath\'eodory-kernel proof on simply connected domains and $\widehat{\mathbb{C}}$.

\needspace{5\baselineskip}
\par\medskip\noindent\textbf{Open Question 6.2 (Isoradial and s-embedded graphs).}
\par\nopagebreak\noindent
In Appendix~\ref{app:green} we rely on square-lattice odd reflection and discrete sine series on rectilinear grids to prove that $\varepsilon^{-1} K_\delta^{-1}(b, e)$ converges to $H_\alpha(x, y; n_e)$. Can we carry the same Sylvester reduction and Carath\'eodory-kernel localization over to critical isoradial or s-embedded Temperleyan dimer graphs?

\needspace{5\baselineskip}
\par\medskip\noindent\textbf{Open Question 6.3 (Global Sobolev convergence beyond rectangles).}
\par\nopagebreak\noindent
In Theorem~1(2b) we upgrade local height convergence to the global Dirichlet spectral space $H^{-1-\nu}(R)$ on canonical odd corner-rooted rectangles $R_\delta$ by comparison with \cite{BLR20}, using that the turning angles over the four diagonals of each cell (Lemma~\ref{lem:4.3}(2)) sum to zero. For which wider classes of boundary geometries does global $H^{-1-\nu}(\Omega)$ convergence hold jointly with up-to-boundary curve convergence, and is the same global upgrade true for the centered nesting field $\phi_\delta$?

\appendix

\section{Proof of Lemma~\ref{lem:3.2}: Untwisted Discrete Inverse Kasteleyn Asymptotics}
\label{app:green}

\begin{proof}[Proof of Lemma~\ref{lem:3.2}]
Let $g_\varepsilon$ be the inverse of $4I - \mathrm{adjacency}$ on the bounded coarse faces, where we set $g_\varepsilon = 0$ one step outside at the missing ghost neighbors. If we left-multiply the Kasteleyn equation by the transpose of the face block, the primal terms telescope around each coarse square and vanish. Hence we find that the inverse column at $e$ is given by
\[
\begin{aligned}
Q_e(x) &= g_\varepsilon(x, \mathrm{left}(e))
  - g_\varepsilon(x, \mathrm{right}(e)),\\
P_e(\mathrm{head}(d)) - P_e(\mathrm{tail}(d))
  &= \mathbf{1}_{\{d=e\}}
  - Q_e(\mathrm{left}(d)) + Q_e(\mathrm{right}(d)).
\end{aligned}
\]
First we prove that $g_\varepsilon \to G_D$ uniformly on separated interior compact sets. In the bounded cases we take the lattice fundamental solution $k$ from \cite[Lemma 12]{Ken00} in lattice units, which solves $(4I - \mathrm{adjacency})k = \mathbf{1}_0$ and is asymptotically
\[
k(z) = -\frac{1}{2\pi}\log|z| + c + O\bigl(|z|^{-2}\bigr).
\]
For any interior point $y$ we start a face random walk $(X_n)$ at $x$ whose first exit time at the ghost boundary is $\tau$, and we write
\[
g_\varepsilon(x, y)
  = k\bigl((x - y)/\varepsilon\bigr)
  - \mathbb{E}_x\bigl[k\bigl((X_\tau - y)/\varepsilon\bigr)\bigr].
\]
Here both $c$ and $\log\varepsilon$ cancel out, and the exit values converge uniformly to the continuum logarithmic boundary data. By the invariance principle the walk exit distribution tends to planar Brownian exit. When $\varepsilon$ is small, every interior compact set is inside the interior sites and the rounded polygons converge in closure. By the exterior cone condition planar Brownian motion hits the open exterior as soon as it reaches $\partial D$, so we conclude that
\[
g_\varepsilon(x, y) \;\longrightarrow\; G_D(x, y)
\]
uniformly on separated interior compact sets. In case 1 the finitely many non-incident sides are positively separated. For small $\varepsilon$ incident sides therefore round to right-angle corners, and the rounded coarse-grid region with vertices in $\overline{D} \cap \varepsilon\mathbb{Z}^2$ is a simple coarse polygon with straight sides.

In case 3 we denote by $g_\varepsilon^+(x, y)$ the half-plane face Green function that we build by odd reflection across the height-zero ghost row, given by
\[
g_\varepsilon^+(x, y)
  = k\bigl((x - y)/\varepsilon\bigr)
  - k\bigl((x - \bar y)/\varepsilon\bigr).
\]
By the maximum principle we have $g_\varepsilon \le g_\varepsilon^+$, and when we expand $k$ along the three distant ghost sides we bound the difference by
\[
0 \le g_\varepsilon^+(x, y) - g_\varepsilon(x, y) = O(1/L)
\]
uniformly on bounded sets whenever $y$ is bounded.

To extend these limits and their scaled finite differences of any fixed order up to each straight boundary segment in use, we reflect oddly across the zero ghost line in either variable. At a right-angle corner we reflect across both perpendicular ghost lines. The reflected functions are separately discrete harmonic on slightly larger product neighborhoods that do not meet the pole or its reflected images, and they are discrete harmonic on the ghost lines too. To check uniform boundedness there in cases 1 and 2, we pick an enlarged box of diameter $R_{\mathrm{box}}$ that contains all rounded approximants and their ghost neighbors for small $\varepsilon$. By positivity and the exit formula we then bound the subtracted exit expectation below by
\[
\mathbb{E}_x\bigl[k\bigl((X_\tau - y)/\varepsilon\bigr)\bigr]
  \ge \min_{|w| \le R_{\mathrm{box}}/\varepsilon} k(w).
\]
In case 3 we already have the upper bound from $g_\varepsilon^+$.

Here we take any discrete harmonic function $h$ on a grid square of side $R = N\varepsilon$, and we write $\partial_\varepsilon^s h$ for any order-$s$ finite difference divided by $\varepsilon^s$. On the middle half of the square we claim that
\[
\bigl|\partial_\varepsilon^s h\bigr|
  \le C_s R^{-s} \sup |h|.
\]
To prove this bound we expand the boundary data one side at a time in discrete sines, where for top-side data the interior modes at grid indices $(j, l)$ are
\[
\frac{\sin(\pi k j/N)\sinh(\beta_k l)}{\sinh(\beta_k N)},
\qquad
\cosh\beta_k = 2 - \cos(\pi k/N),
\quad 1 \le k < N.
\]
Every Fourier coefficient has modulus at most $2\sup|h|$. Since $\beta_k \asymp k/N$, the $s$-fold scaled differences of mode $k$ on the middle half are at most $C_s (k/R)^s e^{-c k}$, and corner values do not enter the interior discrete harmonic equations. When we apply this bound in both variables we get precompactness for $g_\varepsilon$ and all its scaled differences, and when we telescope along grid segments we see that every subsequential limit agrees with the continuum derivative. Even when the ghost lines shift with $\varepsilon$, interior convergence determines the reflected limits uniquely by continuity and odd symmetry. Thus we deduce that
\[
\frac{Q_e(x)}{\varepsilon}
  = \frac{g_\varepsilon(x, \mathrm{left}(e))
    - g_\varepsilon(x, \mathrm{right}(e))}{\varepsilon}
\]
and its first scaled differences in the observation variable converge to the claimed dipole limit and its derivatives.

For $P_e$ we sum the second Kasteleyn identity along an oriented primal path $\pi$ from the deleted vertex to the observation vertex $v$, keeping the whole path at positive distance from the source $y$. Here we put $\sigma_\pi(d) = +1$ if $\pi$ traverses the coarse edge $d$ along its east/north orientation, and we put $\sigma_\pi(d) = -1$ if $\pi$ traverses $d$ in reverse, so that the sum telescopes to
\[
\frac{P_e(v)}{\varepsilon}
  = \frac{1}{\varepsilon} \sum_{d \in \pi}
    \sigma_\pi(d)\bigl(P_e(\mathrm{head}(d)) - P_e(\mathrm{tail}(d))\bigr).
\]
In cases 1 and 2 we pick bounded-length lattice approximations to a polygonal path that enters the interior near the mark and runs to the target inside the reflected neighborhoods near boundary endpoints. When we divide by $\varepsilon$ we get Riemann sums that converge to the claimed conjugate differential.

In case 3 we fix a large $T$ and route the primal path along the bottom row from the deleted corner to an abscissa near $-T$. At abscissa $-s$ with $T \le s \le L$, by the reflected logarithm bound and $g_\varepsilon \le g_\varepsilon^+$ the function $g_\varepsilon$ is small on an observation ball of radius $s/8$ and a fixed source ball, so that
\[
0 \le g_\varepsilon(x, y) \le g_\varepsilon^+(x, y) = O(1/s)
  \qquad (T \le s \le L).
\]
Here we reflect across the bottom side and, when needed, across the left side, and we apply the mixed second-difference bound; after we divide by $\varepsilon^2$ we get $O(1/s^2)$. Every scaled primal step is therefore
\[
\bigl|\varepsilon^{-1}\bigl(P_e(\mathrm{head}(d))
  - P_e(\mathrm{tail}(d))\bigr)\bigr|
  = O\bigl(\varepsilon / s^2\bigr).
\]
When we sum over the initial segment we get a total contribution of $O(1/T)$ uniformly for bounded sources. Then we continue along a fixed bounded path that does not hit $y$ and send $T \to \infty$, which finishes the proof.
\end{proof}

\section{Further Preliminaries: Lattice Details, Loop Metrics, Prime Ends, and Sobolev Spaces}
\label{app:prelims}

In this appendix we record the full lattice-model, loop-metric, prime-end, continuity-radius, height-normalization, and Sobolev conventions that we summarized in Section~1.1.

For each mesh $\delta > 0$ we split the fine square lattice $\delta\mathbb{Z}^2$ into the coarse primal grid $G_\delta := 2\delta\mathbb{Z}^2$, the coarse dual (face-center) grid $G_\delta^* := (\delta, \delta) + 2\delta\mathbb{Z}^2$, and the coarse edge midpoints $\mathcal{M}_\delta := \delta\mathbb{Z}^2 \setminus (G_\delta \cup G_\delta^*)$. Here vertices of $\mathcal{M}_\delta$ are black, whereas vertices of $G_\delta \cup G_\delta^*$ are white.

We build a \emph{simple coarse-grid Temperleyan polygon} $(P_\delta, r_\delta)$ from a finite simple lattice polygon $P_\delta \subset \mathbb{C}$ whose boundary $\partial P_\delta$ is a simple closed curve of edges of $G_\delta$. Its coarse primal graph consists of all vertices in $G_\delta \cap \overline{P_\delta}$ and those coarse edges of $G_\delta$ that are \emph{contained} in $\overline{P_\delta}$, so a one-cell-wide indentation is never bridged across its mouth. Its fine Temperleyan graph consists of all fine vertices and edges of $\delta\mathbb{Z}^2$ in $\overline{P_\delta}$, where we delete one coarse primal boundary vertex $r_\delta \in G_\delta \cap \partial P_\delta$ that is incident to the exterior face (and $r_\delta$ need not be a geometric corner). Given a fixed simple rectilinear Jordan polygon $\Omega$, we define its \emph{standard coarse-grid rounding} $P_\delta$ as the union of closed $2\delta \times 2\delta$ primal squares in $\overline{\Omega}$, whose coarse primal vertex set is $\overline{\Omega} \cap 2\delta\mathbb{Z}^2$ for all small $\delta$.

We write $G_\delta^*(P_\delta)$ for the planar dual of this coarse primal graph, where we wire all exterior faces into one boundary vertex $f_\infty$ that keeps a single dual edge (including parallel edges) for each crossed coarse primal boundary edge. By Temperley's bijection \cite[Theorem 1]{KPW00} (equivalently \cite[Theorem 2.23]{BL22} with primal and dual labels swapped), uniform dimer coverings $M$ of $(P_\delta, r_\delta)$ are in exact bijection with complementary spanning tree pairs $(T, T^*)$. Here $T$ is a free-boundary uniform spanning tree (UST) of the coarse primal graph in $\overline{P_\delta}$ directed to $r_\delta$, and $T^*$ is the wired-boundary UST of $G_\delta^*(P_\delta)$ directed to $f_\infty$.

On $\mathbb{H} = \{z \in \mathbb{C} : \operatorname{Im} z > 0\}$ we use the half-plane Temperleyan lattice $\mathbb{H}_\delta$ of \cite[Section 1.1]{Ope26}, whose fine vertex set is $\delta\mathbb{Z} \times \delta\mathbb{N}$ with first horizontal row at $y = \delta$. Here the coarse primal and dual grids are
\[
G_\delta(\mathbb{H}) := (0, \delta) + 2\delta\mathbb{Z} \times 2\delta\mathbb{Z}_{\ge 0}, \qquad
G_\delta^*(\mathbb{H}) := (\delta, 2\delta) + 2\delta\mathbb{Z} \times 2\delta\mathbb{Z}_{\ge 0},
\]
and the black midpoint set is $\mathcal{M}_\delta(\mathbb{H}) := (\delta\mathbb{Z} \times \delta\mathbb{N}) \setminus (G_\delta(\mathbb{H}) \cup G_\delta^*(\mathbb{H}))$. On $\mathbb{H}_\delta$ we take the local weak limit of uniform matchings on finite odd corner-rooted rectangles that exhaust $\mathbb{H}_\delta$ as their deleted lower-left corner tends to $\infty$.

On the full plane $\mathbb{C}_\delta = \delta\mathbb{Z}^2$ the \emph{canonical maximal-entropy (slope-zero) double-dimer measure} is the product of two independent copies of Kenyon's translation-invariant Gibbs dimer measure \cite[Section 8, p. 34]{Sch00}, \cite[Section 2]{BI25}, which we get as the local weak limit of uniform matchings on finite Temperleyan squares exhausting $\delta\mathbb{Z}^2$. Under Temperley's bijection each copy corresponds to the unique whole-plane UST $T_{\mathbb{C}, \delta}^*$ on $G_\delta^*$ and its dual $T_{\mathbb{C}, \delta}$ on $G_\delta$, and almost surely both trees are connected and one-ended \cite[Sections 1 and 10]{Sch00}, oriented along their unique infinite rays.

When we take two independent dimer coverings $M_1, M_2$ on any Temperleyan graph and remove doubled edges from $M_1 \cup M_2$, what remains is a family $\mathcal{L}_\delta$ of pairwise disjoint simple even cycles drawn as straight fine-lattice segments. In every infinite-volume setting below, all cycles of $\mathcal{L}_\delta$ are almost surely finite. We orient each cycle so that $M_1$-edges run from black coarse midpoints to white coarse primal or dual vertices, while $M_2$-edges run from white to black.

We put $\sigma_\gamma = +1$ when this orientation is counterclockwise and $\sigma_\gamma = -1$ when it is clockwise. We write $\mathcal{L}_\delta^{\pm} := \{(\gamma, \sigma_\gamma) : \gamma \in \mathcal{L}_\delta\}$ for the signed loop collection. Given an oriented polygonal path $\alpha$ and an oriented straight test segment $I$ whose endpoints miss $\alpha$ (where the endpoints of $\alpha$ miss the line carrying $I$), we write $\iota_I(\alpha) \in \mathbb{Z}$ for the signed algebraic intersection number of $\alpha$ with $I$ under a fixed transverse rule \cite[Section 3]{Ope26}.

Let $\Omega \subsetneq \mathbb{C}$ be a bounded simply connected domain with an interior basepoint $o \in \Omega$. We say that simple coarse-grid polygons $P_\delta$ converge to $\Omega$ in the \emph{Carath\'eodory kernel sense} (from $o$) if every compact $K \Subset \Omega$ is inside $P_\delta$ for all small $\delta$ and along \emph{every subsequence} $\Omega$ is maximal among domains containing $o$ with that property. Equivalently, the normalized Riemann maps $g_\delta : P_\delta \to \mathbb{D}$ with $g_\delta(o) = 0$ and $g_\delta'(o) > 0$ converge locally uniformly on $\Omega$ to $g : \Omega \to \mathbb{D}$, and $g_\delta^{-1} \to g^{-1}$ locally uniformly on $\mathbb{D}$.

If $\partial\Omega$ is locally connected and has a marked prime end $x_{\mathrm{ref}} \in \partial_d \Omega$, we write $\overline{\Omega}^d = \Omega \cup \partial_d \Omega$ for its prime-end compactification \cite[Section 2.4]{BL22}. Following \cite[Definition 2.18]{BL22}, we call two marked domains $(A, x)$ and $(B, y)$ $r$-close if there is a homeomorphism $f : \overline{A}^d \to \overline{B}^d$ with $f(x) = y$ such that
\[
|f(a) - a| \le r \quad (a \in A), \qquad
|f^{-1}(b) - b| \le r \quad (b \in B).
\]
We say that $(P_\delta, r_\delta)$ is \emph{marked-close} to $(\Omega, x_{\mathrm{ref}})$ if it is $o(1)$-close to $(\Omega, x_{\mathrm{ref}})$ as $\delta \downarrow 0$ in the sense of \cite[Definition 2.18]{BL22}.

By \cite[Lemmas 2.19 and 2.20]{BL22}, either of two criteria implies marked-close convergence. The first is uniform convergence on $\overline{\mathbb{D}}$ of uniformizations $f_\delta : \mathbb{D} \to P_\delta$ with $f_\delta(1) = r_\delta$ to a uniformization of $\Omega$ marked at $1$. The second is uniform convergence up to reparametrization of positively oriented boundary traversals rooted at $r_\delta$ to the prime-end traversal rooted at $x_{\mathrm{ref}}$.

Marked-close convergence implies both Carath\'eodory kernel convergence and uniform containment in a compact box
\[
\overline{B} = [-L_B, L_B]^2 \supset \overline{\Omega}.
\]
To see why, we take any compact set $K \Subset \Omega$ and draw a small circle $\gamma \subset \Omega$ around $z \in K$. For small $\delta$, the $o(1)$-displacement homeomorphism $f_\delta$ sends $\gamma$ to a loop that still winds once around $z$, hence $z \in P_\delta$. At the same time, continuity up to the prime-end circles sends $\partial P_\delta$ to $\partial\Omega$ in Hausdorff distance. No strictly larger domain around $o$ can therefore remain inside $P_\delta$, which shows that $\Omega$ is the Carath\'eodory kernel.

Throughout, $(X, d_X)$ is a compact metric space. On $\mathbb{H}$ we work in $(\overline{\mathbb{D}}, |\cdot|)$ via the Cayley map $F(z) = (z - i)/(z + i)$, and we use analogous disk maps $F_S$ and $F_Q$ for strips $S$ and quarter-planes $Q$ in Appendix~\ref{app:whole-bounded}. For uniformly bounded families we use a common compact box $(\overline{B}, |\cdot|)$ that contains $\overline{\Omega}$ and all $\overline{P_\delta}$. For the whole plane $\mathbb{C}$ and for arbitrary Carath\'eodory-kernel approximations $(P_\delta)$ whose extra lobes need not stay uniformly bounded, we use the Riemann sphere $(\widehat{\mathbb{C}}, d_{\widehat{\mathbb{C}}})$ with the chordal metric
\[
d_{\widehat{\mathbb{C}}}(z, w) := \frac{2|z - w|}{\sqrt{1 + |z|^2}\sqrt{1 + |w|^2}}, \qquad d_{\widehat{\mathbb{C}}}(z, \infty) := \frac{2}{\sqrt{1 + |z|^2}}.
\]

For continuous nonconstant loops $\gamma, \widetilde{\gamma} : S^1 \to X$ we set
\[
d_{\mathrm{loop}}^X(\gamma, \widetilde{\gamma}) := \inf_{\phi} \sup_{t \in S^1} d_X\bigl(\gamma(t), \widetilde{\gamma}(\phi(t))\bigr),
\]
where $\phi$ runs over all homeomorphisms of $S^1$ of either orientation, and we identify loops at zero distance. We write $\mathcal{C}(X)$ (written $\mathcal{X}(\widehat{\mathbb{C}})$ when $X = \widehat{\mathbb{C}}$) for the space of countable multisets of nonconstant unparametrized loops in $X$ that have only finitely many loops of $d_X$-diameter greater than $\eta$ for each $\eta > 0$. We equip $\mathcal{C}(X)$ with the matching metric \cite[Section 1.1]{Ope26}
\[
\rho_X(\mathcal{A}, \mathcal{B}) := \inf_{\pi} \max\left\{\sup_{(\gamma, \widetilde{\gamma}) \in \pi} d_{\mathrm{loop}}^X(\gamma, \widetilde{\gamma}),\; \sup_{\gamma \notin \operatorname{dom}(\pi)} \tfrac{1}{2}\operatorname{diam}_X(\gamma),\; \sup_{\widetilde{\gamma} \notin \operatorname{ran}(\pi)} \tfrac{1}{2}\operatorname{diam}_X(\widetilde{\gamma})\right\},
\]
where $\pi$ ranges over partial bijections between $\mathcal{A}$ and $\mathcal{B}$. If we also require $\pi$ to preserve loop signs ($\sigma_{\pi(\gamma)} = \sigma_\gamma$), we obtain the signed space $(\mathcal{C}^{\pm}(X), \rho_X^{\pm})$.

Both metric spaces $(\mathcal{C}(X), \rho_X)$ and $(\mathcal{C}^{\pm}(X), \rho_X^{\pm})$ are Polish. They are separable, since finite multisets from a countable dense subset of $C(S^1, X)$ are countable and dense; for completeness, we take any rapidly Cauchy sequence $(\mathcal{A}_k)$ with $\rho_X(\mathcal{A}_k, \mathcal{A}_{k+1}) < 2^{-k}$. We compose the summably small partial matchings and align loop parametrizations along all infinite forward chains regardless of birth index. Every infinite chain then converges uniformly, and we define $\mathcal{A}_\infty$ as the multiset of \emph{all nonconstant limits of infinite forward chains}.

Any chain present at level $k$ that later terminates or collapses to a point has level-$k$ diameter at most twice the remaining tail,
\[
2 \sum_{j \ge k} 2^{-j} = 2^{2-k},
\]
and the same bound $2^{2-k}$ holds for the limiting diameter of any chain born after level $k$. When we pair surviving level-$k$ loops with their limits, we find $\rho_X(\mathcal{A}_k, \mathcal{A}_\infty) \le 2^{2-k} \to 0$. Given $\eta > 0$, we choose $k$ with $2^{2-k} < \eta/2$. The number of loops in $\mathcal{A}_\infty$ whose diameter exceeds $\eta$ is then at most the finite count in $\mathcal{A}_k$ above $\eta/2$, hence $\mathcal{A}_\infty \in \mathcal{C}(X)$. For an open set $D \subset X$ we write $\mathcal{S}(D) \subset \mathcal{C}(X)$ and $\mathcal{S}^{\pm}(D) \subset \mathcal{C}^{\pm}(X)$ for collections whose loops are strictly inside $D$, such as $\mathcal{S}(\mathbb{D}) \subset \mathcal{C}(\overline{\mathbb{D}})$ and $\mathcal{S}(\Omega) \subset \mathcal{C}(\overline{B})$.

For a bounded simply connected domain $\Omega \subsetneq \mathbb{C}$, we let $g : \Omega \to \mathbb{D}$ be the Riemann map with $g(o) = 0$ and $g'(o) > 0$, and we set $U_r := g^{-1}(D_r)$ for $0 < r < 1$. For a collection $\mathcal{L}$ of simple loops in $\mathbb{C}$ (where $\operatorname{int}(\gamma)$ is the set of points of odd winding parity if $\gamma$ is not simple), we define
\[
\mathcal{L}^{\overline{U}} := \{\gamma \in \mathcal{L} : \gamma \cap \overline{U} \neq \emptyset\}, \qquad
\mathcal{L}^{\overline{U}, \mathrm{fill}} := \{\gamma \in \mathcal{L} : \overline{\operatorname{int}(\gamma)} \cap \overline{U} \neq \emptyset\}.
\]
We call these the \emph{trace restriction} and the \emph{filled-interior restriction}.

We say that an open set $U \Subset \Omega$ is a \emph{trace continuity set} for $\mathrm{CLE}_4(\Omega)$ if
\[
\mathbb{P}\bigl(\exists\, C \in \mathrm{CLE}_4(\Omega) : C \cap \partial U \neq \emptyset \text{ and } C \cap U = \emptyset\bigr) = 0,
\]
and a \emph{filled continuity set} if the same holds with $\overline{\operatorname{int}(C)}$ in place of $C$. For a compact set $K$, trace continuity means that almost surely no loop hits $K$ without hitting $\operatorname{int} K$. We use the same conventions on $\mathbb{H}$ and $\mathbb{C}$.

For a loop $C \in \mathrm{CLE}_4(\Omega)$ we define its first-contact radii by $r_{\mathrm{tr}}(C) := \inf_{z \in C} |g(z)|$ and $r_{\mathrm{fill}}(C) := \inf \{ |g(z)| : z \in \overline{\operatorname{int}(C)} \}$. Here we enumerate the countably many loops of $\mathrm{CLE}_4(\Omega)$ and form the countable union of the atom sets of $r_{\mathrm{tr}}(C_k)$ and $r_{\mathrm{fill}}(C_k)$. All but at most countably many radii $r \in (0, 1)$ are outside this union, and each such radius gives both a trace continuity set and a filled continuity set.

Next we choose an increasing sequence of such radii $r_m \uparrow 1$, set $U_m := U_{r_m}$, and define the local loop spaces as the \emph{countable Polish products of restriction spaces}:
\[
\mathcal{C}_{\mathrm{loc}}(\Omega) := \prod_{m \ge 1} \mathcal{C}(\widehat{\mathbb{C}}), \qquad \mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}}(\Omega) := \prod_{m \ge 1} \mathcal{C}(\widehat{\mathbb{C}}).
\]
Their signed counterparts $\mathcal{C}_{\mathrm{loc}}^{\pm}(\Omega)$ and $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}, \pm}(\Omega)$ are built from $\mathcal{C}^{\pm}(\widehat{\mathbb{C}})$. Here we identify a loop collection $\mathcal{L}$ with its tuple of restrictions $(\mathcal{L}^{\overline{U}_m})_{m \ge 1}$ or $(\mathcal{L}^{\overline{U}_m, \mathrm{fill}})_{m \ge 1}$. If the approximants stay in a fixed compact box $\overline{B}$, we can equally well use $\mathcal{C}(\overline{B})$, since spherical and Euclidean metrics are bi-Lipschitz equivalent on loops inside any fixed compact $K_1 \Subset \Omega$.

For a proper simply connected domain $\Omega \subsetneq \mathbb{C}$, we write $G_\Omega(x, y)$ for the Dirichlet Green's function of $-\Delta$ on $\Omega$, which is normalized by
\[
G_\Omega(x, y) = \frac{1}{2\pi}\log\frac{1}{|x - y|}
+ \frac{1}{2\pi}\log\operatorname{CR}(x; \Omega) + o(1)
\qquad (y \to x),
\]
where $\operatorname{CR}(x; \Omega)$ is the conformal radius of $\Omega$ from $x$. We write $\Gamma_\Omega$ for the zero-boundary continuum Gaussian free field (GFF) on $\Omega$. For test functions $\varphi, \psi \in C_c^\infty(\Omega)$, its covariance is
\[
\begin{aligned}
\mathbb{E}\bigl[\langle \Gamma_\Omega, \varphi\rangle
\langle \Gamma_\Omega, \psi\rangle\bigr]
&= \iint_{\Omega \times \Omega}
\varphi(x)\, G_\Omega(x, y)\, \psi(y)\,dx\,dy.
\end{aligned}
\]

On the whole plane $\mathbb{C}$ we write $\Gamma_{\mathbb{C}}$ for the whole-plane GFF modulo additive constants. It is the centered Gaussian process indexed by mean-zero test functions $\varphi$ in
\[
C_{c,0}^\infty(\mathbb{C})
:= \Bigl\{\varphi \in C_c^\infty(\mathbb{C}) :
\int_{\mathbb{C}} \varphi(x)\,dx = 0\Bigr\},
\]
whose covariance is
\[
\begin{aligned}
\mathbb{E}\bigl[\langle \Gamma_{\mathbb{C}}, \varphi\rangle
\langle \Gamma_{\mathbb{C}}, \psi\rangle\bigr]
&= \iint_{\mathbb{C} \times \mathbb{C}}
\varphi(x)\!\left(\frac{1}{2\pi}\log\frac{1}{|x - y|}\right)\!
\psi(y)\,dx\,dy.
\end{aligned}
\]
Now we turn to the discrete height functions.

To assign each planar point $x = (x_1, x_2) \in \mathbb{R}^2$ unambiguously to a single fine dual face, including grid points and the origin, we set
\[
f_\delta(x) := \bigl(\delta\lfloor x_1/\delta\rfloor + \delta/2,\;
\delta\lfloor x_2/\delta\rfloor + \delta/2\bigr).
\]
Here we fix a finite Temperleyan polygon $(P_\delta, r_\delta)$ or the half-plane lattice $\mathbb{H}_\delta$. Following \cite[Section 2.1]{BI25}, we let $h_{\delta, j}^{\mathrm{raw}}$ ($j = 1, 2$) be the single-dimer height on fine dual faces that vanishes outside the domain, where we define it relative to a fixed deterministic reference matching $M_0$ (or equivalently by integrating out an independent reference).

Next we center each copy by setting
\[
h_{\delta, j}
:= h_{\delta, j}^{\mathrm{raw}}
- \mathbb{E}[h_{\delta, j}^{\mathrm{raw}}].
\]
When we cross a fine edge $e$ with its black midpoint on the left, the height $h_{\delta, j}$ jumps by $\mathbf{1}_{\{e \in M_j\}} - \mathbb{P}(e \in M_j)$. That sign is intrinsic to the black/white midpoint rule and is independent of the checkerboard origin in \cite{BI25} after translating $\mathbb{H}$. Every height moment from \cite{BI25} that we use below is even, and swapping black and white labels recovers the left-to-right convention of \cite[Section 2.1]{BI25}.

Now we set $h_\delta := h_{\delta, 1} - h_{\delta, 2}$ for two independent copies. When we subtract them, the reference flow cancels completely, and crossing $e$ with its black midpoint on the left changes $h_\delta$ by $\mathbf{1}_{\{e \in M_1\}} - \mathbf{1}_{\{e \in M_2\}}$. The exterior-zero double-dimer height function is therefore
\[
h_\delta(x)
= \sum_{\substack{\gamma \in \mathcal{L}_\delta \\
f_\delta(x) \in \operatorname{int}(\gamma)}} \sigma_\gamma.
\]
Here we write $N_\delta(x)$ for the one-point nesting count and $N_\delta(x, y)$ for the shared two-point nesting count, which are defined by
\[
\begin{aligned}
N_\delta(x) &:= \#\{\gamma \in \mathcal{L}_\delta :
f_\delta(x) \in \operatorname{int}(\gamma)\}, \\
N_\delta(x, y) &:= \#\{\gamma \in \mathcal{L}_\delta :
f_\delta(x), f_\delta(y) \in \operatorname{int}(\gamma)\}.
\end{aligned}
\]
By \cite[eq. (2.3)]{BI25} we have the exact covariance identity $\mathbb{E}[h_\delta(x) h_\delta(y)] = \mathbb{E}[N_\delta(x, y)]$.

Let us record how our normalization matches the existing literature. In \cite[Appendix A.2, Theorem 5.1, Remark 5.2]{BLR20}, one takes $G_D^{\mathrm{BLR}} = 2\pi G_D$ and $\chi = 1/\sqrt{2}$, so
\[
\frac{1}{2\pi}\bigl(h^{\#\delta} - \mathbb{E}[h^{\#\delta}]\bigr)
\;\Longrightarrow\; \frac{1}{\sqrt{\pi}}\,\Gamma_D.
\]
On smooth Jordan approximations, \cite[Theorem 1.1]{Ken01} uses $h_\delta^{\mathrm{Ken}} = 4 h_{\delta, 1} \Rightarrow (4/\sqrt{\pi})\Gamma_D$. In the half-plane we combine the off-diagonal logarithmic domination of \cite[Lemma 2.8]{BI25} with the continuum $\mathrm{CLE}_4$ co-nesting identity $\mathbb{E}[N(x, y)] = \frac{2}{\pi} G_{\mathbb{H}}(x, y)$ from \cite[p. 6]{MWW15}. As we prove in Lemma 4.3(1) below, for all distinct $x, y \in \mathbb{H}$,
\[
\mathbb{E}[N_\delta(x, y)]
\;\longrightarrow\; \frac{2}{\pi} G_{\mathbb{H}}(x, y).
\]

On $\mathbb{C}_\delta = \delta\mathbb{Z}^2$, all cycles are almost surely finite (Lemma 2.2), and every cycle separating $f_\delta(x)$ from $f_\delta(0)$ crosses the finite dual path joining them. Both $\widetilde{h}_\delta(x) - \widetilde{h}_\delta(0)$ and the \emph{relative unsigned nesting count}
\[
N_\delta^{\mathrm{rel}}(x; 0) := \sum_{\gamma \in \mathcal{L}_\delta(\mathbb{C})} \Bigl(\mathbf{1}_{\{f_\delta(x) \in \operatorname{int}(\gamma)\}} - \mathbf{1}_{\{f_\delta(0) \in \operatorname{int}(\gamma)\}}\Bigr)
\]
are almost surely finite for every $x \in \mathbb{C}$. They define basepoint-independent distributions modulo additive constants via
\[
\begin{aligned} \langle \widetilde{h}_\delta(\mathbb{C}), \varphi\rangle &:= 2\lambda \sum_{\gamma \in \mathcal{L}_\delta(\mathbb{C})} \sigma_\gamma \int_{\operatorname{int}(\gamma)} \varphi(x)\,dx, \\ \langle \phi_\delta^{\mathrm{rel}}(\mathbb{C}), \varphi\rangle &:= \int_{\mathbb{C}} \varphi(x)\,N_\delta^{\mathrm{rel}}(x; 0)\,dx \qquad \bigl(\varphi \in C_{c,0}^\infty(\mathbb{C})\bigr). \end{aligned}
\]

Our Sobolev conventions follow \cite[Section 4.1]{BI25} and \cite[Section 5.2]{BLR20}. On a relatively compact open set $K \Subset \Omega$ with $s > 0$, we put $\|f\|_{H^{-s}(K)} := \sup\{|\langle f, \varphi\rangle| : \varphi \in C_c^\infty(K),\, \|\varphi\|_{H^s(\mathbb{C})} \le 1\}$. We equip $H^{-s}_{\mathrm{loc}}(\Omega)$ with the Fr\'echet topology generated by $\|\cdot\|_{H^{-s}(K_n)}$ along an exhaustion $K_n \uparrow \Omega$. On the whole plane modulo constants, $H^{-s}_0(K)$ is the dual of $C_{c,0}^\infty(K)$ with respect to $\|\cdot\|_{H^s(\mathbb{C})}$, and the resulting Fr\'echet space is $H^{-s}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R}$. Finally, on a rectangle $R = (0, a) \times (0, b)$, let $(e_j, \lambda_j)$ be the $L^2(R)$-orthonormal Dirichlet eigenbasis of $-\Delta_R$. We then use the global spectral space $H^{-s}(R)$ of \cite[Section 5.2]{BLR20}, normed by $\|f\|_{H^{-s}(R)}^2 = \sum_{j \ge 1} \lambda_j^{-s} \langle f, e_j\rangle^2$.

\section{Proofs of Whole-Plane Comparison and Bounded-Domain Bridges}
\label{app:whole-bounded}

In this appendix we give the complete proofs deferred from Sections~2 and~3.

For $M > 0$ and $\delta > 0$ we define the lattice-aligned half-plane shift $s(M, \delta)$ and the shifted half-plane lattice by
\[
\begin{aligned}
s(M, \delta) &:= 2\delta\lceil M / (2\delta)\rceil + \delta, \\
\mathbb{H}_{s(M, \delta)} &:= \{z \in \mathbb{C} :
\operatorname{Im} z > -s(M, \delta)\}, \\
\mathbb{H}_{s(M, \delta), \delta} &:= \mathbb{H}_\delta - i s(M, \delta).
\end{aligned}
\]
Then $s(M, \delta) \ge M$ and $|s(M, \delta) - M| \le 3\delta$ are immediate, and we check directly that the vertical shift by $-i s(M, \delta)$ aligns the sublattices of $\mathbb{H}_\delta$ with $\delta\mathbb{Z}^2$:
\[
\begin{aligned}
G_\delta(\mathbb{H}) - i s(M, \delta)
&= 2\delta\mathbb{Z} \times
2\delta\mathbb{Z}_{\ge -\lceil M/(2\delta)\rceil} \subset G_\delta, \\
G_\delta^*(\mathbb{H}) - i s(M, \delta)
&= G_\delta^* \cap \mathbb{H}_{s(M, \delta)}, \\
\mathcal{M}_\delta(\mathbb{H}) - i s(M, \delta)
&= \mathcal{M}_\delta \cap \mathbb{H}_{s(M, \delta)}.
\end{aligned}
\]
Here $G_\delta(\mathbb{H}) = (0, \delta) + 2\delta\mathbb{Z} \times 2\delta\mathbb{Z}_{\ge 0}$ and $G_\delta = 2\delta\mathbb{Z}^2$. The shift carries the checkerboard coloring of $\mathbb{H}_\delta$ onto the full-plane lattice. Swapping the two matching labels globally leaves the paired double-dimer law unchanged.

\begin{proof}[Proof of Proposition~\ref{prop:2.1}]
By scale invariance of $\delta\mathbb{Z}^2$ we may take $r_0 = 1$. If $z_0$ is not on the coarse grid, we replace it by a nearest site $z_0' \in G_\delta$, where $|z_0' - z_0| \le 2\delta < 1/5$, so that $B(z_0, 1) \subset B(z_0', 2)$ and $B(z_0', M - 1) \subset B(z_0, M)$. By translation invariance of $G_\delta$ it is enough to take $z_0' = 0$ and compare the matchings on $B(0, 2)$.

For (1) we apply Bannier--Laslier \cite[Lemma 5.5]{BL22} on the face-center lattice $G_\delta^*$, which satisfies \cite[Assumptions 2.1 and 2.2]{BL22}. By Lemma~\ref{lem:3.5} the superposition graph of \cite[Section 2.5]{BL22} is edge-for-edge our Temperleyan graph, and the proof of \cite[Lemma 5.5]{BL22} via \cite[Proposition 5.2]{BL22} gives a uniform threshold $\delta < \delta_*$. After we apply that lemma on $U = B(0, 3)$ with $\varepsilon' = \varepsilon/8$, we get universal constants $R_* = R_*(\varepsilon) > 4$ and $\delta_* = \delta_*(\varepsilon) \in (0, 1/10)$ such that whenever $\delta \in (0, \delta_*)$ and $D_1, D_2 \supset B(0, R_*)$ are domains (or the full plane), the single-dimer restriction laws $\nu_1^{(d)}, \nu_2^{(d)}$ on $B(0, 3)$ satisfy
\[
\begin{aligned}
\nu_1^{(d)}\!\left(1 - \varepsilon' \le \frac{d\nu_1^{(d)}}{d\nu_2^{(d)}} \le 1 + \varepsilon'\right) &\ge 1 - \varepsilon', \\
\nu_2^{(d)}\!\left(1 - \varepsilon' \le \frac{d\nu_1^{(d)}}{d\nu_2^{(d)}} \le 1 + \varepsilon'\right) &\ge 1 - \varepsilon'.
\end{aligned}
\]
When we integrate $(1 - d\nu_1^{(d)}/d\nu_2^{(d)})_+$ over the good event and bound the integrand by $1$ off it, we get $d_{\mathrm{TV}}(\nu_1^{(d)}, \nu_2^{(d)}) \le 2\varepsilon' = \varepsilon/4$. Setting
\[
M_0(\varepsilon) := \max(2 R_*(\varepsilon) + 2, 8), \qquad c_0(\varepsilon) := \delta_*(\varepsilon),
\]
we take $D_1 = P_\delta$ and $D_2 = \mathbb{C}$ with the canonical maximal-entropy Gibbs measure \cite[Section 8, p. 34]{Sch00}, \cite[Section 2]{BI25}. Using two independent copies of the optimal single-dimer coupling, we match both coverings on every fine-grid edge meeting $B(0, 2)$ with probability at least $1 - \varepsilon/2 > 1 - \varepsilon$.

For (2) we take $M \ge M_0(\varepsilon)$ and $\delta \in (0, c_0(\varepsilon))$, and for each $L \in 2\delta\mathbb{N}$ with $L > 2 s(M, \delta)$ we form the odd corner-rooted Temperleyan rectangle
\[
Q_{\delta, L} := [-L, L] \times [\delta - s(M, \delta),\, L + \delta - s(M, \delta)]
\]
whose lower-left coarse corner is deleted. As $L \to \infty$ the uniform double-dimer laws on $Q_{\delta, L}$ converge in local total variation to the shifted half-plane law on $\mathbb{H}_{s(M, \delta), \delta}$ \cite[Section 1.1 and Proposition 4.1]{Ope26}.

Since $s(M, \delta) \ge M \ge M_0(\varepsilon) > R_*(\varepsilon) + 2$ and $L > 2 s(M, \delta)$, the open interior of $Q_{\delta, L}$ contains $B(0, M - 1) \supset B(0, R_*(\varepsilon))$. By Part~1 we have
\[
d_{\mathrm{TV}}\!\Bigl(\bigl(M_{Q_{\delta, L}}^{(1)}, M_{Q_{\delta, L}}^{(2)}\bigr)\big|_{B(0, 2)},\; \bigl(M_\delta^{(1)}, M_\delta^{(2)}\bigr)\big|_{B(0, 2)}\Bigr) \le \frac{\varepsilon}{2}
\]
uniformly over all $L > 2 s(M, \delta)$. Letting $L \to \infty$ sends the finite-state law on $B(0, 2)$ in total variation to that of $\mathbb{H}_{s(M, \delta), \delta}$. Hence we get $d_{\mathrm{TV}} \le \varepsilon/2 < \varepsilon$ uniformly for all $M \ge M_0(\varepsilon)$ and $\delta \in (0, c_0(\varepsilon))$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:2.2}]
Given $r_0 > 0$ and $\varepsilon \in (0, 1)$, we write $C_0 := M_0(\varepsilon/4)$ for the constant of Proposition 2.1. For any radius $R_0 > 4 r_0$ we put $M := 2 C_0 R_0$ and take any mesh size
\[
0 < \delta < \min\bigl(2 c_0(\varepsilon/4) R_0,\, R_0/4\bigr).
\]
If we apply Proposition 2.1(2) at radius $2 R_0$ with tolerance $\varepsilon/4$, we couple the whole-plane pair $(M_\delta^{(1)}, M_\delta^{(2)})$ to the shifted half-plane pair on $\mathbb{H}_{s(M, \delta), \delta}$ so that both matchings agree on $B(0, 2 R_0)$ with probability at least $1 - \varepsilon/4$.

Since $\delta < R_0/4$ and $r_0 < R_0/4$, no doubled edge can cross the annulus $A(0; r_0, R_0)$. Whenever the agreement event holds and a component crosses $A(0; r_0, R_0)$, it starts with a simple path inside $B(0, R_0 + \delta) \subset B(0, 2 R_0)$. Since all half-plane components are almost surely finite \cite[Lemma 26]{Dub19}, that path lies in a finite cycle of $\mathcal{L}_\delta(\mathbb{H}_{s(M, \delta)})$. Rescaling space by $1/R_0$ and putting $\delta' := \delta / R_0$ (where $|s(M, \delta)/R_0 - 2 C_0| \le 3\delta'$), we get by a union bound that
\[
\begin{aligned}
\mathbb{P}_{\mathbb{C}_\delta}\!\bigl(\text{crosses } A(0; r_0, R_0)\bigr)
&\le \frac{\varepsilon}{4}
+ \mathbb{P}_{\mathbb{H}_{s(M, \delta)/R_0, \delta'}}\!\Bigl(
\exists\,\gamma \in \mathcal{L}_{\delta'} \\
&\qquad \text{meeting } B(0, r_0/R_0) \text{ and }
\widehat{\mathbb{C}} \setminus B(0, 1)\Bigr).
\end{aligned} \tag{2.2}
\]
Now we pass to $\delta' \downarrow 0$ for fixed $R_0 > 4 r_0$.

Here the limiting shifted half-plane $\mathbb{H}_{2 C_0}$ depends only on $\varepsilon$. After we push \cite[Theorem 1.1]{Ope26} forward along the globally Lipschitz M\"obius map $\Psi_{2 C_0}(w) = F^{-1}(w) - 2i C_0 : \overline{\mathbb{D}} \to \widehat{\mathbb{C}}$ and use $d_{\widehat{\mathbb{C}}}(z - ih, z) \le 2|h|$, we find that
\[
\mathcal{L}_{\delta'}(\mathbb{H}_{s(M, \delta)/R_0})
\;\Longrightarrow\; \mathrm{CLE}_4(\mathbb{H}_{2 C_0})
\quad \text{in } (\mathcal{X}(\widehat{\mathbb{C}}),
\rho_{\widehat{\mathbb{C}}})
\]
as $\delta' \downarrow 0$. Since the event that some loop meets both $\overline{B(0, 2r_0/R_0)}$ and $\widehat{\mathbb{C}} \setminus B(0, 1/2)$ is closed in $(\mathcal{X}(\widehat{\mathbb{C}}), \rho_{\widehat{\mathbb{C}}})$, applying the Portmanteau theorem to (2.2) yields
\[
\begin{aligned}
\limsup_{\delta \downarrow 0}
\mathbb{P}_{\mathbb{C}_\delta}\!\bigl(\text{crosses } A(0; r_0, R_0)\bigr)
&\le \frac{\varepsilon}{4}
+ \mathbb{P}_{\mathrm{CLE}_4(\mathbb{H}_{2 C_0})}\!\Bigl(
\exists\,\gamma \text{ meeting } \\
&\qquad \overline{B(0, 2r_0/R_0)} \text{ and }
\widehat{\mathbb{C}} \setminus B(0, 1/2)\Bigr).
\end{aligned}
\]
We next bound the continuum crossing term as $R_0 \to \infty$.

Every loop that meets both $\overline{B(0, 1/4)}$ and $\widehat{\mathbb{C}} \setminus B(0, 1/2)$ has chordal diameter bounded away from $0$, so its image under $\Psi_{2 C_0}^{-1}$ has disk diameter at least some $c(\varepsilon) > 0$. By disk macroscopic finiteness and almost-sure avoidance of $0 \in \mathbb{H}_{2 C_0}$ \cite[Proposition 1.3]{Ope26}, only finitely many loops of $\mathrm{CLE}_4(\mathbb{H}_{2 C_0})$ have disk diameter at least $c(\varepsilon)$ and none hits $0$. Hence the right-hand probability vanishes as $R_0 \to \infty$. We pick $R_0$ large enough to make it at most $\varepsilon/4$, which gives (2.1).

For Part 1 we may set $\delta = 1$ by scale invariance. Given $\varepsilon > 0$ and $\eta \in (0, 1/8)$, we put $r_0 = 1$ and pick $R_0 > \max(1/\eta, 1/c_0(\varepsilon/4), 4)$. Putting $\delta = 1$ in (2.2) gives $\delta' = 1/R_0 \downarrow 0$ and
\[
\begin{aligned}
\mathbb{P}_{\mathbb{Z}^2}\!\bigl(
\exists \text{ infinite path meeting } B(0, 1)\bigr)
&\le \frac{\varepsilon}{4} \\
&\quad + \mathbb{P}_{\mathbb{H}_{s(2 C_0 R_0, 1)/R_0, \delta'}}\!\bigl(
\text{crosses } A(0; \eta, 1)\bigr).
\end{aligned}
\]
When we take $\limsup_{R_0 \to \infty}$ via the Portmanteau theorem and then let $\eta \downarrow 0$ and $\varepsilon \downarrow 0$, we see that almost surely no infinite path meets $B(0, 1)$, and a countable union over integer translates finishes the proof.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:2.3}]
On loops inside any fixed disk $B(0, R')$, full-plane $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ is the total-variation limit of $\mathrm{CLE}_4(B(0, R''))$ as $R'' \to \infty$ \cite[Section 3.2]{KW16}, and its law is invariant under $z \mapsto 1/z$ \cite[Theorem 1]{KW16}. Almost surely all its loops are pairwise disjoint simple Jordan curves that avoid $0$ and $\infty$, and its two-sided nesting chain around $0$ (cf. \cite[Section 3.2]{KW16} and the proof of \cite[Lemma 2.6]{MWW15}) contains infinitely many loops around any disk $B(0, R_0)$.

First we prove (2). Given $R_0 > 0$ and $\varepsilon > 0$, we choose $R' > 2 R_0$ so that $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ has a loop inside $B(0, R')$ around $B(0, R_0)$ with probability at least $1 - \varepsilon/4$. Writing $\gamma_1^{(M)}$ for the outermost loop of $\mathrm{CLE}_4(\mathbb{H}_M)$ around $0$ and putting $D_1^{(M)} := \operatorname{int}(\gamma_1^{(M)})$, we see from scaling $\mathrm{CLE}_4(\mathbb{H}_M) \stackrel{d}{=} M \cdot \mathrm{CLE}_4(\mathbb{H}_1)$ that both $\operatorname{inrad}(0; D_1^{(M)})$ and $\rho(D_1^{(M)}) := \log\operatorname{CR}(0; D_1^{(M)})$ tend to $\infty$ in probability as $M \to \infty$.

Conditioned on $D_1^{(M)}$, the loops inside it are distributed as $\mathrm{CLE}_4(D_1^{(M)})$ \cite{SW12}. Whenever two bounded domains satisfy $\rho(D') \ge \rho(D)$, by \cite[Section 3.1 (immediately before Proposition 4) and Proposition 4]{KW16} we can couple $\mathrm{CLE}_4(D)$ and $\mathrm{CLE}_4(D')$ so that they agree identically inside a common loop $\gamma_{n_0}$ around $0$ in $D$, with
\[
\mathbb{P}\bigl(\rho(\operatorname{int}(\gamma_{n_0})) < \rho(D) - x\bigr) \;\xrightarrow{x \to \infty}\; 0
\]
uniformly over all such pairs $(D, D')$. We pick $x_0 = x_0(\varepsilon)$ large enough that this tail probability is at most $\varepsilon/4$. We then pick $M_*$ so that every $M \ge M_*$ satisfies
\[
\mathbb{P}\!\Bigl(B(0, R') \subset D_1^{(M)} \text{ and } \rho(D_1^{(M)}) \ge \log(4 R') + x_0\Bigr) \ge 1 - \frac{\varepsilon}{4}.
\]
For each $M \ge M_*$ we also pick a deterministic radius $R_1(M)$ so that
\[
\mathbb{P}\bigl(\rho(D_1^{(M)}) \le \log R_1(M)\bigr)
\ge 1 - \frac{\varepsilon}{8}.
\]
For any deterministic $R'' \ge R_1(M)$, on the intersection of those two good events we have
\[
\rho\bigl(B(0, R'')\bigr) = \log R'' \ge \rho(D_1^{(M)}).
\]
Applying \cite[Proposition 4]{KW16} to $\mathrm{CLE}_4(D_1^{(M)})$ and $\mathrm{CLE}_4(B(0, R''))$, we couple the two ensembles so that, outside an event of probability at most $\varepsilon/4$, they agree inside a common loop $\gamma_{n_0}$ with
\[
\operatorname{CR}\bigl(0; \operatorname{int}(\gamma_{n_0})\bigr) \ge 4 R'.
\]
By Koebe's $1/4$ theorem $\gamma_{n_0}$ surrounds $B(0, R')$. Adding the failure probabilities $\varepsilon/4 + \varepsilon/8 + \varepsilon/4 = 5\varepsilon/8$, we deduce that the loops inside $B(0, R')$ in $\mathrm{CLE}_4(\mathbb{H}_M)$ and $\mathrm{CLE}_4(B(0, R''))$ agree with probability at least $1 - 5\varepsilon/8$.

Now we let $R'' \to \infty$ via \cite[Section 3.2]{KW16}, where total-variation convergence on loops inside $B(0, R')$ transfers our coupling to $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ with failure probability at most $3\varepsilon/4$. If we intersect with the event that $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ has a separating loop $\gamma_* \subset B(0, R')$ around $B(0, R_0)$ (which fails with probability at most $\varepsilon/4$), we obtain the event $\mathcal{F}_{\mathrm{sep}}$ with $\mathbb{P}(\mathcal{F}_{\mathrm{sep}}) \ge 1 - \varepsilon$.

For (1), given $r_0 > 0$, the two-sided nesting chain gives almost surely a random radius $R > r_0$ and a loop $\gamma_* \subset B(0, R)$ around $B(0, r_0)$. By disjointness every loop of $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ meeting $B(0, r_0)$ lies in $\operatorname{int}(\gamma_*) \subset B(0, R)$, so picking $R_0$ with $\mathbb{P}(R > R_0) \le \varepsilon$ gives (2.3).

Finally, for any $\eta > 0$ we set $r := 8/\eta$, so that every loop $\gamma \subset \widehat{\mathbb{C}} \setminus B(0, r)$ satisfies
\[
\operatorname{diam}_{\widehat{\mathbb{C}}}(\gamma)
\le \frac{4}{r} = \frac{\eta}{2}.
\]
For each $R_0 \in \mathbb{N}$ total-variation convergence from $\mathrm{CLE}_4(B(0, R''))$ transfers the full-probability event that $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ has only finitely many loops of chordal diameter greater than $\eta$ inside $B(0, R_0)$. Since no loop outside $B(0, r)$ exceeds diameter $\eta/2$, combining this with (2.3) at radius $r$ and intersecting over $R_0 \in \mathbb{N}$ shows that $\mathrm{CLE}_4(\widehat{\mathbb{C}}) \in \mathcal{X}(\widehat{\mathbb{C}})$ almost surely.
\end{proof}

\begin{proof}[Proof of Theorem 2]
Write $d_{\mathrm{LP}}$ for the L\'evy--Prokhorov distance on laws on $(\mathcal{X}(\widehat{\mathbb{C}}), \rho_{\widehat{\mathbb{C}}})$, and take $\varepsilon \in (0, 1)$. Putting $r_0 := 10/\varepsilon$ ensures that every loop in $\widehat{\mathbb{C}} \setminus B(0, r_0)$ has half-spherical-diameter at most $2/r_0 = \varepsilon/5$. By Lemma 2.2(2) we pick $R_0 > 2 r_0$ with
\[
\limsup_{\delta \downarrow 0} \mathbb{P}_{\mathbb{C}_\delta}\!\Bigl(\exists\,\gamma \in \mathcal{L}_\delta(\mathbb{C}) \text{ meeting } B(0, r_0) \text{ and } \mathbb{C} \setminus B(0, R_0)\Bigr) \le \frac{\varepsilon}{10}, \tag{2.4}
\]
and we then choose $M > 0$ large enough that both $M \ge M_0(\varepsilon/8) \cdot (2 R_0)$ (from Proposition 2.1(2)) and $M \ge M_*(R_0, \varepsilon/5)$ (from Lemma 2.3(2)) hold.

First we compare $\mathcal{L}_\delta(\mathbb{C})$ with $\mathcal{L}_\delta(\mathbb{H}_{s(M, \delta)})$. By Proposition 2.1(2) at radius $2 R_0$ and tolerance $\varepsilon/8$, whenever $\delta \in (0, c_0(\varepsilon/8) \cdot 2 R_0)$ we couple $(M_\delta^{(1)}, M_\delta^{(2)})$ on $\mathbb{C}_\delta$ and $\mathbb{H}_{s(M, \delta), \delta}$ so that they agree on $B(0, 2 R_0)$ on an event $\mathcal{E}_1$ of probability at least $1 - \varepsilon/8$. Writing $\mathcal{E}_2$ for the complement of the crossing event in (2.4), we have $\mathbb{P}(\mathcal{E}_2) \ge 1 - \varepsilon/8$ for all small $\delta$, and hence $\mathbb{P}(\mathcal{E}_1 \cap \mathcal{E}_2) \ge 1 - \varepsilon/4$.

On $\mathcal{E}_1 \cap \mathcal{E}_2$ every loop in either ensemble that meets $B(0, r_0)$ stays inside $B(0, R_0) \subset B(0, 2 R_0)$ and lies in the other ensemble as well. After we match those shared loops at cost $0$, the unmatched loops all lie outside $B(0, r_0)$ and each has half-spherical-diameter at most $\varepsilon/5$. Hence we obtain
\[
d_{\mathrm{LP}}\!\Bigl(\operatorname{Law}\bigl(\mathcal{L}_\delta(\mathbb{C})\bigr),\; \operatorname{Law}\bigl(\mathcal{L}_\delta(\mathbb{H}_{s(M, \delta)})\bigr)\Bigr) \le \frac{\varepsilon}{4}.
\]

Next we compare $\mathcal{L}_\delta(\mathbb{H}_{s(M, \delta)})$ with $\mathrm{CLE}_4(\mathbb{H}_M)$. Since the M\"obius map $\Psi_M(w) = F^{-1}(w) - i M : \overline{\mathbb{D}} \to \widehat{\mathbb{C}}$ is globally Lipschitz, \cite[Theorem 1.1]{Ope26} and continuous mapping yield $\Psi_M(F(\mathcal{L}_\delta(\mathbb{H}))) \Rightarrow \mathrm{CLE}_4(\mathbb{H}_M)$ in $(\mathcal{X}(\widehat{\mathbb{C}}), \rho_{\widehat{\mathbb{C}}})$. Since $|s(M, \delta) - M| \le 3\delta$, we have $d_{\widehat{\mathbb{C}}}(z - i s(M, \delta), z - i M) \le 6\delta$, which gives the deterministic bound
\[
\rho_{\widehat{\mathbb{C}}}\bigl(
\mathcal{L}_\delta(\mathbb{H}_{s(M, \delta)}),\;
\Psi_M(F(\mathcal{L}_\delta(\mathbb{H})))\bigr) \le 6\delta \to 0.
\]
Hence for all small $\delta > 0$ we get
\[
d_{\mathrm{LP}}\!\Bigl(
\operatorname{Law}(\mathcal{L}_\delta(\mathbb{H}_{s(M, \delta)})),\;
\operatorname{Law}(\mathrm{CLE}_4(\mathbb{H}_M))
\Bigr) \le \frac{\varepsilon}{4}.
\]
Now we compare $\mathrm{CLE}_4(\mathbb{H}_M)$ with $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ via the event $\mathcal{F}_{\mathrm{sep}}$ of Lemma 2.3(2), which has probability at least $1 - \varepsilon/5$. On $\mathcal{F}_{\mathrm{sep}}$ the two ensembles share a separating loop $\gamma_*$ around $B(0, R_0) \supset B(0, r_0)$ and coincide inside $\operatorname{int}(\gamma_*)$. By disjointness every loop of either ensemble meeting $B(0, r_0)$ stays inside $\operatorname{int}(\gamma_*)$ and matches at zero cost. Meanwhile every unmatched loop lies outside $B(0, r_0)$ and has half-spherical-diameter at most $\varepsilon/5$. Thus we get
\[
d_{\mathrm{LP}}\!\Bigl(
\operatorname{Law}\bigl(\mathrm{CLE}_4(\mathbb{H}_M)\bigr),\;
\operatorname{Law}\bigl(\mathrm{CLE}_4(\widehat{\mathbb{C}})\bigr)
\Bigr) \le \frac{\varepsilon}{4}.
\]
Summing these three L\'evy--Prokhorov bounds by the triangle inequality gives
\[
d_{\mathrm{LP}}\!\Bigl(
\operatorname{Law}\bigl(\mathcal{L}_\delta(\mathbb{C})\bigr),\;
\operatorname{Law}\bigl(\mathrm{CLE}_4(\widehat{\mathbb{C}})\bigr)
\Bigr) \le \frac{3\varepsilon}{4} < \varepsilon
\]
for all small $\delta > 0$, proving $\mathcal{L}_\delta(\mathbb{C}) \Rightarrow \mathrm{CLE}_4(\widehat{\mathbb{C}})$.

We now check uniform tightness on $(0, 1]$ and M\"obius invariance. At $\delta = 1$, Lemma 2.2(1) and local lattice finiteness imply $\mathcal{L}_1(\mathbb{C}) \in \mathcal{X}(\widehat{\mathbb{C}})$ almost surely, so its law is tight on the Polish space $\mathcal{X}(\widehat{\mathbb{C}})$. For any $a_0 > 0$, joint continuity of $(a, z) \mapsto a z$ on $[a_0, 1] \times \widehat{\mathbb{C}}$ gives uniform tightness of $\{\mathcal{L}_\delta(\mathbb{C})\}_{\delta \in [a_0, 1]}$, and weak convergence as $\delta \downarrow 0$ extends tightness to all $\delta \in (0, 1]$. For any $\Psi \in \mathrm{PSL}_2(\mathbb{C})$, since $\Psi$ is globally Lipschitz on $(\widehat{\mathbb{C}}, d_{\widehat{\mathbb{C}}})$, continuous mapping and \cite[Theorem 1]{KW16} yield
\[
\Psi\bigl(\mathcal{L}_\delta(\mathbb{C})\bigr)
\;\Longrightarrow\; \Psi\bigl(\mathrm{CLE}_4(\widehat{\mathbb{C}})\bigr)
\;\stackrel{d}{=}\; \mathrm{CLE}_4(\widehat{\mathbb{C}}).
\]
We finish by proving total-variation convergence of the spherical reduced lamination.

For distinct points $z_1, \dots, z_r \in \mathbb{C}$ with $r \ge 3$, we put $P := \{z_1, \dots, z_r, \infty\}$ (where $|P| \ge 4$) and set
\[
d_{\min} := \min_{x \neq y \in P} d_{\widehat{\mathbb{C}}}(x, y) > 0,
\qquad \eta_0 := \frac{d_{\min}}{4} > 0.
\]
Whenever a simple closed curve $\gamma \subset \widehat{\mathbb{C}} \setminus P$ has $\operatorname{diam}_{\widehat{\mathbb{C}}}(\gamma) < \eta_0$, it lies in a closed spherical cap $\overline{B_{\widehat{\mathbb{C}}}(p, \eta_0)}$ whose complement in $\widehat{\mathbb{C}}$ is connected, and the component of $\widehat{\mathbb{C}} \setminus \gamma$ inside that cap has chordal diameter at most $2\eta_0 < d_{\min}$. Hence it contains at most one point of $P$. Thus every such loop is contractible or peripheral and drops out of the spherical reduced lamination on $\widehat{\mathbb{C}} \setminus P$.

Conversely, let
\[
\mathcal{F} := \bigl\{\gamma \in \mathrm{CLE}_4(\widehat{\mathbb{C}}) :
\operatorname{diam}_{\widehat{\mathbb{C}}}(\gamma) \ge \eta_0 / 2\bigr\}.
\]
Almost surely $\mathcal{F}$ is a finite family of disjoint simple Jordan curves missing $P$. By the Schoenflies theorem, each $\gamma \in \mathcal{F}$ sits inside an open annular collar $A(\gamma) \subset \widehat{\mathbb{C}} \setminus P$, pairwise disjoint with closures off $P$. When $\mathcal{F}$ is nonempty, pick $2\sigma \in (0, \eta_0/2)$ with
\[
\begin{aligned}
2\sigma &< \min_{\gamma \in \mathcal{F}}
d_{\widehat{\mathbb{C}}}\bigl(\gamma,\,
\widehat{\mathbb{C}} \setminus A(\gamma)\bigr), \\
2\sigma &< \min_{\gamma \neq \gamma' \in \mathcal{F}}
d_{\widehat{\mathbb{C}}}(\gamma, \gamma'), \\
2\sigma &< \min_{p \in P}
d_{\widehat{\mathbb{C}}}\Bigl(p,\,
\bigcup_{\gamma \in \mathcal{F}} A(\gamma)\Bigr).
\end{aligned}
\]
We drop the second minimum when $|\mathcal{F}| = 1$, and we choose any $\sigma \in (0, \eta_0/4)$ when $\mathcal{F} = \emptyset$.

Now we pass to a Skorokhod realization on which $\mathcal{L}_\delta(\mathbb{C}) \to \mathrm{CLE}_4(\widehat{\mathbb{C}})$ almost surely. The collection $\mathcal{L}_\delta(\mathbb{C})$ consists of pairwise disjoint simple loops that do not meet $P_\delta = \{z_1^\delta, \dots, z_r^\delta, \infty\}$. Here we take $\delta$ small enough that
\[
\rho_{\widehat{\mathbb{C}}}\bigl(\mathcal{L}_\delta(\mathbb{C}),
\mathrm{CLE}_4(\widehat{\mathbb{C}})\bigr) < \frac{\sigma}{4},
\qquad
\max_j d_{\widehat{\mathbb{C}}}(z_j^\delta, z_j) < \frac{\sigma}{4}.
\]
Then we move $P_\delta$ onto $P$ by small homeomorphisms that are supported inside disjoint caps of radius $\sigma/2$ around the points of $P$ and leave all collars $A(\gamma)$ pointwise fixed.

Under the loop matching every curve $\gamma \in \mathcal{F}$ pairs within distance $\sigma/4$ to a simple loop $\gamma_\delta \subset A(\gamma)$. By joining aligned parametrizations with short pointwise geodesics, we check that $\gamma_\delta$ is homotopic to $\gamma$ inside $A(\gamma)$. Since an essential simple core cuts an annulus into two annuli, $\gamma_\delta$ is isotopic to the standard core, and we apply these isotopies simultaneously across the disjoint collars. Any remaining loop $\gamma' \in \mathcal{L}_\delta(\mathbb{C})$ satisfies
\[
\operatorname{diam}_{\widehat{\mathbb{C}}}(\gamma')
< \frac{\eta_0}{2} + \frac{\sigma}{2} < \eta_0.
\]
The points of $P_\delta$ are separated by strictly more than $2\eta_0$. Hence no such $\gamma'$ can enclose two points of $P_\delta$, which means that it is either null-homotopic or peripheral. Almost surely the spherical reduced lamination stabilizes for all sufficiently small $\delta$. Weak convergence on this countable discrete space follows, which is equivalent to total-variation convergence.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:3.1}]
Below we check the fine-edge increments and the boundary value next to $r_\delta$. Here we pick a center-to-midpoint half-edge $e$ incident to $v$, whose two adjacent fine faces share the center $v$. As $z$ crosses the open half-edge with the black midpoint on its left, we meet $B_i(v)$ if and only if $e$ is the outgoing step from $v$. Since $B_i(v)$ runs from $v$ toward the midpoint, its orientation is opposite to the $M_1$-orientation (from the black midpoint to the white center $v$), and we find the jump
\[
-\Delta W = \mathbf{1}_{\{e \in M_1\}} - \mathbf{1}_{\{e \in M_2\}},
\]
which matches the double-height increment across $e$.

Next we consider a primal-to-midpoint half-edge $p m$ separating fine faces with adjacent centers $v$ and $w$. The open segment $p m$ does not hit any dual path or boundary arc. Along $p m$ we write the difference of winding numbers as
\[
\begin{aligned}
W(v, \cdot) - W(w, \cdot)
&= \operatorname{wind}\bigl(B_1(v) - B_1(w) + [w, v], \cdot\bigr) \\
&\quad - \operatorname{wind}\bigl(B_2(v) - B_2(w) + [w, v], \cdot\bigr).
\end{aligned}
\]
If the dual edge $[w, v]$ lies in the dual tree $T_i^*$, then $B_i(v) - B_i(w) + [w, v]$ cancels identically.

Suppose instead that $[w, v] \notin T_i^*$. After we cancel common tails, what remains is the oriented dual fundamental cycle of the primal edge $e$ crossed by $[w, v]$. If the two branches exit separately, that cycle closes along the boundary arc that does not hit $r_\delta$. The face adjacent to $p$ is in the bounded interior of the cycle if and only if $e \in T_i$ points from $p$ toward the component of $r_\delta$, which means that $p$ is matched to $m$ in $M_i$. Thus we have
\[
\operatorname{wind}\bigl(B_i(v) - B_i(w) + [w, v], \cdot\bigr)
= \pm \mathbf{1}_{\{pm \in M_i\}},
\]
where the sign is $+1$ when $p$ lies to the left of $w \to v$ and $-1$ otherwise. If we rotate the picture so that $p$ lies west of $m$ and $v$ lies north of $m$, the difference of the two indices is minus the double-height increment from the $w$ face to the $v$ face.

On any fine face incident to $r_\delta$, the terminal boundary segments shared by $B_1(v)$ and $B_2(v)$ cancel out. If we draw the boundary arcs along the physical boundary, we can run a ray from $z$ through $r_\delta$ out to the connected exterior so that it does not hit the remaining closed chain, and we find
\[
W(v, z) = 0 = h_\delta(z)
\]
and matches the exterior-zero value of $h_\delta$ next to $r_\delta$. Since the fine faces of $\overline{P_\delta}$ are connected across interior fine half-edges, we conclude that (3.1) holds on every fine face of $P_\delta$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:3.4}]
With fewer than two punctures the statement is vacuous, so we may assume there are at least two punctures. Here we pick a conformal map $\phi : D \to \mathbb{H}$ that sends the limiting mark to $\infty$, and we choose disjoint simple cuts joining the punctures to distinct open-side endpoints away from the mark and corners. In a disk we build these cuts and straighten them near the boundary so that they are compact and regular. By Schwarz reflection their $\phi$-images are regular up to $\partial\mathbb{H}$, and we put the image punctures and cuts into case 3 of Lemma~\ref{lem:3.2}.

At any fixed mesh $\delta$ we pick $L = L(\delta) \ge 1/\delta$ large enough that the case 3 reduced lamination law approximates the half-plane law on $\mathbb{H}_\delta$:
\[
d_{\mathrm{TV}}\bigl(\mathbb{P}_{L(\delta), \delta}^{\mathrm{red}},\,
\mathbb{P}_{\mathbb{H}, \delta}^{\mathrm{red}}\bigr) < \delta.
\]
Here we do not need uniformity in $\delta$. Only loops crossing the finitely many cut edges enter the reduced lamination, and every half-plane component that meets those edges is almost surely finite \cite[Section 1.1]{Ope26}. By local matching convergence on a large buffered box we therefore couple the two laws with failure probability below $\delta$.

Here we place both finite graphs in the same punctured-disk coordinates and write $\Delta_\delta$ for the difference of their correlators from Lemma~\ref{lem:3.3}. Then $\Delta_\delta$ is an entire conjugation-invariant function on $X_{\mathrm{unip}}$ that converges to $0$ uniformly on compact subsets. Since any discarded loop contributes trace $2$, we get the coefficient
\[
2^{-\#\Gamma}
\bigl(\mathbb{P}_{D,\delta}(\Gamma) - \mathbb{P}_{L,\delta}(\Gamma)\bigr)
\]
at $f_\Gamma = \prod_{\gamma \in \Gamma} \operatorname{Tr}\rho(\gamma)$ in the finite trace expansion of $\Delta_\delta$, where $\#\Gamma$ is the number of loop components.

Here we triangulate the punctured disk with edge set $E$, and we write $|\Gamma|$ for the minimal number of crossings of $\Gamma$ with $E$. By the analytic coefficient estimate \cite[Theorem 1.4, (1.7)]{BC21}, which is proved in Section~5 of \cite{BC21} with no dimer input, for any $R > 2$ we find a constant $C_R$ and a compact set $K_R \subset X_{\mathrm{unip}}$, both independent of $\delta$ and $\Gamma$, such that
\[
\bigl|\mathbb{P}_{D,\delta}(\Gamma) - \mathbb{P}_{L,\delta}(\Gamma)\bigr|
\le C_R (2/R)^{|\Gamma|} \sup_{K_R} |\Delta_\delta|.
\]
Any loop that does not cross $E$ is contractible, so we have $\#\Gamma \le |\Gamma|$ and uniqueness applies to these finite trace polynomials. By the intersection-vector coding of \cite[Section 3.2]{BC21} there are at most $(1 + n)^{|E|}$ laminations of complexity $n$, and when we sum over $n \ge 0$ at any fixed $R > 2$ we get
\[
\begin{aligned}
\sum_{\Gamma}
\bigl|\mathbb{P}_{D,\delta}(\Gamma) - \mathbb{P}_{L,\delta}(\Gamma)\bigr|
&\le C_R \sup_{K_R} |\Delta_\delta|
\sum_{n=0}^{\infty} (1 + n)^{|E|} (2/R)^n \\
&\longrightarrow\; 0,
\end{aligned}
\]
so that the total-variation distance between the two finite laws tends to zero as $\delta \downarrow 0$.

By \cite[Theorem 1.1]{Ope26} the half-plane reduced lamination converges to that of $\mathrm{CLE}_4(\mathbb{H})$. In disk coordinates we pass to an almost surely convergent realization and write $s_{\min} > 0$ for the minimum limiting spacing between punctures. For small $\delta$ any loop $\gamma$ enclosing at least two punctures satisfies
\[
\operatorname{diam}(\gamma) \ge \tfrac12 s_{\min},
\]
but only finitely many limiting loops exceed a smaller threshold and none of them hits a puncture. Then we move the discrete punctures onto their limits by homeomorphisms supported in small disjoint disks, so that matched curves are uniformly close and are freely homotopic by straight-line homotopy off the punctures. The reduced laminations therefore agree eventually, and by conformal invariance of nested $\mathrm{CLE}_4$ we pull the limit back to $D$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:3.5}]
Here we apply \cite[Section 2.1]{BL22} to the coarse face-center lattice
\[
G_\delta^* = (\delta, \delta) + 2\delta\mathbb{Z}^2,
\]
which satisfies \cite[Assumptions 2.1 and 2.2]{BL22}. Here we view a simple coarse-grid polygon $P_\delta$ as a Jordan domain whose marked boundary point is $r_\delta$. Every coarse primal edge of $\partial P_\delta$ is crossed at its midpoint by a single dual edge of $G_\delta^*$, with no coincident exits or disconnected components. In \cite[Section 2.5]{BL22} the cyclic list of boundary exits has one gap per coarse primal vertex of $\partial P_\delta$. When we place the marked prime end in the gap of $r_\delta$, we select $r_\delta$ as the reference dual vertex in the convention of \cite{BL22}.

When we contract the deterministic boundary travel along $\partial P_\delta$ to the mark, the law of all interior oriented wired branches is unchanged. Then we delete both the boundary primal vertices of \cite{BL22}, which form our wired exterior $f_\infty$, and the reference dual vertex $r_\delta$, so that the remaining superposition graph has vertex set
\[
V_{\mathrm{sup}}
= \bigl(G_\delta^* \cap P_\delta\bigr)
\cup \bigl((G_\delta \cap \overline{P_\delta}) \setminus \{r_\delta\}\bigr)
\cup \bigl(\mathcal{M}_\delta \cap \overline{P_\delta}\bigr).
\]
Its edges carry unit weights up to a common constant factor per face center, hence by \cite[Theorem 2.23]{BL22} and \cite[Theorem 1]{KPW00} we recover the exact same uniform matching law on $(P_\delta, r_\delta)$. The same identification holds on the realized continuum rectangle $R_{\mathrm{amb}, \delta}^{\mathrm{poly}}$ of $R_{\mathrm{amb}, \delta}$, which is $O(\delta)$-close to $(R_{\mathrm{amb}}, x_R)$.

Given $\varepsilon > 0$, we pick a simply connected open set $V$ with $U' \Subset V \Subset \Omega$, and we let $f_{\mathrm{Riem}} : \mathbb{D} \to \Omega$ be a Riemann map that extends continuously to $\overline{\mathbb{D}}$ with $f_{\mathrm{Riem}}(1) = x_{\mathrm{ref}}$ \cite[Theorem 2.17]{BL22}. Here we write $r_0 = r_0(U', V, \varepsilon) > 0$ for the threshold of \cite[Lemma 5.4]{BL22} at tolerance $\varepsilon/8$, and we choose $s \in (0, 1)$ close enough to $1$ that the fixed smooth Jordan domain satisfies
\[
\begin{aligned}
D_{\mathrm{sm}} &:= f_{\mathrm{Riem}}(s\mathbb{D}),
\qquad x_{\mathrm{sm}} := f_{\mathrm{Riem}}(s), \\
U' &\Subset V \Subset D_{\mathrm{sm}} \Subset \Omega.
\end{aligned}
\]
By \cite[Lemma 2.19]{BL22}, $(D_{\mathrm{sm}}, x_{\mathrm{sm}})$ is $(r_0/2)$-close to $(\Omega, x_{\mathrm{ref}})$.

For all small $\delta$, $(P_\delta, r_\delta)$ is $r_0$-close to $(D_{\mathrm{sm}}, x_{\mathrm{sm}})$, so we bound the distance on $U'$ by \cite[Lemma 5.4]{BL22}. In the same way we apply \cite[Lemma 5.4]{BL22} to $(R_{\mathrm{amb}, \delta}^{\mathrm{poly}}, r_{R_\delta})$ and $(R_{\mathrm{amb}}, x_R)$ with arbitrarily small tolerance, and together we get on $U'$
\[
\begin{aligned}
d_{\mathrm{TV}}\bigl(\nu_{P_\delta}^{(d)},
\nu_{D_{\mathrm{sm}}}^{(d)}\bigr) &\le \frac{\varepsilon}{4}, \\
d_{\mathrm{TV}}\bigl(\nu_{R_{\mathrm{amb}, \delta}}^{(d)},
\nu_{R_{\mathrm{amb}}}^{(d)}\bigr) &= o(1).
\end{aligned}
\]
Now we apply \cite[Theorem 5.3]{BL22} between the fixed Jordan domains $(D_{\mathrm{sm}}, x_{\mathrm{sm}})$ and $(R_{\mathrm{amb}}, x_R)$ on $U' \Subset D_{\mathrm{sm}} \cap R_{\mathrm{amb}}$, which gives $C_\varepsilon > 0$ such that the event
\[
G_\varepsilon :=
\left\{\frac{d\nu_{D_{\mathrm{sm}}}^{(d)}}
{d\nu_{R_{\mathrm{amb}}}^{(d)}} \le C_\varepsilon\right\}
\]
satisfies $\nu_{D_{\mathrm{sm}}}^{(d)}(G_\varepsilon) \ge 1 - \varepsilon/2$ for all small $\delta$.

On the two-copy product measure we bound $f \in [0, 1]$ by $1$ off $G_\varepsilon \times G_\varepsilon$ and by $C_\varepsilon^2$ times the $\nu_{R_{\mathrm{amb}}}^{(d)} \otimes \nu_{R_{\mathrm{amb}}}^{(d)}$ density on $G_\varepsilon \times G_\varepsilon$. Since $1 - (1 - \varepsilon/2)^2 \le \varepsilon$, we get
\[
\begin{aligned}
\mathbb{E}_{D_{\mathrm{sm}}}^{\otimes 2}[f]
&\le \varepsilon
+ C_\varepsilon^2\, \mathbb{E}_{R_{\mathrm{amb}}}^{\otimes 2}[f].
\end{aligned}
\]
When we add the two-copy total-variation errors $\varepsilon/2$ and $C_\varepsilon^2 \cdot o(1) = o_\varepsilon(1)$, we obtain $\frac{3}{2}\varepsilon + C_\varepsilon^2\, \mathbb{E}_{R_{\mathrm{amb}, \delta}}^{\otimes 2}[f] + o_\varepsilon(1)$, which proves (3.2).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:3.6}]
Here we enlarge $K$ to a connected closed conformal disk $K' = g^{-1}(\overline{D}_{r_0}) \Subset \Omega$ that contains $o$ and an open neighborhood of $K$. Inside $\operatorname{int}(K')$ we choose an anchor fine face whose center is $z_n \to z_0 = o$, and we write $v_n \in G_{\delta_n}^* \cap K'$ for its incident coarse face center. We prove the claim in four steps.

\emph{Uniform conformal diameter bound on terminal paths.} Since $P_n$ and $P_n'$ converge to $\Omega$ in the Carath\'eodory kernel sense from $o$, both $\operatorname{dist}(o, \partial P_n)$ and $\operatorname{dist}(o, \partial P_n')$ are bounded below by a fixed $r_{\mathrm{in}} > 0$. For any simple polygon $P$ whose normalized map $q : P \to \mathbb{D}$ satisfies $q(o) = 0$ and $\operatorname{dist}(o, \partial P) \ge r_{\mathrm{in}}$, and for any $b \in \partial P$ and $s \in (0, \min(e^{-16\pi^2}, r_{\mathrm{in}}^2/16))$, we set
\[
L(\rho) := \int_{\partial B(b, \rho) \cap P} |q'(z)|\,|dz|
\qquad \bigl(\rho \in (s, \sqrt{s})\bigr).
\]
Since $\iint_P |q'|^2 = \pi$, by polar Cauchy--Schwarz we bound the logarithmic integral of $L(\rho)^2$ and find a radius $\rho \in (s, \sqrt{s})$ such that
\[
\int_s^{\sqrt{s}} L(\rho)^2\,\frac{d\rho}{\rho} \le 2\pi^2,
\qquad L(\rho) \le \frac{2\pi}{\sqrt{\log(1/s)}} =: \ell(s) \to 0.
\]
Since $P$ is simply connected and $b \notin P$, no full circle $\partial B(b, \rho)$ is inside $P$. Every component of $\partial B(b, \rho) \cap P$ is an open arc whose $q$-image joins two points of $\partial\mathbb{D}$, has length at most $\ell(s)$, and has modulus at least $1 - \ell(s)$.

Now we take $z \in P \cap B(b, s)$. The curve $q^{-1}([0, q(z)])$ runs from $o \notin B(b, \sqrt{s})$ to $z$, so it crosses one of these arcs. Hence we have
\[
|q(z)| \ge 1 - \ell(s),
\]
and $\arg(q(z))$ lies in the union of the radial projections of the image arcs, whose total angular measure is at most $\ell(s)/(1 - \ell(s))$. Since there are only finitely many arcs, we take closures so that both bounds extend to $\overline{P} \cap B(b, s)$. Any connected path $\gamma \subset \overline{P} \cap B(b, s)$ has a connected angular projection whose span is at most $\ell(s)/(1 - \ell(s))$, hence we deduce
\[
\operatorname{diam}(q(\gamma)) \le 2\ell(s) + \frac{\ell(s)}{1 - \ell(s)}
=: \omega(s) \;\xrightarrow{s \downarrow 0}\; 0
\]
uniformly over all such polygons $P$ and all $b \in \partial P$.

\emph{Common raw walks up to small separated terminal balls.} Here we take a finite list of interior face-center starts $x_{n, 1}, \dots, x_{n, m} \in G_{\delta_n}^*$ that converge to points $x_1, \dots, x_m$ in a fixed compact subset of $\Omega$, where $x_{n, 1} = v_n$. From $x_{n, i}$ we run an independent unrestricted SRW $X_n^i$ on $G_{\delta_n}^*$ with shared step increments in $P_n$ and $P_n'$. Under diffusive rescaling, by Donsker's invariance principle and Skorokhod's theorem along a subsequence, we couple these walks to independent planar Brownian motions $(B^1, \dots, B^m)$ started at $(x_1, \dots, x_m)$, so that
\[
(X_n^1, \dots, X_n^m) \;\longrightarrow\; (B^1, \dots, B^m)
\qquad \text{a.s.}
\]
uniformly on bounded time intervals.

Here we write $\tau_D^i$ for the exit time of $B^i$ from $\Omega$, and we write $\tau_n^i, \tau_n^{\prime i}$ for the exit times of $X_n^i$ from $P_n$ and $P_n'$, where we stop an exiting edge at its boundary midpoint. Every compact subset of $\Omega$ is eventually inside $P_n \cap P_n'$, so we get
\[
\liminf_{n \to \infty} \min(\tau_n^i, \tau_n^{\prime i}) \ge \tau_D^i
\qquad \text{a.s.}
\]
In the opposite direction, Carath\'eodory maximality gives
\[
\begin{aligned}
\sup_{y \in \partial\Omega} \operatorname{dist}(y, P_n^c) &\to 0, \\
\sup_{y \in \partial\Omega} \operatorname{dist}(y, P_n^{\prime c}) &\to 0.
\end{aligned}
\]
Indeed, if a fixed ball around a boundary cluster point remained inside $P_n$ along a subsequence, that ball would enlarge the kernel.

Here we let $\sigma_s^i$ be the first vertex time when $X_n^i$ first comes within distance $2s$ of $\partial\Omega$. With high probability this time is at most $\tau_D^i + o(1)$, and for large $n$ the unbounded connected set $P_n^c$ meets $B(X_n^i(\sigma_s^i), 3s)$. By the strong Markov property and the Beurling estimate \cite[Lemma 2.4]{BL22} we deduce that the walk exits $P_n$ before leaving $B(X_n^i(\sigma_s^i), \sqrt{s})$ with probability $1 - o_s(1)$. From the squared-distance martingale we also bound the expected diffusive exit time from that $\sqrt{s}$-ball by $O(s)$, and along a further subsequence we find
\[
\tau_n^i \to \tau_D^i, \qquad \tau_n^{\prime i} \to \tau_D^i,
\qquad X_n^i[0, \tau_n^i] \to B^i[0, \tau_D^i] \quad \text{a.s.},
\]
and the same uniform convergence holds for $X_n^i[0, \tau_n^{\prime i}]$.

Points are polar for planar Brownian motion, so almost surely the exit points $b_i := B^i(\tau_D^i) \in \partial\Omega$ are pairwise distinct and no $b_i$ lies on another stopped path $B^j[0, \tau_D^j]$. By conformal invariance, $g(B^i(t))$ converges as $t \uparrow \tau_D^i$ to independent atomless exit angles $\zeta_1, \dots, \zeta_m \in \partial\mathbb{D}$ that are pairwise distinct and different from $\xi$. Here we pick $t_0 < \tau_D^i$ so that $|g(B^i(t_0)) - \zeta_i|$ is small and $B^i[t_0, \tau_D^i] \subset B(b_i, s/2)$. From local uniform convergence $g_n \to g$ at $B^i(t_0) \in \Omega$ and the first step applied to the connected tail $X_n^i[t_0, \tau_n^i] \subset B(X_n^i(\tau_n^i), 2s)$, we deduce
\[
g_n\bigl(X_n^i(\tau_n^i)\bigr) \to \zeta_i,
\qquad \widetilde g_n\bigl(X_n^i(\tau_n^{\prime i})\bigr) \to \zeta_i
\qquad \text{a.s.}
\]

Pathwise on this realization we enclose the points $b_i$ in small disjoint outer balls $O_i$ that do not meet $K'$, the enlarged net window $W_0 \Subset \Omega$ below, or any other path $B^j[0, \tau_D^j]$. Then we pick $t_i < \tau_D^i$ and a smaller inner ball $I_i \Subset O_i$ around $b_i$ such that
\[
b_i \in I_i \Subset O_i,
\qquad B^i[t_i, \tau_D^i] \subset O_i,
\qquad B^i[0, t_i] \cap \overline{I_i} = \emptyset.
\]
Here we also choose $u_i \in (t_i, \tau_D^i)$ after which $B^i[u_i, \tau_D^i]$ lies inside the half-radius ball $\tfrac12 I_i$, so that for all large $n$,
\[
B^i[u_i, \tau_D^i] \subset \tfrac12 I_i,
\qquad B^i[0, u_i] \Subset P_n \cap P_n'.
\]
Both stopped raw walks then agree up to the last vertex time at or before $u_i$. Their suffixes are in $I_i$ and their pre-$t_i$ segments do not meet $\overline{I_i}$, but after $t_i$ both walks lie in $O_i$ and do not enter $O_j$ for $j \neq i$. Since we choose these times pathwise after coupling, we do not need the strong Markov property at $t_i$ or $u_i$.

\emph{Wilson nets, exact local tree coupling, and primal orientations.} Here we cover a neighborhood of $K'$ inside $\Omega$ by the dyadic nets $\mathcal{N}_j$ of \cite[Section 4.1]{Ope26}, where the scales and buffers are
\[
\begin{aligned}
a_j &= c 2^{-j}, \qquad b_j = c 2^{-j/2}, \\
2\delta_n &\le a_J < 4\delta_n.
\end{aligned}
\]
Here we pick $c$ small enough that the enlarged window $W_0$ lies strictly inside $\Omega$. At the finest level $J$ the net $\mathcal{N}_J$ consists of all face centers in $W_J$, and at level $j$ we enlarge the observation window by $\sum_{\ell > j} b_\ell$. In any trial of a late walk before it leaves its buffer, we have a prior net site within $O(a_j)$ whose explored branch reaches $\partial P_n$ outside the trial ball.

Around that trial site we draw an annulus whose inner radius is a large multiple of $a_j$. For large $j$ this annulus is inside the common interior and still satisfies the mesh condition on $\mathcal{N}_J$. By the full-turn estimate on first hitting its middle third \cite[Lemma 4.3]{BLR20} we see that the walk attaches with a fixed positive probability. By the successive ball-exit bound of \cite[eqs. (32)--(33)]{Ope26} we bound the summed failure probability over all late walks with $j > j_0(\varepsilon)$ by
\[
\begin{aligned}
\mathbb{P}\bigl(\text{a late walk with } j > j_0(\varepsilon)
\text{ fails}\bigr)
&\le C \sum_{j > j_0(\varepsilon)} 4^j \exp(-c' 2^{j/2}) \\
&\le \frac{\varepsilon}{8},
\end{aligned}
\]
uniformly in $n$ for both $P_n$ and $P_n'$.

Only boundedly many early starts $v_n = x_{n, 1}, \dots, x_{n, m}$ with $j \le j_0$ remain. Along a further subsequence where these sites converge, we apply the second step and run Wilson's algorithm in the same order, where we start from $x_{n, 1}, \dots, x_{n, m}$ and then run all late net sites with shared step increments. Here we write $\mathcal{E}$ for the index set of early walks that exit before hitting an earlier branch. By induction on $i = 1, \dots, m$ we show that
\[
T_{n,\mathrm{early}} \triangle T_{n,\mathrm{early}}'
\subset \bigcup_{i \in \mathcal{E}} O_i.
\]
If a start is already on the tree we skip it in both polygons. Otherwise a hit of an earlier branch is identical in both copies, since walk $i$ does not enter $O_j$ for $j \neq i$ and no earlier branch enters $O_i$. If walk $i$ does not hit an earlier branch, then both copies run to their exits.

At the common cutoff near $u_i$ the two chronological loop-erasure stacks match entry for entry. Any later suffix lies inside $I_i$ and can erase back only to vertices visited after $t_i$, so we split the loop-erased paths as
\[
\begin{aligned}
\operatorname{LE}\bigl(X_n^i[0, \tau_n^i]\bigr)
&= \pi_n^i \mathbin{\Vert} \sigma_n^i, \\
\operatorname{LE}\bigl(X_n^i[0, \tau_n^{\prime i}]\bigr)
&= \pi_n^i \mathbin{\Vert} \sigma_n^{\prime i}.
\end{aligned}
\]
Here the common prefix $\pi_n^i$ ends at the last surviving stack vertex of raw time at most $t_i$, which lies inside a fixed compact subset of $\Omega$. All later raw vertices are in $O_i$ and consecutive stack vertices are adjacent, so both suffixes $\sigma_n^i$ and $\sigma_n^{\prime i}$ are in $O_i$ up to one lattice step and share exit label $i$.

When we couple all late walks by shared increments, outside an event of probability $\varepsilon/4$ they lie in $W_0$ and do not enter any $O_i$. On $K'$ we then have identical oriented dual edges, interior coalescences, and exit labels reached from $K'$. For any primal edge in $K'$, if its dual fundamental cycle does not hit $f_\infty$, it is inside the common region with both roots outside. If its two branches hit distinct exits $i_1$ and $i_2$, then we read off the side containing the root from the cyclic order on $\partial\mathbb{D}$ of
\[
\bigl(\zeta_{i_1}, \zeta_{i_2}, \xi\bigr),
\]
which is the same for large $n$ since these three angles are distinct. By Temperley's bijection we couple both independent matchings on $K'$ with error
\[
\mathbb{P}\Bigl(\bigl(M^{(1)}, M^{(2)}\bigr)\big|_{K'}
\neq \bigl(M^{\prime (1)}, M^{\prime (2)}\bigr)\big|_{K'}\Bigr)
\le \frac{\varepsilon}{2} + o(1),
\]
where the $o(1)$ term accounts for the finitely many early walks.

\emph{Exact agreement of the absolute double height at the anchor.} Since $v_n = x_{n, 1}$ is the first Wilson start in each matching, by Lemma~\ref{lem:3.1} the anchor heights are
\[
\begin{aligned}
h_{\delta_n}(z_n)
&= -\operatorname{wind}\bigl(B_1(v_n) - B_2(v_n), z_n\bigr), \\
h_{\delta_n}'(z_n)
&= -\operatorname{wind}\bigl(B_1'(v_n) - B_2'(v_n), z_n\bigr)
\end{aligned}
\]
in $P_n$ and $P_n'$. Here we map each closed curve to $\overline{\mathbb{D}}$ by $g_n$ or $\widetilde g_n$, which preserves winding around $g_n(z_n)$ or $\widetilde g_n(z_n)$, and we translate by $-g_n(z_n)$ or $-\widetilde g_n(z_n)$ so that the puncture is at $0$.

Along every common branch prefix in a fixed compact $K_{\mathrm{pref}} \Subset \Omega$ we have
\[
\frac{\widetilde g_n(w) - \widetilde g_n(z_n)}{g_n(w) - g_n(z_n)}
\;\longrightarrow\; 1
\qquad \text{uniformly for } w \in K_{\mathrm{pref}} \setminus \{z_n\}.
\]
Away from $z_0$ this limit follows from local uniform convergence and injectivity of $g$, but near $z_0$ we write
\[
g_n(w) - g_n(z_n)
= (w - z_n) \int_0^1 (\partial_z g_n)\bigl(z_n + t(w - z_n)\bigr)\,dt
\]
and use $g'(z_0) \neq 0$. Straight-line interpolation between the pushed-forward prefixes therefore does not hit $0$, even at mesh distance $O(\delta_n)$ from $z_n$.

For the two matchings we take independent copies of the second step with outer balls chosen small enough at the start. By the first step, for either matching $r \in \{1, 2\}$ the pushed-forward terminal tails lie inside a common small disk around the limiting exit angle $\zeta^{(r)} \in \partial\mathbb{D} \setminus \{\xi\}$, namely
\[
g_n(\sigma_n^{(r)}),\; \widetilde g_n(\sigma_n^{\prime (r)})
\subset B\bigl(\zeta^{(r)}, 2\omega(s)\bigr),
\]
which is well away from $0$ even after we translate by the vanishing anchor images. Since $\zeta^{(r)} \neq \xi$, for either matching the two clockwise boundary arcs to the mark converge uniformly in angular parametrization to the same arc.

Then we reverse the second matching's arc in both closed curves, so by a straight-line homotopy in $\mathbb{C} \setminus \{0\}$ we get $h_{\delta_n}(z_n) = h_{\delta_n}'(z_n)$ for all large $n$. Since we can join faces in $K'$ by lattice paths inside a buffered neighborhood of $K'$ where the matchings agree, we combine anchor agreement with matching agreement on that neighborhood and conclude that
\[
\begin{gathered}
h_{\delta_n}(z_n) = h_{\delta_n}'(z_n), \\
\mathbb{P}\Bigl(\bigl(M^{(1)}, M^{(2)}, h_{\delta_n}\bigr)\big|_{K'}
= \bigl(M^{\prime(1)}, M^{\prime(2)},
h_{\delta_n}'\bigr)\big|_{K'}\Bigr) \ge 1 - \varepsilon.
\end{gathered}
\]
Since every subsequence has a further subsequence with this property and $\varepsilon > 0$ is arbitrary, we deduce (3.3).
\end{proof}

\begin{proof}[Proof of Theorem 3(1)]
Here we take $R = (0, a) \times (0, b)$ with $a, b > 0$. Inside a compact box $\overline{B} \supset \overline{R}$ we approximate $R$ by odd corner-rooted Temperleyan rectangles $R_\delta$ whose lower-left corners tend to $(0, 0)$ and whose side lengths tend to $a$ and $b$. Given any sequence $\delta_n \downarrow 0$, we pass to a subsequence whose deleted corner is fixed, and by symmetry we may assume that it is the lower-left corner.

\emph{Global trip tightness and ordered path compactness in $\overline{B}$.} Given $\eta \in (0, \frac{1}{4}\min(a, b))$, we choose strictly interior coordinate lines
\[
0 < x_1 < \dots < x_K < a,
\qquad 0 < y_1 < \dots < y_K < b
\]
whose inner gaps and four outer gaps $x_1, a - x_K, y_1, b - y_K$ are all in $(0, \eta / 10]$. For large $n$, any arc in $\overline{R_{\delta_n}}$ whose endpoints are more than $\eta$ apart moves by more than $\eta / \sqrt{2}$ in at least one coordinate, so it crosses some slab $[x_k, x_{k+1}] \times \mathbb{R}$ or $\mathbb{R} \times [y_k, y_{k+1}]$.

By \cite[Proposition 2.1]{Ope26} applied on $R_{\delta_n}$ in both coordinate directions, the total slab-crossing count is tight. If we apply the greedy dyadic reparametrization of \cite[Proposition 4.6, eq. (36)]{Ope26} in Euclidean distance on $\overline{B}$, we establish tightness of $\mathcal{L}_{\delta_n}(R_{\delta_n})$ in $(\mathcal{C}(\overline{B}), \rho_{\overline{B}})$ and tightness of ordered, orientation-preserving representatives $(\gamma_{n, j})_{j \ge 1}$ in $C(\mathbb{T}, \overline{B})^{\mathbb{N}}$, with uniformly vanishing diameter tails on high-probability compact sets \cite[Proposition 4.6]{Ope26}. Along a subsequence we therefore have weak convergence
\[
(\gamma_{n, j})_{j \ge 1} \;\Longrightarrow\; (\gamma_j)_{j \ge 1}
\qquad \text{in } C(\mathbb{T}, \overline{B})^{\mathbb{N}}.
\]
Since the sides of $R_{\delta_n}$ converge uniformly to $\partial R$, all limiting loops $\gamma_j$ are inside $\overline{R}$.

\emph{Generic interior test lines, finite-puncture signatures, and trace identification.} By Fubini's theorem applied to $(\gamma_j)_{j \ge 1}$ as in \cite[Section 5.1, p. 25]{Ope26}, we find deterministic countable dense families of strictly interior coordinate lines
\[
L = \{x = c\} \quad (c \in (0, a)),
\qquad L = \{y = c\} \quad (c \in (0, b))
\]
that do not hit any lattice coordinate of $(\delta_n)$ and almost surely do not hit any local coordinate extremum of the curves $\gamma_j$. On any such test line we choose a refining sequence of grids that extend strictly beyond both transverse sides of $\overline{R}$, where mesh $h$ has at most $C_J / h$ intervals of length at most $h$ \cite[Proposition 3.1]{Ope26}. Here we place all grid endpoints off $\partial R$ and off the lattice graphs of $(\delta_n)$.

Here we choose a deterministic countable dense set $Q = \{q_1, q_2, \dots\} \subset R$ that contains all interior grid endpoints and does not meet the lattice graphs of $(\delta_n)$. Even under outward rounding, a fixed exterior grid endpoint $u \notin \overline{R}$ is outside $\overline{R_{\delta_n}}$ for large $n$. Its inside indicator is therefore
\[
a_{n, j}(u) = 0 \qquad \text{for all large } n \text{ and all } j \ge 1,
\]
and we absorb this threshold into any finite family below.

For any finite subset $F \subset Q$, we replace every $q \in F$ by its containing fine dual face center $f_{\delta_n}(q) \to q$, which does not change any discrete enclosure indicator. Then we apply Proposition~\ref{prop:3.4} (Case~2 of Lemma~\ref{lem:3.2}) to $R_{\delta_n}$ with these moving punctures. Here we push forward from free homotopy classes to enclosed subsets and keep only loops that enclose at least two points of $F$; we write $\mathcal{E}_{R_{\delta_n}}(F)$ and $\mathcal{E}_{\mathrm{CLE}_4(R)}(F)$ for the resulting multisets and get
\[
d_{\mathrm{TV}}\bigl(\mathcal{E}_{R_{\delta_n}}(F),\,
\mathcal{E}_{\mathrm{CLE}_4(R)}(F)\bigr) \;\xrightarrow{n \to \infty}\; 0.
\]
By restricting from larger finite sets we recover all joint finite records.

Here we adjoin to $C(\mathbb{T}, \overline{B})^{\mathbb{N}}$ the inside indicators $a_{n, j}(q)$ and the finite enclosed-subset records on $Q$, where
\[
a_{n, j}(q)
= \mathbf{1}\bigl\{q \in \operatorname{int}(\gamma_{n, j})\bigr\}.
\]
Along a further subsequence we apply Skorokhod's theorem so that convergence is almost sure. By \cite[Lemma 5.1]{Ope26} we couple a canonical nested $\mathrm{CLE}_4(R)$ collection $\mathcal{C}$ to the limiting $Q$-records. Since the fill of a loop is inside the convex hull of its trace, any loop enclosing distinct $q, q' \in Q$ satisfies
\[
\operatorname{diam}(\gamma) \ge |q - q'|,
\]
and therefore appears in an eventually finite prefix of the ordered list. Each limiting signature of size at least $2$ equals the signature of a unique loop of $\mathcal{C}$, and this matching is bijective; all other nonconstant entries have empty signature.

Here we take any strictly interior test line $L = \{u = c\}$ and rational side buffers $\rho_-, \rho_+ > 0$ so that both deep lines are inside the longitudinal sides of $R$. If we pick an interval $J \subset L$ that extends beyond both transverse sides of $R$, then by \cite[Proposition 3.1]{Ope26} we have
\[
\lim_{h \downarrow 0}
\limsup_{n \to \infty} \mathbb{P}_{R_{\delta_n}}(B_{\delta_n, h}) = 0.
\]
By the summable diagonal extraction of \cite[Section 5.2]{Ope26} we choose grid levels $r_n \to \infty$ that stabilize the finite families and loop prefixes. Two opposite nonzero arc indices on one cycle cannot both match its whole index, so for all large $n$ no opposite-sign violation occurs, and all grid endpoints $u$ in the family satisfy
\[
a_{n, j}(u) = a_j(u),
\]
where $a_{n, j}(u) = 0$ for exterior endpoints $u \notin \overline{R}$.

Strictly interior coordinate lines separate any two distinct points of $\overline{R}$. Near a corner of $\partial R$, any nonconstant departure shifts at least one coordinate by a positive amount and crosses an interior test line. Here we take any small open ball $U$ meeting $\partial R$, possibly at a corner, that does not meet a canonical interior curve $C \in \mathcal{C}$. Since $U$ is connected and contains an exterior point, all grid endpoints $u \in U$ satisfy
\[
a_j(u) = 0.
\]
Thus the hypotheses of \cite[Lemmas 5.2 and 5.3]{Ope26} are satisfied up to all four sides and corners. Hence no nonconstant entry has empty signature, every nonconstant $\gamma_j$ has trace equal to its matched canonical loop $C_j \Subset R$, and $\gamma_j$ traverses $C_j$ with absolute degree $1$.

Then we perform the second diagonal extraction of \cite[Section 5.4]{Ope26} so that we stabilize rational-interval intersection indices. By \cite[Lemmas 5.4 and 5.5]{Ope26} there is no backtracking, so every nonconstant $\gamma_j$ satisfies
\[
\operatorname{tr}(\gamma_j) = C_j \Subset R,
\qquad |\deg(\gamma_j \to C_j)| = 1,
\qquad d_{\mathrm{loop}}^{\overline{B}}(\gamma_j, C_j) = 0.
\]
Since $(\delta_n)$ was arbitrary, we deduce weak convergence in $(\mathcal{C}(\overline{B}), \rho_{\overline{B}})$ whose limit is supported on $\mathcal{S}(R)$. If $\delta_n \downarrow 0$ has strict inward containment $\overline{R_{\delta_n}} \subset R$, then $\mathcal{L}_{\delta_n}(R_{\delta_n}) \in \mathcal{S}(R)$, and the cutoff $\{\delta_n \ge a\}$ is finite and therefore tight in $\mathcal{S}(R)$. When we apply \cite[Lemma 5.6]{Ope26} to the closed sets of collections with a loop of diameter at least $1/m$ hitting $\overline{B} \setminus R$, we upgrade this to
\[
\begin{aligned}
\mathcal{L}_\delta(R_\delta) &\;\Longrightarrow\; \mathrm{CLE}_4(R) \\
&\text{in } \bigl(\mathcal{C}(\overline{B}), \rho_{\overline{B}}\bigr)
\text{ and in } \mathcal{S}(R),
\end{aligned}
\]
with uniform tightness in $\mathcal{S}(R)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:3.7}]
Here $(D_\delta, r_\delta)$ is marked-close to $(D, x_D)$. We embed $\overline{D}$ strictly inside a fixed open axis-aligned square $R_{\mathrm{amb}} = (-L_R, L_R)^2 \subset B$, and we form the induced odd corner-rooted rectangles $R_{\mathrm{amb}, \delta}$ on $\delta\mathbb{Z}^2$. Letting $g : D \to \mathbb{D}$ be the Riemann map with $g(o) = 0$ and $g'(o) > 0$ for a fixed interior basepoint $o \in D$, we put $K_j := g^{-1}(\overline{D}_{r_j}) \uparrow D$ along simultaneous trace and filled continuity radii $r_j \uparrow 1$. For each $j \ge 1$ we pick simply connected open sets $U_j$ and $U_j'$ with
\[
K_j \Subset U_j \Subset U_j' \Subset \operatorname{int}(K_{j+1}) \subset D
\]
so that Lemma 3.5 applies to each pair.
Given a mesh sequence $\delta_n \downarrow 0$ and a countable dense set $Q = \{q_1, q_2, \dots\} \subset D$ that misses every lattice graph of $(\delta_n)$, we lift the matchings on each $U_j$ to the ambient rectangle. For each $n, j \ge 1$ we extend $(M_{D_{\delta_n}}^{(1)}, M_{D_{\delta_n}}^{(2)})|_{U_j}$ to a pair $(\widetilde{M}_{n, j}^{(1)}, \widetilde{M}_{n, j}^{(2)})$ on $R_{\mathrm{amb}, \delta_n}$ via the conditional law of $\mathbb{P}_{R_{\mathrm{amb}, \delta_n}}^{\otimes 2}$ given the $U_j$-restriction. We put a fixed deterministic matching on the unsupported set $S_{n, j}^{\mathrm{unsupp}}$ where that restriction has zero $\mathbb{P}_{R_{\mathrm{amb}, \delta_n}}^{\otimes 2}$-probability. By Lemma 3.5 applied to $\mathbf{1}_{S_{n, j}^{\mathrm{unsupp}}}$ we have $\mathbb{P}_{D_{\delta_n}}^{\otimes 2}(S_{n, j}^{\mathrm{unsupp}}) \to 0$. If we write
\[
A_{n, j} := \bigl\{(\widetilde{M}_{n, j}^{(1)},
  \widetilde{M}_{n, j}^{(2)})|_{U_j}
  = (M_{D_{\delta_n}}^{(1)}, M_{D_{\delta_n}}^{(2)})|_{U_j}\bigr\},
\]
then for each fixed $j$ we have $\mathbb{P}(A_{n, j}) \to 1$ as $n \to \infty$.

For any measurable $f \in [0, 1]$ on $R_{\mathrm{amb}, \delta_n}$ we condition on the $U_j$-restriction and get
\[
\widetilde{\mathbb{E}}_{n, j}[f]
  \;\le\; 2\varepsilon + C_{\varepsilon, j}^2\,
  \mathbb{E}_{R_{\mathrm{amb}, \delta_n}}^{\otimes 2}[f]
  + o_{\varepsilon, j}(1). \tag{3.4}
\]
We denote by $\widetilde{\mathcal{L}}_{n, j}$ the loop ensemble of $(\widetilde{M}_{n, j}^{(1)}, \widetilde{M}_{n, j}^{(2)})$ in $(\mathcal{C}(\overline{B}), \rho_{\overline{B}})$. By Theorem 3(1) we know that
\[
\mathcal{L}_{\delta_n}(R_{\mathrm{amb}, \delta_n})
  \;\Rightarrow\; \mathrm{CLE}_4(R_{\mathrm{amb}}).
\]
In (3.4) we set $\varepsilon = \eta/6$ with compact error $\eta/(6 C_{\varepsilon, j}^2)$. Handling finitely many initial indices $n$ separately, we see that $\{\widetilde{\mathcal{L}}_{n, j}\}_{n \ge 1}$ is tight. On bounded continuous functions approximating open-set indicators from below, we test (3.4). Outer regularity of Borel measures on Polish spaces, followed by sending $\varepsilon \downarrow 0$, shows that any subsequential limit $\widetilde{\mathcal{L}}_{\infty, j}$ satisfies
\[
\operatorname{Law}(\widetilde{\mathcal{L}}_{\infty, j})
  \;\ll\; \operatorname{Law}\bigl(\mathrm{CLE}_4(R_{\mathrm{amb}})\bigr).
\]
Almost surely, $\widetilde{\mathcal{L}}_{\infty, j}$ is a family of pairwise disjoint simple Jordan curves in $R_{\mathrm{amb}}$ that do not meet $Q$, have zero Lebesgue area, and contain only finitely many loops above any positive diameter.

By Proposition~\ref{prop:3.4} (Case~1 of Lemma~\ref{lem:3.2}), applied with moving fine face punctures $f_{\delta_n}(q) \to q$ and pushed forward to enclosed subsets, the finite enclosed-subset multiset records of $\mathcal{L}_{\delta_n}(D_{\delta_n})$ on finite subsets of $Q$ converge in total variation to those of $\mathrm{CLE}_4(D)$. Alongside $\prod_{j \ge 1} \mathcal{C}(\overline{B})$ we keep track of these finite enclosed-subset records on $Q$, the indicators $\mathbf{1}_{A_{n, j}}$, and the binary escape indicators for $1 \le i < m$:
\[
\begin{aligned}
e_{n, i, m}^{\mathrm{tr}} &:= \mathbf{1}\bigl\{\exists\,\gamma
  \in \mathcal{L}_{\delta_n}(D_{\delta_n}) :
  \gamma \cap K_i \neq \emptyset,\,
  \gamma \not\subset K_{m+1}\bigr\}, \\
e_{n, i, m}^{\mathrm{enc}} &:= \mathbf{1}\bigl\{\exists\,\gamma
  \in \mathcal{L}_{\delta_n}(D_{\delta_n}) :
  K_i \subset \operatorname{int}(\gamma),\,
  \gamma \cap K_m = \emptyset\bigr\}.
\end{aligned}
\]
We extract a weakly convergent subsequence, realize it almost surely by Skorokhod's theorem, and recover the matching pairs by conditional sampling, while coupling a canonical nested $\mathrm{CLE}_4(D)$ ensemble $\mathcal{C}$ to the limiting $Q$-records via \cite[Lemma 5.1]{Ope26}.

Next we show that no loop can cross an open conformal band without enclosing a point of $Q$ inside it. For $k, j \ge 1$ we set
\[
W := \operatorname{int}(K_{k+1}) \setminus K_k, \qquad
r_{k+1/2} := \frac{r_k + r_{k+1}}{2}, \qquad
\overline{W} \subset U_j.
\]
Suppose along a further subsequence, still indexed by $n$, that a loop $\gamma_n \in \mathcal{L}_{\delta_n}(D_{\delta_n})$ crosses $W$. Here we choose points $p_n \in \gamma_n \cap g^{-1}(\partial D_{r_{k+1/2}})$ and pass to a subsequence where $p_n \to p \in g^{-1}(\partial D_{r_{k+1/2}}) \subset W$. When $A_{n, j}$ holds, the piece of $\gamma_n$ through $p_n$ is part of a lifted loop $\widetilde{\gamma}_n \in \widetilde{\mathcal{L}}_{n, j}$ whose diameter satisfies
\[
\operatorname{diam}(\widetilde{\gamma}_n)
  \;\ge\; d_0 := \operatorname{dist}\bigl(
    g^{-1}(\partial D_{r_{k+1/2}}),\, \partial W\bigr) > 0.
\]
Along another subsequence we arrange that $\widetilde{\gamma}_n$ converges uniformly up to reparametrization to a simple Jordan loop $\widetilde{C} \in \widetilde{\mathcal{L}}_{\infty, j}$ through $p$.

Next we choose an injective parametrization of $\widetilde{C}$ and uniform reparametrizations $\widetilde{\gamma}_n \to \widetilde{C}$, and we fix a short proper parameter interval $I_0$ around the unique preimage of $p$ whose image is strictly inside $W$. Since the complementary compact arc of $\widetilde{C}$ does not pass through $p$, there is a small disk $B(p, \rho) \subset W$ in which all points of $\widetilde{\gamma}_n \cap B(p, \rho)$ are in $\widetilde{\gamma}_n(I_0)$ for large $n$. By connectedness and agreement on $U_j$ we have
\[
\widetilde{\gamma}_n \cap B(p, \rho)
  \subset \widetilde{\gamma}_n(I_0)
  \subset \gamma_n.
\]
Suppose another lifted loop $\widetilde{\gamma}_n' \neq \widetilde{\gamma}_n$ contributes an edge of $\gamma_n$ inside $B(p, \rho)$. To reconnect to $\gamma_n$, it has to leave $U_j$, hence its diameter satisfies
\[
\operatorname{diam}(\widetilde{\gamma}_n')
  \;\ge\; d_1
  := \operatorname{dist}\bigl(B(p, \rho),\, \partial U_j\bigr) > 0.
\]

Only finitely many loops in $\widetilde{\mathcal{L}}_{\infty, j} \setminus \{\widetilde{C}\}$ have diameter at least $d_1/2$, and by pairwise disjointness none of them hits $p$. Hence we may shrink $\rho$ so that no other piece of $\gamma_n$ enters $B(p, \rho)$ for large $n$, which yields
\[
\gamma_n \cap B(p, \rho) = \widetilde{\gamma}_n \cap B(p, \rho).
\]
Any ball around $p$ meets both complementary components of $\widetilde{C}$, so we can choose two sample-dependent points $u, v \in Q \cap B(p, \rho)$ on opposite sides of $\widetilde{C}$. By winding stability their inside indicators for $\widetilde{\gamma}_n$ are eventually distinct. A generic polygonal path from $u$ to $v$ inside $B(p, \rho)$ then crosses $\widetilde{\gamma}_n = \gamma_n$ an odd number of times, so
\[
\mathbf{1}\{u \in \operatorname{int}(\gamma_n)\}
  \;\neq\; \mathbf{1}\{v \in \operatorname{int}(\gamma_n)\}
\]
for all large $n$. Along a further subsequence on which the same one of $u, v$ lies in $\operatorname{int}(\gamma_n)$, we find a point $q_* \in \{u, v\} \subset Q \cap W$ with $q_* \in \operatorname{int}(\gamma_n)$ for all large $n$.

Now we rule out tentacles and outer enclosing escapes. For $i \ge 1$ and $m > i + 1$ we form the two disjoint annuli inside the common agreement window $U_{m+2}$:
\[
W_1 := \operatorname{int}(K_{i+1}) \setminus K_i, \qquad
W_2 := \operatorname{int}(K_{m+1}) \setminus K_m, \qquad
\overline{W_1 \cup W_2} \subset U_{m+2}.
\]
On $\{e_{\infty, i, m}^{\mathrm{tr}} = 1\}$ we apply the band step to $W_1$ and $W_2$ so that we obtain marks $q_1 \in Q \cap W_1$ and $q_2 \in Q \cap W_2$ enclosed by $\gamma_n$ along a subsequence. By stabilization of the $Q$-records and the finite-pair pigeonhole principle on $\mathcal{C}$, we find a canonical loop $C \in \mathcal{C}$ enclosing $\{q_1, q_2\}$, which cannot be inside the simply connected disk $K_m$. Hence
\[
\begin{aligned}
\mathbb{P}\bigl(e_{\infty, i, m}^{\mathrm{tr}} = 1\bigr)
  &\le \mathbb{P}\bigl(\exists\, C \in \mathcal{C} :
    \overline{\operatorname{int}(C)} \cap K_{i+1} \neq \emptyset,\,
    C \not\subset K_m\bigr) \\
  &\xrightarrow{m \to \infty} 0,
\end{aligned}
\]
so $\lim_{m \to \infty} e_{\infty, i, m}^{\mathrm{tr}} = 0$ almost surely.

For outer enclosing escapes we choose $q_1, q_2 \in Q \cap \operatorname{int}(K_i)$ and $q_m' \in Q \cap (\operatorname{int}(K_m) \setminus K_{m-1})$. Since any loop that encloses $K_i$ and does not hit $K_m$ surrounds $\{q_1, q_2, q_m'\}$, by fixed-triple convergence we have
\[
\begin{aligned}
\mathbb{P}\bigl(e_{\infty, i, m}^{\mathrm{enc}} = 1\bigr)
  &\le \mathbb{P}\bigl(\exists\, C \in \mathcal{C} :
    \{q_1, q_2, q_m'\} \subset \operatorname{int}(C)\bigr) \\
  &\xrightarrow{m \to \infty} 0,
\end{aligned}
\]
hence $\lim_{m \to \infty} e_{\infty, i, m}^{\mathrm{enc}} = 0$ almost surely. For $\ell > m > i$ we define
\[
e_{n, i, \ell}^{\mathrm{fill}} := \mathbf{1}\bigl\{\exists\,\gamma
  \in \mathcal{L}_{\delta_n}(D_{\delta_n}) :
  \overline{\operatorname{int}(\gamma)} \cap K_i \neq \emptyset,\,
  \gamma \not\subset K_{\ell+1}\bigr\}.
\]
If we take $\limsup_n$ at fixed indices in $e_{n, i, \ell}^{\mathrm{fill}} \le e_{n, i, m}^{\mathrm{enc}} + e_{n, m, \ell}^{\mathrm{tr}}$ and then send $m \to \infty$ followed by $\ell \to \infty$, we deduce almost surely
\[
\lim_{\ell \to \infty} \limsup_{n \to \infty}
  e_{n, i, \ell}^{\mathrm{fill}} = 0.
\]
Thus for every $i$ there is a random index $\ell_i$ such that every sufficiently late loop whose fill hits $K_i$ is contained in $K_{\ell_i}$. To establish the deterministic bound of Theorem 3(2a), we enclose $K$ in some $K_i$ and conclude that
\[
\lim_{\ell \to \infty} \limsup_{\delta \downarrow 0}
  \mathbb{P}_{D_\delta}\!\bigl(
    \exists\,\gamma \in \mathcal{L}_\delta(D_\delta) :
    \overline{\operatorname{int}(\gamma)} \cap K \neq \emptyset,\,
    \gamma \not\subset K_\ell\bigr) = 0.
\]
Indeed, if this failed along an exhaustion $K_\ell \uparrow D$, then we could extract a diagonal sequence with increasing $\ell$ whose escape probabilities are at least some $\varepsilon > 0$, which contradicts eventual random confinement.

Here we work on the full-probability event built above and identify all loops enclosing a given pair $\{q_1, q_2\} \subset Q$. We pick $K_i$ containing $\{q_1, q_2\}$, we write $\ell$ for its random confinement index, and we lift at $j = \ell + 1$. Eventually every loop $\gamma \in \mathcal{L}_{\delta_n}(D_{\delta_n})$ that encloses $\{q_1, q_2\}$ is a complete loop of $\widetilde{\mathcal{L}}_{n, j}$ satisfying
\[
\gamma \subset K_\ell, \qquad
\operatorname{diam}(\gamma) \ge |q_1 - q_2|.
\]
Along a further subsequence we pair these discrete loops with the finite list of loops in $\widetilde{\mathcal{L}}_{\infty, j}$ whose diameter is at least $|q_1 - q_2|/2$. Every discrete loop $\gamma_n$ then pairs with a limiting simple Jordan curve $\widetilde{C} \subset K_\ell$ that does not hit $Q$, so all $Q$-indicators stabilize on this finite list as
\[
\mathbf{1}\bigl\{q \in \operatorname{int}(\gamma_n)\bigr\}
  \;\longrightarrow\;
  \mathbf{1}\bigl\{q \in \operatorname{int}(\widetilde{C})\bigr\}
\qquad \text{for all } q \in Q.
\]

Then we choose finite sets $Q_N \uparrow Q$ containing $\{q_1, q_2\}$, compare the paired limits with the stabilized enclosed-subset records on $Q_N$, and align finitely many permutations along a subsequence. Here we write $\mathcal{L}_\infty(\{q_1, q_2\})$ for the resulting multiset of limiting curves around $\{q_1, q_2\}$, whose multiset of full $Q$-signatures equals that of $\mathcal{C}$. Two distinct Jordan curves compactly inside $D$ have interiors that differ on a nonempty open set, which hits $Q$. Hence we deduce
\[
\mathcal{L}_\infty(\{q_1, q_2\})
  = \bigl\{C \in \mathcal{C} :
    \{q_1, q_2\} \subset \operatorname{int}(C)\bigr\}
\]
with exact multiplicity $1$. Since this identity holds along every further subsequence, the finite pair list converges without passing to a subsequence. Moreover, every canonical loop $C \in \mathcal{C}$ encloses some pair in $Q$, and countably many pairs cover all of $Q$ at once.

Here we fix a continuity window $K_i$ and a threshold $\eta > 0$. Eventually every loop $\gamma \in \mathcal{L}_{\delta_n}^{K_i, \mathrm{fill}}(D_{\delta_n})$ satisfies
\[
\gamma \subset K_{\ell_i}
\qquad \text{and} \qquad
\gamma \in \widetilde{\mathcal{L}}_{n, \ell_i + 1}.
\]
If $\gamma_n \in \mathcal{L}_{\delta_n}^{K_i, \mathrm{fill}}(D_{\delta_n})$ has $\operatorname{diam}(\gamma_n) \ge \eta$, then any subsequential limit of $\gamma_n$ is in $\widetilde{\mathcal{L}}_{\infty, \ell_i + 1}$ and is a simple Jordan curve enclosing two points of $Q$, so it is in the pair list that we already matched to $\mathcal{C}$.

In the other direction, by the continuity-radius property every $C \in \mathcal{C}^{K_i, \mathrm{fill}}$ meets $\operatorname{int}(K_i)$ by its fill and every $C \in \mathcal{C}^{K_i}$ meets $\operatorname{int}(K_i)$ by its trace. Their discrete counterparts eventually enter $\operatorname{int}(K_i)$ by winding stability for fills and open entry for traces, yet loops outside $\mathcal{C}^{K_i, \mathrm{fill}}$ or $\mathcal{C}^{K_i}$ are at positive distance from $K_i$. As $\eta \downarrow 0$ we get almost surely
\[
\begin{aligned}
\rho_{\overline{B}}\bigl(
  \mathcal{L}_{\delta_n}^{K_i, \mathrm{fill}}(D_{\delta_n}),\,
  \mathcal{C}^{K_i, \mathrm{fill}}\bigr) &\to 0, \\
\rho_{\overline{B}}\bigl(
  \mathcal{L}_{\delta_n}^{K_i}(D_{\delta_n}),\,
  \mathcal{C}^{K_i}\bigr) &\to 0.
\end{aligned}
\]
Thus we establish convergence in $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}}(D)$ and $\mathcal{C}_{\mathrm{loc}}(D)$, as well as on every continuity open set $U \Subset D$. Now we take a conformal isomorphism $\varphi : D \to \Omega'$ onto a bounded domain $\Omega' \subset B'$. Since eventually $\mathcal{L}_{\delta_n}^{\overline{U}, \mathrm{fill}}$ lies inside a random compact set $K_\ell \Subset D$, by uniform continuity of $\varphi$ on a slightly larger compact set we derive pathwise convergence in $(\mathcal{C}(\overline{B'}), \rho_{\overline{B'}})$, namely
\[
\begin{aligned}
\Phi_\varphi\bigl(\mathcal{L}_{\delta_n}^{\overline{U},
  \mathrm{fill}}\bigr)
  &\longrightarrow
    \varphi\bigl(\mathcal{C}^{\overline{U}, \mathrm{fill}}\bigr) \\
  &\stackrel{d}{=}
    \mathrm{CLE}_4(\Omega')^{\overline{\varphi(U)}, \mathrm{fill}},
\end{aligned}
\]
and we deduce the trace restriction by the same argument.
\end{proof}

\begin{proof}[Proof of Theorem 3(2) in full generality]
Suppose $(P_n, r_n)$ is a sequence of simple coarse-grid Temperleyan polygons that converges to an arbitrary bounded simply connected domain $\Omega \subsetneq \mathbb{C}$ in the Carath\'eodory kernel sense from $o \in \Omega$. Given any subsequence, we pass to a further subsequence where $g_n(r_n) \to \xi \in \partial\mathbb{D}$. Inside $\Omega$ we approximate $\Omega$ from within by fixed simple rectilinear Jordan domains $(D_j, x_j)$ containing $o$, where $x_j$ is the midpoint of a horizontal edge, so that
\[
D_j \longrightarrow \Omega \text{ in the kernel sense}, \qquad
g_{D_j}(x_j) \longrightarrow \xi.
\]
To build $D_j$ we take the smooth inner disk $g^{-1}(s_j \mathbb{D})$ along $s_j \uparrow 1$, marked at $g^{-1}(s_j \xi)$, and we inscribe a fine simple polygon. Away from the vertices we replace its edges by monotone staircases inside thin disjoint tubes, and we join the ends inside disjoint small disks around the vertices. In this way we get a simple rectilinear staircase $D_j \Subset \Omega$ that has a short horizontal edge centered near $g^{-1}(s_j \xi)$ and approximates the smooth boundary in oriented parametrization.

By the area-length crosscut argument in the proof of Theorem~3(4) below, the normalized inverse maps and marked angles of $D_j$ converge to those of $g^{-1}(s_j \mathbb{D})$. When we pick small tolerances we therefore get
\[
\begin{aligned}
\sup_{|w| \le s_j}
  \bigl|g_{D_j}^{-1}(w) - g^{-1}(s_j w)\bigr| &\le \frac{1}{j}, \\
\bigl|g_{D_j}(x_j) - \xi\bigr| &\le \frac{1}{j}.
\end{aligned}
\]

For any fixed $j$ we form the standard coarse-grid polygon roundings $D_{j, n}$ on the same coarse grid $2\delta_n\mathbb{Z}^2$, where the coarse primal vertices are $\overline{D_j} \cap 2\delta_n\mathbb{Z}^2$. If needed we shift the coordinate levels of $D_j$ slightly so that they do not hit any coarse grid line along $(\delta_n)$, and we delete a boundary vertex $r_{j, n}$ nearest $x_j$. Then $(D_{j, n}, r_{j, n})$ is marked-close to $(D_j, x_j)$ and is a flat-side-rooted rectilinear Jordan polygon from standard coarse-grid rounding. Its boundary parametrizations converge to $\partial D_j$, and by the same crosscut argument its normalized mark angles tend to $g_{D_j}(x_j)$, so we may apply Proposition~\ref{prop:3.7} to $D_j$.

By Proposition~\ref{prop:3.6}, for any fixed compact $K \Subset \Omega$ we have
\[
\begin{aligned}
\lim_{j \to \infty} \limsup_{n \to \infty}
  d_{\mathrm{TV}}\!\Bigl(
    &\operatorname{Law}_{(P_n, r_n)}\bigl(
      (M^{(1)}, M^{(2)}, h_{\delta_n})|_K\bigr), \\
    &\operatorname{Law}_{(D_{j, n}, r_{j, n})}\bigl(
      (M^{(1)}, M^{(2)}, h_{\delta_n})|_K\bigr)
  \Bigr) = 0.
\end{aligned} \tag{3.5}
\]
Indeed, if a positive discrepancy survived $\limsup_n$ as $j \to \infty$, then we could pick $j_k \to \infty$ and large $n_k$ to build a diagonal sequence $(D_{j_k, n_k}, r_{j_k, n_k})$ converging in kernel to $\Omega$ with mark angle tending to $\xi$, which contradicts (3.3).

On every fixed $D_j$ we have filled-interior curve convergence to $\mathrm{CLE}_4(D_j)$ by Proposition~\ref{prop:3.7}. In the continuum we couple both ensembles from a single copy of $\mathrm{CLE}_4(\mathbb{D})$ by
\[
\mathrm{CLE}_4(D_j) := g_{D_j}^{-1}\bigl(\mathrm{CLE}_4(\mathbb{D})\bigr),
\qquad
\mathrm{CLE}_4(\Omega) := g^{-1}\bigl(\mathrm{CLE}_4(\mathbb{D})\bigr).
\]
Since $g_{D_j}^{-1} \to g^{-1}$ smoothly on compact subdisks of $\mathbb{D}$, every fixed finite family of trace and filled continuity restrictions converges jointly. For a compact set $K \Subset \Omega$ the image $g_{D_j}(K)$ eventually lies in a fixed smaller disk. By disk macroscopic finiteness, all disk loops whose fills meet that disk are almost surely inside a common random compact subdisk, where uniform convergence of $g_{D_j}^{-1}$ makes diameter tails uniformly small. Any macroscopic limiting loop stabilizes by open entry or positive separation for traces and by winding stability or positive separation for fills, so we establish
\[
\mathrm{CLE}_4(D_j) \;\longrightarrow\; \mathrm{CLE}_4(\Omega)
\]
jointly on any fixed finite family of continuity restrictions.

Now we capture all loops in $P_n$ whose fills meet a fixed closed conformal disk $K = g^{-1}(\overline{D}_{r_i}) \Subset \Omega$, including loops that surround $K$ and do not hit it. Given $\varepsilon > 0$ we pick a larger open conformal disk $U \Subset \Omega$ with $K \Subset U$ so that for all large $j$, every loop of $\mathrm{CLE}_4(D_j)$ whose fill meets $K$ lies strictly inside $U$ with positive margin outside an event of probability at most $\varepsilon/16$:
\[
\mathbb{P}\!\Bigl(\exists\, C \in \mathrm{CLE}_4(D_j) :
  \overline{\operatorname{int}(C)} \cap K \neq \emptyset,\,
  C \not\subset U\Bigr) \le \frac{\varepsilon}{16}.
\]
In the common disk realization the same bound holds simultaneously for a slightly larger closed conformal disk $K^+$ and a slightly smaller open disk compactly inside $U$.

Here we fix large $j$ and apply Proposition~\ref{prop:3.7} on a $D_j$-filled continuity window containing $K^+$. Every loop whose fill hits $K$ and exits $U$ has diameter at least $\operatorname{dist}(K, \partial U)$, and any subsequential Jordan limit has that property too. For all large $n$ we therefore have
\[
\mathbb{P}_{D_{j, n}}\!\Bigl(\exists\,\gamma
  \in \mathcal{L}_{\delta_n}(D_{j, n}) :
  \overline{\operatorname{int}(\gamma)} \cap K \neq \emptyset,\,
  \gamma \not\subset U\Bigr) \le \frac{\varepsilon}{8}.
\]
By (3.5) we couple the matching pairs and heights on a slightly larger compact set $\overline{U'} \supset \overline{U}$ with disagreement probability at most $\varepsilon/8$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item On agreement, if a target loop hits $K$ along its trace and exits $U$ then the same crossing occurs in $D_{j, n}$, so when we add the disagreement error we bound this event by $\varepsilon/4$.
\item To rule out loops in $P_n$ that surround $K$ and do not hit $K$, we evaluate the \emph{signed residual observable} at the anchor face $z_n \in \operatorname{int}(K)$, defined by
\[
R_n(U) := h_{\delta_n}(z_n)
  - \sum_{\gamma \subset U} \sigma_\gamma
    \mathbf{1}_{\{z_n \in \operatorname{int}(\gamma)\}}.
\]
Here $R_n(U)$ is completely fixed by the coupled local data $(M^{(1)}, M^{(2)}, h_{\delta_n})|_{\overline{U'}}$. In $D_{j, n}$ we have $R_n(U) = 0$ outside the confinement failure event of probability at most $\varepsilon/8$. In $P_n$, however, the variable $R_n(U)$ is the sum of conditionally independent fair signs $\sigma_\gamma$ over all loops enclosing $z_n$ that are not in $U$. If we expose one such sign last, then whenever at least one such loop exists we have $\mathbb{P}(R_n(U) \neq 0 \mid \mathcal{L}_{\delta_n}(P_n)) \ge 1/2$, and when we take expectations we deduce
\[
\begin{aligned}
\mathbb{P}_{P_n}\!\bigl(\exists\,\gamma \in \mathcal{L}_{\delta_n}(P_n) :
  z_n \in \operatorname{int}(\gamma),\, \gamma \not\subset U\bigr)
  &\le 2\,\mathbb{P}_{P_n}\bigl(R_n(U) \neq 0\bigr) \\
  &\le 2\left(\frac{\varepsilon}{8} + \frac{\varepsilon}{8}\right)
  = \frac{\varepsilon}{2}.
\end{aligned}
\]
\end{enumerate}

Since $K$ is connected, every loop whose fill meets $K$ either hits $K$ along its trace or surrounds $z_n$. Target confinement therefore fails with probability at most $3\varepsilon/4$. When we add the comparison confinement error and the coupling error, we bound the total bad event by
\[
\frac{\varepsilon}{4} + \frac{\varepsilon}{2}
  + \frac{\varepsilon}{8} + \frac{\varepsilon}{8}
  = \varepsilon.
\]
Outside that bad event the filled lists on $K$ match with orientations included, and both restrictions agree on all smaller windows.

For a finite family of target windows we study the iterated limit $n \to \infty$ followed by $j \to \infty$ of the comparison lists along a diagonal. For any $j$ we pick a larger $D_j$-filled continuity window $W_j$ among conformal disks whose radii are bounded away from $1$ and which contain $K$ with uniform margin. On $W_j$ we couple the comparison polygons to their $D_j$-limit and glue to the common disk realization. For any $j_k \to \infty$ we can then choose $n_k$ large enough that
\[
\mathbb{P}\!\Bigl(\rho_{\overline{B}}\bigl(
  \mathcal{L}_{\delta_{n_k}}^{W_{j_k}, \mathrm{fill}}(D_{j_k, n_k}),\,
  \mathrm{CLE}_4(D_{j_k})^{W_{j_k}, \mathrm{fill}}
\bigr) > \frac{1}{k}\Bigr) \le \frac{1}{k}.
\]
All of these limiting lists come from disk loops inside a common random compact subdisk, so we pass to a further almost surely convergent realization. From these successive approximations we identify the smaller target restrictions by their continuity in $\Omega$, with vanishing diameter tails and no continuity requirement on the target windows for fixed $D_j$. For any bounded Lipschitz functional $F$ on the finite family of target windows we get
\[
\limsup_{j \to \infty} \limsup_{n \to \infty}
  \bigl|\mathbb{E}_{D_{j, n}}[F] - \mathbb{E}_{\Omega}[F]\bigr| = 0,
\]
since any failure would persist along such a diagonal.

The confinement estimate holds along the original sequence as well, since if it failed along increasing outer compact disks we would extract a bad diagonal with convergent root angle and contradict the fixed-$U$ bound above. When we let $\varepsilon \downarrow 0$ we get (2a) and weak convergence on any finite family of continuity windows independently of $\xi$, so we have weak convergence in both countable products:
\[
\mathcal{L}_{\delta_n}(P_n) \;\Rightarrow\; \mathrm{CLE}_4(\Omega)
\quad \text{in } \mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}}(\Omega)
\text{ and } \mathcal{C}_{\mathrm{loc}}(\Omega).
\]
For the conformal pushforward $\Phi_\varphi$, by part (2a) and continuum disk finiteness we confine the tested lists to a common compact set with arbitrarily high probability. On a Skorokhod realization, since $\varphi$ is uniformly continuous on that compact set, we get convergence in probability under $\Phi_\varphi$ as the confinement error goes to $0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:3.8}]
A $2 d_p \times d_p$ flush rectangle $R_\delta^+(p, d_p)$ whose base is centered within $o(1)$ of $p$ satisfies
\[
R_\delta^+(p, d_p)
  \subset B\bigl(p, \sqrt{2}\, d_p + o(1)\bigr)
  \subset B(p, 3 d_p).
\]
Inside $B(p, 3 d_p)$ the dual graphs $G_\delta^*(P_\delta)$ and $G_\delta^*(R_\delta^+(p, d_p))$ share the side $S_\delta$ identically. Here we pick a buffered window $W_{\mathrm{buf}}$ slightly larger than $B(p, 2 r_p) \cap \overline{P_\delta}$ that contains all dual sites incident to edges meeting $B(p, 2 r_p) \cap \overline{P_\delta}$ and all boundary edges along $S_\delta$ with one mesh of slack, so that
\[
B(p, 2 r_p) \cap \overline{P_\delta}
  \subset W_{\mathrm{buf}}
  \subset B(p, d_p/2).
\]

On $W_{\mathrm{buf}}$ we run the Wilson exploration of \cite[Proposition 4.1]{Ope26}. Here we rescale the dyadic nets by $r_p$, we bound the late levels via \cite[eq. (33)]{Ope26}, and we rescale the early-walk bottom-hitting and maximal bounds of \cite[p. 20]{Ope26} by $d_p$. In this way we couple all required dual paths with shared increments so that every walk hits $S_\delta \cap B(p, d_p/2)$ before leaving $B(p, d_p/2)$. When $r_p / d_p$ is small, the single-matching failure probability is
\[
\mathbb{P}\bigl(M_{P_\delta}^{(1)}\big|_{B(p, 2 r_p)}
  \neq M_{R_\delta^+(p, d_p)}^{(1)}\big|_{B(p, 2 r_p)}\bigr)
  \le \frac{\varepsilon}{2}.
\]
On this coupling event, dual orientations toward $f_\infty$ are identical automatically. Every dual fundamental cycle of a primal edge meeting $B(p, 2 r_p) \cap \overline{P_\delta}$ is either inside $B(p, d_p/2)$ or cuts off a bounded pocket along $S_\delta \cap B(p, d_p/2)$. Since both primal roots $r_\delta$ and $r_{R_\delta^+}$ are outside that pocket, every primal orientation is identical too, and when we take two independent copies we finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem 3(3)]
Given $\eta > 0$ and $\varepsilon \in (0, 1)$, we write $\mathcal{V}^*(\Omega)$ for the finite set of vertices of $\Omega$ together with $x_{\mathrm{ref}}$. Since the local flat-side property holds on a dense subset of each open side off $\mathcal{V}^*(\Omega)$, we may pick a finite deterministic set $\{p_1, \dots, p_N\} \subset \partial\Omega \setminus \mathcal{V}^*(\Omega)$, where $N$ depends only on $\Omega$ and $\eta$, so that every connected component $J$ of $\partial\Omega \setminus \{p_1, \dots, p_N\}$ satisfies
\[
\operatorname{diam}(J) < \frac{\eta}{2}.
\]
When we apply Lemma 3.8 at each checkpoint $p_i$ with tolerance $\varepsilon / (4N)$, we obtain a radius $r_i \in (0, \min(d_{p_i}/16,\allowbreak \eta/10))$ and a flush odd corner-rooted rectangle $R_{\delta, i}^+ = R_\delta^+(p_i, d_{p_i}) \to R_i^+$ on which, for all small $\delta$,
\[
\mathbb{P}\Bigl(
  \bigl(M_{R_{\delta, i}^+}^{(1)}, M_{R_{\delta, i}^+}^{(2)}\bigr)
  = \bigl(M_{P_\delta}^{(1)}, M_{P_\delta}^{(2)}\bigr)
  \text{ on } B(p_i, 2 r_i) \cap \overline{P_\delta}
\Bigr) \ge 1 - \frac{\varepsilon}{4N}.
\]
We claim there is a collar width $\rho_1 \in (0, \frac{1}{2}\min_i d_{p_i})$ such that every connected compact set $\gamma \subset \overline{B(\partial\Omega, \rho_1)}$ with $\operatorname{diam}(\gamma) \ge \eta$ hits at least one disk $B(p_i, r_i/4)$. If not, we pass to a Hausdorff-convergent subsequence as $\rho_1 \downarrow 0$ and get a continuum $\gamma_\infty$ with
\[
\gamma_\infty \subset \partial\Omega \setminus
  \bigcup_{i=1}^N B(p_i, r_i/4),
\qquad
\operatorname{diam}(\gamma_\infty) \ge \eta.
\]
This contradicts our choice of checkpoints, since every component of $\partial\Omega \setminus \{p_1, \dots, p_N\}$ has diameter less than $\eta / 2$.

Next we rule out macroscopic loops inside a thin boundary collar. By Theorem 3(1) on each fixed $R_{\delta, i}^+ \to R_i^+$ we have $\mathcal{L}_\delta(R_{\delta, i}^+) \Rightarrow \mathrm{CLE}_4(R_i^+)$, which is supported on $\mathcal{S}(R_i^+)$. We choose $\rho_2 \in (0, \rho_1 / 2)$ small enough that for every $i \in \{1, \dots, N\}$,
\[
\begin{aligned}
\limsup_{\delta \downarrow 0} \mathbb{P}_{R_{\delta, i}^+}\!\Bigl(
  \exists\,\widetilde{\gamma} \in \mathcal{L}_\delta(R_{\delta, i}^+) :
  &\operatorname{diam}(\widetilde{\gamma}) \ge \tfrac{r_i}{2}
    \text{ and } \\
  &\widetilde{\gamma} \cap \overline{B(p_i, r_i/4)}
    \cap \overline{B(\partial R_i^+, 2\rho_2)} \neq \emptyset
\Bigr) \le \frac{\varepsilon}{4N}.
\end{aligned} \tag{3.6}
\]
Since $\rho_2 < \frac{1}{4}\min_i d_{p_i}$, inside each $B(p_i, r_i/4)$ the nearest boundary segment of $\partial\Omega$ is the shared flat side $S_i \subset \partial R_i^+$.

We now choose a trace continuity open set $U \Subset \Omega$ large enough that $\overline{\Omega} \setminus U \subset B(\partial\Omega, \rho_2)$ and
\[
\mathbb{P}\bigl(\exists\, C \in \mathrm{CLE}_4(\Omega) :
  \operatorname{diam}(C) \ge \eta,\,
  C \cap \overline{U} = \emptyset\bigr)
  \le \frac{\varepsilon}{4}.
\]
For all small $\delta$ we have $\overline{P_\delta} \setminus U \subset B(\partial\Omega, 2\rho_2) \subset B(\partial\Omega, \rho_1)$. Whenever $\gamma \in \mathcal{L}_\delta(P_\delta)$ has $\operatorname{diam}(\gamma) \ge \eta$ and $\gamma \cap \overline{U} = \emptyset$, it lies inside $\overline{B(\partial\Omega, \rho_1)}$. Thus it enters some $B(p_i, r_i/4)$ and exits $B(p_i, r_i)$ since $\operatorname{diam}(\gamma) \ge \eta > 10 r_i$. On the coupling event of Lemma 3.8 that subarc lies in a loop $\widetilde{\gamma} \in \mathcal{L}_\delta(R_{\delta, i}^+)$ whose diameter is at least $3 r_i / 4 > r_i/2$ and which meets $\overline{B(p_i, r_i/4)} \cap \overline{B(\partial R_i^+, 2\rho_2)}$. By a union bound over $i = 1, \dots, N$ and (3.6) we get
\[
\begin{aligned}
\limsup_{\delta \downarrow 0} \mathbb{P}_{P_\delta}\!\Bigl(
  \rho_{\overline{B}}\bigl(\mathcal{L}_\delta(P_\delta),\,
    \mathcal{L}_\delta^{\overline{U}}(P_\delta)\bigr)
  > \tfrac{\eta}{2}\Bigr) &\le \frac{\varepsilon}{2}, \\
\mathbb{P}\!\Bigl(
  \rho_{\overline{B}}\bigl(\mathrm{CLE}_4(\Omega),\,
    \mathrm{CLE}_4(\Omega)^{\overline{U}}\bigr)
  > \tfrac{\eta}{2}\Bigr) &\le \frac{\varepsilon}{4}.
\end{aligned}
\]
Applying the triangle inequality for $d_{\mathrm{LP}}$ through $\mathcal{L}_\delta^{\overline{U}}(P_\delta)$ and $\mathrm{CLE}_4(\Omega)^{\overline{U}}$, together with Theorem 3(2b) and $\eta, \varepsilon \downarrow 0$, we obtain $\mathcal{L}_\delta(P_\delta) \Rightarrow \mathrm{CLE}_4(\Omega)$ in $(\mathcal{C}(\overline{B}), \rho_{\overline{B}})$. For any strictly inward sequence $\delta_n \downarrow 0$ with $\overline{P_{\delta_n}} \subset \Omega$, \cite[Lemma 5.6]{Ope26} gives convergence and uniform tightness in $\mathcal{S}(\Omega)$.
\end{proof}

\begin{proof}[Proof of Theorem 3(4)]
To build the infinite-volume limits and prove uniform localization, we choose $b_\delta \in 2\delta\mathbb{N}$ tending to $b$ on $S = \mathbb{R} \times (0, b)$. For $L_\delta \in 2\delta\mathbb{N}$ we exhaust $S_\delta$ and $Q_\delta$ (where $Q = (0, \infty)^2$) by the odd rectangles and squares
\[
R_{\delta, L_\delta}^S := [-L_\delta, L_\delta] \times [0, b_\delta],
\qquad
R_{\delta, L_\delta}^Q := [0, L_\delta]^2,
\]
where we delete the primal corner $(-L_\delta, 0)$ of $R_{\delta, L_\delta}^S$ and the northeast corner $(L_\delta, L_\delta)$ of $R_{\delta, L_\delta}^Q$.

Given $\varepsilon > 0$ and any bounded window $K$ intersected with the closed strip or quadrant (with full transverse extent if needed), we enlarge $K$ to a buffered window that contains all dual sites incident to an edge meeting $K$. At fixed $\delta > 0$ only finitely many starting dual sites are present, and all walks hit the horizontal killing boundary on $S$ (or the horizontal or vertical boundary on $Q$) almost surely in finite time. There is a fixed bounded box $K_0$ such that, for all large $L_\delta$,
\[
\mathbb{P}\bigl(\text{all required walks stay in } K_0
  \text{ before absorption}\bigr)
  \ge 1 - \frac{\varepsilon}{4}.
\]
Here we make this bound uniform over all small meshes $\delta$. The late-level net bound \cite[eq. (33)]{Ope26} applies with one or two killing sides. Adding a second killing side can only shorten stopping times, so the early-walk bottom-hitting and maximal bounds of \cite[Section 4.1, p. 20]{Ope26} are uniform as well. For large $A = A(K, \varepsilon)$ the finitely many early walks lie before absorption inside
\[
B_A^S := [-A, A] \times [0, b_\delta] \text{ on } S,
\qquad
B_A^Q := [0, A]^2 \text{ on } Q,
\]
with probability at least $1 - \varepsilon/4$.

On this confinement event the dual fundamental cycle of any primal edge in $K$ either does not hit the wired exterior or hits it twice and closes along the boundary arc that does not pass through the deleted root. In $Q$ opposite-side contacts close through $(0, 0)$ and not through $(L_\delta, L_\delta)$, but in $S$ same-side contacts close locally and top-to-bottom contacts close past $+L_\delta$. For $L_\delta' > L_\delta > 2A$ those closing arcs are homotopic outside $B_A^S$ away from the left root. Hence all primal edge orientations in $K$ agree, and at fixed $\delta > 0$ we establish local total-variation Cauchy convergence,
\[
\lim_{L_\delta, L_\delta' \to \infty}
  d_{\mathrm{TV}}\!\Bigl(
    \operatorname{Law}_{R_{\delta, L_\delta}^S}(\cdot|_K),\,
    \operatorname{Law}_{R_{\delta, L_\delta'}^S}(\cdot|_K)
  \Bigr) = 0,
\]
and the same limit holds on $Q_\delta$, which defines the infinite-volume measures on $S_\delta$ and $Q_\delta$. At the same time we get uniform localization, so that there is $L_0(K, \varepsilon) < \infty$ such that for all $L_\delta \ge L_0(K, \varepsilon)$ and all small $\delta$,
\[
\mathbb{P}\Bigl(
  \bigl(M_{S_\delta}^{(1)}, M_{S_\delta}^{(2)}\bigr)\big|_K
  = \bigl(M_{R_{\delta, L_\delta}^S}^{(1)},
    M_{R_{\delta, L_\delta}^S}^{(2)}\bigr)\big|_K
\Bigr) \ge 1 - \varepsilon,
\]
and the same coupling bound is valid for $Q_\delta$ and $R_{\delta, L_\delta}^Q$.

Here we rule out infinite components almost surely in both geometries.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Strip $S_\delta$ at fixed mesh $\delta > 0$:} Here we set
\[
h := \frac{b_\delta}{2\delta} \ge 1
\]
for the number of coarse face centers in one vertical column of $S_\delta$. In Wilson's algorithm we assign independent random-walk step stacks at all face centers and pop the next arrow on every step out of a vertex. Whenever the top arrow at every face center in a given column points straight up toward the wired top boundary, those arrows form a cycle-free path to the wired top that cannot be popped or erased. Any walk entering from below then hits that path. Hence every dual arrow in the column points straight up, which is an event of probability
\[
\mathbb{P}\bigl(\text{all } h \text{ top arrows point up}\bigr)
  = 4^{-h} > 0,
\]
and no horizontal primal edge across this column is in the primal tree $T$ except the bottom boundary edge, which is a bridge oriented left toward the left-end root.

Here we examine the vertical seam halfway between this face-center column and the fine primal column to its left. Every odd-row face center is matched vertically, every even-row horizontal midpoint strictly above the bottom and on the top boundary row is matched to the face center below it, and the bottom horizontal midpoint is matched to its right primal vertex. Hence no matching edge crosses this seam. For two independent matchings this barrier event satisfies
\[
\mathbb{P}\bigl(\text{two-matching column barrier}\bigr)
  \;\ge\; 4^{-2h} > 0,
\]
and disjoint columns are independent. When we place $k$ disjoint columns to the left and $k$ to the right of a finite box, uniformly in all large $R_{\delta, L_\delta}^S$ we have
\[
\mathbb{P}\bigl(\text{either side lacks a barrier column}\bigr)
  \;\le\; 2\bigl(1 - 4^{-2h}\bigr)^k.
\]
When we take the local limit and let $k \to \infty$, we see that every cycle is contained in a finite box almost surely.

\item \emph{Quarter-plane $Q_\delta$ at fixed mesh $\delta = 1$:} Here we take $r_0 \in \mathbb{N}$, $\varepsilon > 0$, and $L \in \mathbb{N}$ with $L > 2 r_0$. Any infinite path in $Q_1$ hitting $B(0, r_0) \cap \overline{Q}$ rescales by $1/L$ to a path in $Q_{1/L}$ that joins $B(0, r_0/L) \cap \overline{Q}$ to $\partial B(0, 1) \cap \overline{Q}$. By uniform localization we find an even integer $A = A(\varepsilon) \ge 4$ so that on $K = \overline{B(0, 2)} \cap \overline{Q}$, for all large $L$,
\[
\mathbb{P}\Bigl(
  \bigl(M_{Q_{1/L}}^{(1)}, M_{Q_{1/L}}^{(2)}\bigr)\big|_K
  = \bigl(M_{R_{1/L, A}^Q}^{(1)},
    M_{R_{1/L, A}^Q}^{(2)}\bigr)\big|_K
\Bigr) \ge 1 - \frac{\varepsilon}{2},
\]
where $R_{1/L, A}^Q = [0, A]^2$. On this coupling event the crossing forces a loop of $\mathcal{L}_{1/L}(R_{1/L, A}^Q)$ whose diameter is at least $1/2$ to pass within $r_0/L$ of $(0, 0) \in \partial[0, A]^2$, yet by Theorem 3(1) this probability vanishes:
\[
\lim_{L \to \infty} \mathbb{P}_{R_{1/L, A}^Q}\!\Bigl(
  \exists\,\gamma \in \mathcal{L}_{1/L}(R_{1/L, A}^Q) :
  \operatorname{diam}(\gamma) \ge \tfrac{1}{2},\,
  \operatorname{dist}\bigl(\gamma, (0, 0)\bigr) \le \tfrac{r_0}{L}
\Bigr) = 0.
\]
Sending $\varepsilon \downarrow 0$ and then taking the union over $r_0 \in \mathbb{N}$, we rule out infinite components almost surely.
\end{itemize}

Here we prove global curve convergence under disk compactifications. On $S_\delta$ and $R_{\delta, L_\delta}^S$ we define the transverse rescaling map and fix the conformal maps
\[
A_\delta(x, y) := \left(x,\, \frac{b}{b_\delta} y\right),
\qquad
F_S : S \to \mathbb{D},
\qquad
F_Q : Q \to \mathbb{D}.
\]
Here $A_\delta$ has uniform displacement $o(1)$, and it is $O(\delta)$ when $b_\delta$ rounds to the nearest positive multiple of $2\delta$. For $F_S$ we compose $z \mapsto e^{\pi z/b}$ with a Cayley map $\mathbb{H} \to \mathbb{D}$ that sends $-\infty, +\infty$ to $-1, +1 \in \partial\mathbb{D}$, and for $F_Q$ we compose $z \mapsto z^2$ with $F : \mathbb{H} \to \mathbb{D}$. All discrete cycles are almost surely finite, and every detecting window of $F_S$ or $F_Q$ covers finite lattice length at fixed $\delta$, so the pushed-forward ensembles lie almost surely in $\mathcal{C}(\overline{\mathbb{D}})$.

Here we introduce the finite continuum rectangles
\[
R_L^S := (-L, L) \times (0, b), \qquad
R_L^Q := (0, L)^2,
\]
and their disk images $D_L := F_S(R_L^S) \subset \mathbb{D}$ and $F_Q(R_L^Q) \subset \mathbb{D}$, which exhaust $\mathbb{D}$ as the omitted boundary arcs shrink to $\{-1, +1\}$ for $S$ and to $\{1\}$ for $Q$. Here we write $\psi_L : \mathbb{D} \to D_L$ for the Riemann map normalized by $\psi_L(0) = 0$ and $\psi_L'(0) > 0$. From parametrized Jordan boundary convergence we deduce uniform local connectivity, since compactness and injectivity of the limiting curve ensure that nearby boundary points have nearby parameters and thus a short connecting arc.

When we integrate $|\psi_L'|^2$ over circular crosscuts $C_r$ of radius $r \in (s, \sqrt{s})$ centered at any point of $\partial\mathbb{D}$, we find a crosscut whose image length is
\[
\inf_{r \in (s, \sqrt{s})}
  \operatorname{len}\bigl(\psi_L(C_r)\bigr)
  = O\!\left(\frac{1}{\sqrt{|\log s|}}\right).
\]
With the short boundary arc, that image crosscut cuts off a small cap that does not contain $0$. The maps $\psi_L$ are therefore equicontinuous up to $\partial\mathbb{D}$, and the same estimate holds for any fixed Jordan limit with fixed interior normalization, just as we used in the proof of Theorem~3(2) above. Combined with kernel convergence, this equicontinuity shows that
\[
\psi_L \longrightarrow \mathrm{id}_{\overline{\mathbb{D}}}
\quad \text{uniformly on } \overline{\mathbb{D}}, \qquad
F_S\bigl(\mathrm{CLE}_4(R_L^S)\bigr)
  \;\Rightarrow\; F_S\bigl(\mathrm{CLE}_4(S)\bigr)
\]
in $(\mathcal{C}(\overline{\mathbb{D}}), \rho_{\overline{\mathbb{D}}})$, where we push forward a single copy of $\mathrm{CLE}_4(\mathbb{D})$ along $\psi_L$, and the same limit holds for $Q$.

Here we fix $\varepsilon > 0$ and pick a bounded window $K_1 = [-a_1, a_1] \times [0, b]$ in $\overline{S}$, or $[0, a_1]^2$ in $\overline{Q}$, large enough that every component of $\overline{S} \setminus K_1$ maps under $F_S$ into a set of diameter below $\varepsilon/4$, and likewise for $\overline{Q} \setminus K_1$ under $F_Q$. Then we take a larger window $K_2 = [-a_2, a_2] \times [0, b]$ in $\overline{S}$, or $[0, a_2]^2$ in $\overline{Q}$, separated from $K_1$, whose relative outer boundary is
\[
\begin{aligned}
\partial_{\mathrm{out}} K_2 &:= \{\pm a_2\} \times [0, b]
  \quad \text{on } S, \\
\partial_{\mathrm{out}} K_2 &:= \bigl(\{a_2\} \times [0, a_2]\bigr)
  \cup \bigl([0, a_2] \times \{a_2\}\bigr)
  \quad \text{on } Q,
\end{aligned}
\]
where we pick $a_2$ large enough that no loop of $\mathrm{CLE}_4(S)$ or $\mathrm{CLE}_4(Q)$ meets both $K_1$ and $\partial_{\mathrm{out}} K_2$ outside probability $\varepsilon/8$.

Then we choose $L \ge 2 a_2$ large enough so that two properties hold. In the continuum we have
\[
d_{\mathrm{LP}}\!\Bigl(
  F_S\bigl(\mathrm{CLE}_4(R_L^S)\bigr),\,
  F_S\bigl(\mathrm{CLE}_4(S)\bigr)
\Bigr) \le \frac{\varepsilon}{8},
\]
and the no-crossing event between $K_1$ and $\partial_{\mathrm{out}} K_2$ holds in $R_L^S$ with probability at least $1 - \varepsilon/4$. On the lattice, for $L_\delta \to L$ and all small $\delta$, by uniform localization we couple $S_\delta$ and $R_{\delta, L_\delta}^S$ on a neighborhood $K_2^+$ of $K_2$ so that
\[
\mathbb{P}\Bigl(
  \bigl(M_{S_\delta}^{(1)}, M_{S_\delta}^{(2)}\bigr)\big|_{K_2^+}
  = \bigl(M_{R_{\delta, L_\delta}^S}^{(1)},
    M_{R_{\delta, L_\delta}^S}^{(2)}\bigr)\big|_{K_2^+}
\Bigr) \ge 1 - \frac{\varepsilon}{8}.
\]
Now we apply Theorem 3(1) on $R_{\delta, L_\delta}^S$ with the same adjustment $A_\delta$ and use Portmanteau on the closed crossing event with a small margin. With probability at least $1 - \varepsilon/2$, all loops of $A_\delta(\mathcal{L}_\delta(S_\delta))$ and $A_\delta(\mathcal{L}_\delta(R_{\delta, L_\delta}^S))$ meeting $K_1$ lie inside $K_2$ and match across both domains, but any unmatched loop lies outside $K_1$ and has $F_S$-diameter below $\varepsilon/4$. When we combine this bound with Theorem 3(1) and the limit $R_L^S \to S$ via the triangle inequality, we get
\[
d_{\mathrm{LP}}\!\Bigl(
  F_S\bigl(A_\delta(\mathcal{L}_\delta(S_\delta))\bigr),\;
  F_S\bigl(\mathrm{CLE}_4(S)\bigr)
\Bigr) < \varepsilon
\]
for all small $\delta$, and the same argument on $Q$ finishes the proof of Theorem 3(4).
\end{proof}

\section{Proofs of Whole-Plane Parseval, Global Height Bounds, and Theorem 4}
\label{app:height-nesting}

In this appendix we give the complete proofs deferred from Sections~4 and~5.

\begin{proof}[Proof of Lemma~\ref{lem:4.1}(2)]
(2) Here we fix $\varphi \in C_{c,0}^\infty(B(0, r_0))$, and for $R > 2 r_0$ we write
\[
S_R := 4\lambda^2
  \sum_{\gamma \in \mathcal{L}(B(0, R))} I_\gamma(\varphi)^2,
\qquad
S_{\mathbb{C}} := 4\lambda^2
  \sum_{\gamma \in \mathcal{L}(\mathbb{C})} I_\gamma(\varphi)^2.
\]
On $B(0, R)$, conditional Jensen's inequality gives the fourth-moment comparison, and we can also expand the conditional Rademacher fourth moment to get the same bound,
\[
S_R^2
  = \Bigl(\mathbb{E}\bigl[\Gamma_{B(0, R)}(\varphi)^2
    \mid \mathcal{L}(B(0, R))\bigr]\Bigr)^2
  \le \mathbb{E}\bigl[\Gamma_{B(0, R)}(\varphi)^4
    \mid \mathcal{L}(B(0, R))\bigr].
\]
When we take expectations, we use the Gaussian fourth moment on $B(0, R)$ to get
\[
\mathbb{E}[S_R^2]
  \le \mathbb{E}\bigl[\Gamma_{B(0, R)}(\varphi)^4\bigr]
  = 3\bigl(\operatorname{Var}\Gamma_{B(0, R)}(\varphi)\bigr)^2
  \le C(\varphi) < \infty
\]
uniformly for $R \ge 2 r_0$. Since $\int \varphi = 0$, the $\log R$ term cancels and
\[
\operatorname{Var}\Gamma_{B(0, R)}(\varphi)
  \;\xrightarrow{R \to \infty}\;
  \operatorname{Var}\Gamma_{\mathbb{C}}(\varphi).
\]
Hence $\{S_R\}_{R \ge 2 r_0}$ is uniformly integrable.

For any $\eta > 0$ we apply Lemma~\ref{lem:2.3}(2) to $B(0, R)$ via \cite[Proposition 4 and Section 3.2]{KW16}. For large $R$ we couple $\mathrm{CLE}_4(B(0, R))$ and $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ with probability at least $1 - \eta$ so that they share a separating loop $\gamma_*$ around $B(0, 2 r_0)$ and all loops inside $\operatorname{int}(\gamma_*)$. Any loop around $\gamma_*$ encloses $B(0, 2 r_0) \supset \operatorname{supp}\varphi$ and satisfies $I_\gamma(\varphi) = 0$ since $\int \varphi = 0$, and all remaining loops outside $\gamma_*$ do not meet $\operatorname{supp}\varphi$ and contribute $0$ as well. Thus $S_R = S_{\mathbb{C}}$ on this event, and by uniform integrability we get
\[
d_{\mathrm{TV}}\bigl(\operatorname{Law}(S_R),
  \operatorname{Law}(S_{\mathbb{C}})\bigr)
  \;\xrightarrow{R \to \infty}\; 0,
\qquad
\mathbb{E}[S_{\mathbb{C}}]
  = \lim_{R \to \infty} \mathbb{E}[S_R]
  = \operatorname{Var}\bigl(\Gamma_{\mathbb{C}}(\varphi)\bigr) < \infty.
\]
Here we take any increasing sequence $\mathcal{F}_k$ of finite $\mathcal{L}(\mathbb{C})$-measurable subcollections that eventually contains every loop with $I_\gamma(\varphi) \neq 0$, and we define $\Gamma_{\mathbb{C}}(\varphi)$ as the $L^2$-limit of $2\lambda \sum_{\gamma \in \mathcal{F}_k} \sigma_\gamma I_\gamma(\varphi)$. By orthogonality we have
\[
\mathbb{E}\!\left[
  \left(2\lambda \sum_{\gamma \in \mathcal{F}_m \setminus \mathcal{F}_k}
    \sigma_\gamma I_\gamma(\varphi)\right)^2\right]
  = 4\lambda^2\,\mathbb{E}\!\left[
    \sum_{\gamma \in \mathcal{F}_m \setminus \mathcal{F}_k}
    I_\gamma(\varphi)^2\right] \longrightarrow 0
\]
by dominated convergence since $\mathbb{E}[S_{\mathbb{C}}] < \infty$, and any two exhaustions share the same $L^2$-limit when we compare both with their union. Every loop with $I_\gamma(\varphi) \neq 0$ hits the connected ball $B(0, r_0) \supset \operatorname{supp}\varphi$, so the explicit subcollections
\[
\mathcal{F}_k := \bigl\{\gamma \in \mathcal{L}(\mathbb{C}) :
  \operatorname{diam}_{\widehat{\mathbb{C}}}(\gamma) > 1/k,\;
  \gamma \cap B(0, r_0) \neq \emptyset\bigr\}
\]
form a valid exhaustion. On the separator coupling event where signs are matched inside $\gamma_*$, we have $\Gamma_{\mathbb{C}}(\varphi_j) = \Gamma_{B(0, R)}(\varphi_j)$ for $j = 1, \dots, m$, so their joint characteristic functions are within $2\eta$. When we let $R \to \infty$ and then $\eta \downarrow 0$, we conclude that $\Gamma_{\mathbb{C}}$ is the centered whole-plane GFF modulo constants. With a smooth mass-one bump on nested balls we realize $\Gamma_{\mathbb{C}}$ in $H^{-1-\nu}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R}$ by the logarithmic covariance bound and \cite[Corollary 4.1]{BI25}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:4.2}(1)--(2)]
(1) Given a finite Temperleyan polygon $(P_\delta, r_\delta)$ and a subset $S \subset \mathcal{L}_\delta$ of cycles, we swap $M_1$ and $M_2$ along every cycle in $S$. That swap is a measure-preserving involution on double-dimer configurations that leaves $\mathcal{L}_\delta$ fixed and flips the orientation signs as
\[
\sigma_\gamma \longmapsto
\begin{cases}
-\sigma_\gamma & \text{if } \gamma \in S,\\
\sigma_\gamma & \text{if } \gamma \notin S.
\end{cases}
\]
On $\mathbb{H}_\delta$ and $\mathbb{C}_\delta$ every cycle is almost surely finite by \cite[Lemma 26]{Dub19} and Lemma~\ref{lem:2.2}(1). Every finite list of specified cycles is therefore contained inside large finite Temperleyan exhaustions where this involution preserves the uniform product law. When we test on cylinder functions by a monotone class argument, we pass conditional fairness to the local limit.

To prove signed convergence in $\mathcal{C}^{\pm}(X)$, we realize $\mathcal{L}_\delta \to \mathcal{L}$ almost surely by Skorokhod's theorem, sample independent fair signs on $\mathcal{L}$, and pick a measurable near-optimal matching $\pi_\delta$ between $\mathcal{L}_\delta$ and $\mathcal{L}$ whose cost is
\[
\operatorname{cost}(\pi_\delta)
  \le \rho_X(\mathcal{L}_\delta, \mathcal{L}) + \delta.
\]
Here we copy signs across $\pi_\delta$ and assign fresh independent fair signs to every unmatched loop. In $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}, \pm}(\Omega)$ we pick a finite prefix $(\overline{U}_1, \dots, \overline{U}_M)$ and couple signs on the largest filled restriction $\mathcal{L}_\delta^{\overline{U}_M, \mathrm{fill}}$, after which continuity-radius stability transfers signed convergence simultaneously to every $m \le M$, so that
\[
\mathcal{L}_\delta^{\overline{U}_m, \mathrm{fill}, \pm}
  \;\Longrightarrow\;
  \mathcal{L}^{\overline{U}_m, \mathrm{fill}, \pm}
  \qquad (1 \le m \le M).
\]
As $M \to \infty$ we get weak convergence in the countable product $\mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}, \pm}(\Omega)$.

(2) On a product tuple we evaluate the functional on the designated coordinate alone. In disk coordinates $I_\gamma(\varphi)$ is the integral of the pullback test density on $\mathbb{D}$ against the odd-winding indicator. In spherical coordinates we use planar winding parity and set $I_\gamma(\varphi) = 0$ if $\infty \in \gamma$, and this convention drops out in the limit since matched macroscopic limiting loops avoid $\infty$.

On $\mathbb{H}$, inside $\mathcal{L}^{\overline{U}_m, \mathrm{fill}}$ where $\operatorname{supp}\varphi \subset \overline{U}_m$, or in a full bounded box under global convergence, every loop of $\mathcal{L}$ is almost surely a zero-area simple Jordan curve whose diameter is not equal to $a$. Here we define
\[
\mathcal{F}_a := \bigl\{\gamma \in \mathcal{L} :
  \operatorname{diam}(\gamma) > a\bigr\},
\]
with $\mathcal{L}^{\overline{U}_m, \mathrm{fill}}$ in place of $\mathcal{L}$ on bounded domains. The subcollection $\mathcal{F}_a$ is finite, and every loop outside $\mathcal{L}^{\overline{U}_m, \mathrm{fill}}$ has $I_\gamma(\varphi) = 0$.

Here we take any convergent sequence $\mathcal{L}_k^{\pm} \to \mathcal{L}^{\pm}$. For large $k$, since no loop of $\mathcal{L}$ has diameter $a$ and every unmatched loop has diameter strictly below $a$, near-optimal sign-preserving matchings pair $\mathcal{F}_a$ bijectively with matching signs onto the exact subcollection of loops of $\mathcal{L}_k^{\pm}$, or of $(\mathcal{L}_k^{\pm})^{\overline{U}_m, \mathrm{fill}}$, whose diameter is strictly greater than $a$. For every matched pair $\gamma_k \to \gamma$, winding parity, $|\gamma| = 0$, and dominated convergence imply that
\[
\mathbf{1}_{\operatorname{int}(\gamma_k)}(x)
  \longrightarrow \mathbf{1}_{\operatorname{int}(\gamma)}(x)
  \quad (x \notin \gamma),
\qquad
I_{\gamma_k}(\varphi) \longrightarrow I_\gamma(\varphi).
\]
When we sum over this finite matched list, we deduce that $T^a(\varphi; \mathcal{L}_k^{\pm}) \to T^a(\varphi; \mathcal{L}^{\pm})$ almost surely.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:4.3}]
(1) Here we take $\Omega$ to be either $\mathbb{H}$ or a fixed flat-side-rooted rectilinear Jordan polygon $D$. We approximate $D$ by its standard coarse-grid roundings $(D_\delta, r_\delta)$ whose root is nearest the midpoint $x_D$ of an open horizontal or vertical side $I \subset \partial D$. On $\mathbb{H}$ we already have curve convergence by \cite[Theorem 1.1]{Ope26}, and on $D$ we have it by Proposition~\ref{prop:3.7}. Since $D$ has finitely many straight sides with positive separation between non-incident sides, for every compact $K' \Subset D$ we find disjoint rectilinear dual paths to disjoint accessible subintervals $J_k \subset I \setminus \{x_D\}$ satisfying
\[
\operatorname{dist}\bigl(J_k,\, \partial D \setminus I\bigr)
  \ge c(K') > 0
\]
uniformly in $\delta$. By \cite[Theorem 13]{Ken00} for the interior singular kernel and local odd reflection across $I$ at those separated endpoints, just as in Lemma~\ref{lem:3.2}, we verify \cite[Lemmas 2.3, 2.6, 2.8, and 2.12, and eq. (2.17)]{BI25} on $(D_\delta, r_\delta)$ with full boundary access.

For distinct points $x \neq y$ in $\Omega$, every loop enclosing both rounded faces has Euclidean diameter at least $|x - y| - O(\delta) > 0$. On $\mathbb{H}$ its disk-image fill contains both mapped marks and lies inside the convex hull of its trace, so its disk diameter is bounded below by a positive constant as well. By curve convergence and almost-sure point avoidance we get
\[
\operatorname{diam}(\gamma) \ge |x - y| - O(\delta) > 0,
\qquad
N_\delta(x, y) \;\Longrightarrow\; N(x, y; \mathcal{L}).
\]
By \cite[Lemma 2.12]{BI25} with $j = 2$ on an enlarged compact set for $\delta < |x - y|/4$, the family $\{N_\delta(x, y)\}$ is uniformly integrable. From \cite[eq. (2.3)]{BI25} and the continuum co-nesting expectation \cite[p. 6]{MWW15} we have
\[
\mathbb{E}\bigl[h_\delta(x) h_\delta(y)\bigr]
  = \mathbb{E}\bigl[N_\delta(x, y)\bigr]
  \;\longrightarrow\;
  \mathbb{E}\bigl[N(x, y; \mathcal{L})\bigr]
  = \frac{2}{\pi} G_\Omega(x, y)
  \qquad (x \neq y).
\]
On any compact set $K' \Subset \Omega$, by \cite[Lemma 2.8]{BI25} (which holds up to and including the rounded diagonal) we find an integrable majorant on $K' \times K'$. From \cite[Corollary 4.1 and Lemma 4.2]{BI25} on $K \Subset K' \Subset \Omega$ with exponent $\nu/2 > 0$ we then derive the uniform local Sobolev bound
\[
\bigl|\mathbb{E}[h_\delta(x) h_\delta(y)]\bigr|
  \le C_{K'}\bigl(1 + |\log|x - y||\bigr),
\qquad
\sup_{0 < \delta < \delta_K}
  \mathbb{E}\bigl[\|\widetilde{h}_\delta\|_{H^{-1-\nu/2}(K)}^2\bigr]
  < \infty.
\]
By dominated convergence we have $\lim_{\delta \downarrow 0} \mathbb{E}[\langle \widetilde{h}_\delta, \varphi\rangle^2] = \operatorname{Var}(\Gamma_\Omega(\varphi))$ for every $\varphi \in C_c^\infty(\Omega)$, and by Rellich--Kondrachov we get tightness in $H^{-1-\nu}(K)$.

(2) To satisfy the origin convention \cite[Section 4.1(ii)]{BLR20} while leaving the cut geometry near $R$ unchanged, we translate $R$ and $G_\delta^*$ together so that $0 \notin \overline{R}$. Here we pick a smooth bump $\chi_0$ equal to $1$ near $0$ and supported away from $\overline{R}$, we let $v_0$ be a translated lattice vertex closest to $0$, and we define
\[
\Phi_\delta(z) := z - v_0 \chi_0(z).
\]
Then $\Phi_\delta$ sends $v_0$ to $0$ by a smooth $O(\delta)$ perturbation in $C^2$ that is the identity near $\overline{R}$, so $G_\delta^*$ is unchanged near $\overline{R}$. Bounded density and bounded edge winding still hold, the $O(\delta)$ shift preserves Donsker invariance, and an interior-margin walk preserves uniform $3 \times 1$ crossings.

After we apply $\Phi_\delta$, we get the canonical induced graph of \cite[Section 4.2 and Section 5.1]{BLR20}, namely
\[
G_\delta^*(R_\delta) = R^{\#\delta}.
\]
Missing neighbors exit normally on the same sides with the same turning angles, and the clockwise boundary arc to $x_R$ crosses the same exit edges with identical right-angle turns. Here we set
\[
W_\delta := \frac{1}{2\pi}
  \bigl(h^{\#\delta}_{\mathrm{ext}}
    - \mathbb{E}[h^{\#\delta}_{\mathrm{ext}}]\bigr)
\]
for the centered coarse-Voronoi winding field. By \cite[Theorem 5.1 and Remark 5.2]{BLR20}, $W_\delta$ converges in $H^{-1-\nu}(R)$ to $\pi^{-1/2} \Gamma_R$. When we take the difference of two independent copies, we get
\[
\sqrt{\frac{\pi}{2}}\,(W_{\delta, 1} - W_{\delta, 2})
  \;\Longrightarrow\; \Gamma_R
  \quad \text{in } H^{-1-\nu}(R).
\]

Here we set $\rho_\delta(z) := h_\delta(z) - (W_{\delta, 1}(z) - W_{\delta, 2}(z))$ and we show deterministically that $\rho_\delta \to 0$ in $H^{-1-\nu}(R)$. Path reversal cancels the minus sign in Lemma~\ref{lem:3.1}, so the global sign matches \cite[eq. (5.1)]{BLR20}. Let $z$ be the center of a fine $\delta \times \delta$ face $f$ incident to a coarse face center $v \in G_\delta^* \cap R$. On the realized rectangle continued from its deleted corner along a common outward ray to $\infty$, by Lemma~\ref{lem:3.1} we have
\[
h_\delta(z) = -\operatorname{wind}\bigl(B_1(v) - B_2(v), z\bigr).
\]
Here we round the polygonal corners and apply \cite[Proposition 2.22 and Remark 2.25]{BL22} and \cite[Lemma 2.1]{BLR20} (compare \cite[Theorem 3]{KPW00}). That winding difference in radians is the difference in total turning angle of two paths. Both paths enter $v$ along the straight diagonal from $z$, follow the dual branches to the realized boundary, turn clockwise to the deleted corner, and exit along the ray. When we replace the final normal step and boundary arc by those on the fixed rectangle, the turning angles are unchanged. For any fixed outgoing grid edge at $v$, the four turning angles from the four incoming fine-face diagonals into that edge are
\[
\Bigl\{-\frac{3\pi}{4},\; -\frac{\pi}{4},\;
  +\frac{\pi}{4},\; +\frac{3\pi}{4}\Bigr\},
\qquad
-\frac{3\pi}{4} - \frac{\pi}{4} + \frac{\pi}{4} + \frac{3\pi}{4} = 0.
\]

All later turns for a given matching are the same across the four half-open fine faces tiling a full interior $2\delta \times 2\delta$ Voronoi cell $V(v)$. By path reversal in \cite[eq. (5.1)]{BLR20}, their reversed difference is $2\pi(W_{\delta, 1}(v) - W_{\delta, 2}(v))$ because both the common centering and the turn onto the ray cancel, so on any full interior Voronoi cell $V(v) \subset R$ we get
\[
\int_{V(v)} \rho_\delta(z)\,dz = 0
\qquad \text{and} \qquad
\operatorname*{ess\,sup}_{z \in V(v)} |\rho_\delta(z)| \le \frac{3}{4} < 2.
\]
Here we write $R_{\mathrm{bdry}}$ for the $O(\delta)$-wide boundary collar of boundary-row and clipped Voronoi cells. Any fine face in $R_{\mathrm{bdry}}$ is within a fixed number of lattice steps of the exterior, so $|h_\delta(z)| \le C_1$ deterministically. At any boundary-row face center $v$, all four incident fine faces already satisfy $|h_\delta| \le 2$ deterministically, and by the turning identity along an incident diagonal we get
\[
\bigl|W_{\delta, 1}(v) - W_{\delta, 2}(v)\bigr| \le 2 + \frac{3}{4} < 3,
\qquad
\operatorname*{ess\,sup}_{z \in R_{\mathrm{bdry}}} |\rho_\delta(z)| \le C_3,
\]
even on clipped cells.

Now we let $e_j \in H_0^1(R)$ be the Dirichlet eigenfunctions with $-\Delta_R e_j = \lambda_j e_j$, $\|e_j\|_{L^2(R)} = 1$, and $\|\nabla e_j\|_{L^2(R)} = \lambda_j^{1/2}$. On full cells $V(v) \subset R_{\mathrm{int}}$ we apply the cellwise Poincar\'e inequality, and on $R_{\mathrm{bdry}}$ (which has area $O(\delta)$) we apply Cauchy--Schwarz, so we get
\[
\begin{aligned}
\bigl|\langle \rho_\delta, e_j\rangle\bigr|
  &\le \sum_{V(v) \subset R_{\mathrm{int}}}
    \left|\int_{V(v)} \rho_\delta(z)
      \bigl(e_j(z) - \bar{e}_{j, V(v)}\bigr)\,dz\right|
    + \int_{R_{\mathrm{bdry}}} |\rho_\delta(z)|\,|e_j(z)|\,dz \\
  &\le C_4\bigl(\delta \lambda_j^{1/2} + \delta^{1/2}\bigr).
\end{aligned}
\]
We also have the uniform bound $|\langle \rho_\delta, e_j\rangle| \le \|\rho_\delta\|_{L^2(R)} \le C_5$ for all $j \ge 1$. For the rectangle eigenvalues $\lambda_{m, n} = \pi^2(m^2/a^2 + n^2/b^2)$, the series $\sum_{j \ge 1} \lambda_j^{-1-\nu}$ converges for any $\nu > 0$. When we split the spectral sum at $\lambda_j \le \delta^{-1}$ (where $\delta^2 \lambda_j \le \delta$), we obtain
\[
\begin{aligned}
\|\rho_\delta\|_{H^{-1-\nu}(R)}^2
  &= \sum_{\lambda_j \le \delta^{-1}}
    \lambda_j^{-1-\nu} \langle \rho_\delta, e_j\rangle^2
    + \sum_{\lambda_j > \delta^{-1}}
    \lambda_j^{-1-\nu} \langle \rho_\delta, e_j\rangle^2 \\
  &\le C_6 \delta \sum_{j \ge 1} \lambda_j^{-1-\nu}
    + C_5^2 \sum_{\lambda_j > \delta^{-1}} \lambda_j^{-1-\nu}
  \;\xrightarrow{\delta \downarrow 0}\; 0.
\end{aligned}
\]
Thus we conclude deterministically that $\rho_\delta \to 0$, hence $\widetilde{h}_\delta(R_\delta) \Rightarrow \Gamma_R$ in $H^{-1-\nu}(R)$.
\end{proof}

\begin{proof}[Proof of Theorem 1]
\emph{Part 1 ($\mathbb{H}$).} We combine \cite[Theorem 1.1]{Ope26}, Lemma 4.3(1), and Lemma 4.2(3) under hypothesis (i).

\emph{Part 2(a) (Arbitrary Carath\'eodory-kernel bounded simply connected domains).} Here we take any flat-side-rooted rectilinear Jordan comparison polygon $(D_{j, n}, r_{j, n}) \to (D_j, x_j)$ that we built in the proof of Theorem~3(2) (Appendix~\ref{app:whole-bounded}). By Proposition 3.7, Lemma 4.3(1), and Lemma 4.2(3) under hypothesis (i), we have joint convergence
\[
\bigl(\mathcal{L}_{\delta_n}^{\pm}(D_{j, n}),\,
  \widetilde{h}_{\delta_n}(D_{j, n})\bigr)
  \;\Longrightarrow\;
  \bigl(\mathcal{L}^{\pm}(D_j),\, \Gamma_{D_j}\bigr)
  \quad \text{in }
  \mathcal{C}_{\mathrm{loc}}^{\mathrm{fill}, \pm}(D_j)
  \times H^{-1-\nu}_{\mathrm{loc}}(D_j).
\]
For any fixed open set $K \Subset \Omega$ and large $j$, the discrete height marginal on $K$ converges as $n \to \infty$. As $j \to \infty$, by smooth compact convergence of the normalized inverse maps, the containing-disk logarithmic Green bound, and local Sobolev tightness with $\nu/2$ slack (as in Lemma 4.3(1)), we establish the iterated height limits
\[
\widetilde{h}_{\delta_n}(D_{j, n})\big|_K
  \;\Longrightarrow\; \Gamma_{D_j}\big|_K
  \quad (n \to \infty),
\qquad
\Gamma_{D_j}\big|_K
  \;\Longrightarrow\; \Gamma_\Omega\big|_K
  \quad (j \to \infty).
\]

Along any subsequence whose normalized root angle converges, we apply (3.5) on $\overline{K}$ to transfer this iterated marginal convergence to the target sequence, and by exhausting $\Omega$ we deduce height convergence in $H^{-1-\nu}_{\mathrm{loc}}(\Omega)$. Every subsequence has such a further subsequence, and the limiting GFF does not depend on the root angle, so the full sequence converges in marginal law:
\[
\widetilde{h}_{\delta_n} \;\Longrightarrow\; \Gamma_\Omega
\qquad \text{in } H^{-1-\nu}_{\mathrm{loc}}(\Omega).
\]
Using the ambient diameter in the chosen filled coordinate, from Theorem 3(2) and Lemma 4.2(3) under hypothesis (ii) we conclude the joint limit.

\emph{Part 2(b) (Global curve and Sobolev upgrades).} Here we take a marked-close flat-side aligned rectilinear Jordan polygon $(P_\delta, r_\delta)$. By global curve tightness (Theorem 3(3)) and marginal height convergence (Part 2(a)), we extract joint subsequential limits and identify them via Lemma 4.2(3) under hypothesis (ii). On a canonical odd corner-rooted rectangle $R_\delta \to R$ we run the same argument using Theorem 3(1), Lemma 4.3(2), and Lemma 4.2(3) under hypothesis (ii) via spectral eigenfunction $L^2$-approximation. These two steps give joint convergence in the stronger product spaces
\[
\mathcal{C}^{\pm}(\overline{B}) \times H^{-1-\nu}_{\mathrm{loc}}(\Omega)
\qquad \text{and} \qquad
\mathcal{C}^{\pm}(\overline{B}) \times H^{-1-\nu}(R),
\]
respectively. Along strictly inward sequences $\delta_n \downarrow 0$ on $(P_\delta, r_\delta)$, by Theorem 3(3) we upgrade the curve coordinate to $\mathcal{S}^{\pm}(\Omega)$.

\emph{Part 3 (Whole-plane $\mathbb{C}$ modulo constants and $\mathrm{PSL}_2(\mathbb{C})$ M\"obius invariance).} Here we fix $r_0 > 0$, $K = B(0, r_0)$, and $\eta \in (0, 1)$, we put $r_0' := \max(r_0, 10/\eta)$, and we pick $R_0 > 2 r_0'$ and $M \ge \max(M_0(\eta/8) \cdot 2 R_0,\, M_*(R_0, \eta/5))$ as in Theorem~2. The discrete coupling event $\mathcal{E}_1 \cap \mathcal{E}_2$ from the proof of Theorem~2 occurs with probability at least $1 - \eta/4$ for all small $\delta$. On $\mathcal{E}_1 \cap \mathcal{E}_2$ we have $\rho_{\widehat{\mathbb{C}}}^{\pm}(\mathcal{L}_\delta^{\pm}(\mathbb{C}), \mathcal{L}_\delta^{\pm}(\mathbb{H}_{s(M, \delta)})) \le \eta/5$ and
\[
\widetilde{h}_\delta(\mathbb{C})\big|_{C_{c,0}^\infty(K)}
  = \widetilde{h}_\delta(\mathbb{H}_{s(M, \delta)})
    \big|_{C_{c,0}^\infty(K)}
  \qquad \text{in } H^{-1-\nu}_0(K),
\]
since any loop that does not meet $B(0, r_0)$ integrates to zero against $\varphi \in C_{c,0}^\infty(K)$. In the continuum, the separator event $\mathcal{F}_{\mathrm{sep}}$ of Lemma~\ref{lem:2.3}(2) holds with probability at least $1 - \eta/5$. Inside $\gamma_*$ we match signs, and then by Lemma~\ref{lem:4.1}(2) and \cite[Section 1.2]{ASW19} we have both $\rho_{\widehat{\mathbb{C}}}^{\pm}(\mathcal{L}^{\pm}(\mathbb{H}_M), \mathcal{L}^{\pm}(\mathbb{C})) \le \eta/5$ and $\Gamma_{\mathbb{H}_M}|_{C_{c,0}^\infty(K)} = \Gamma_{\mathbb{C}}|_{C_{c,0}^\infty(K)}$ in $H^{-1-\nu}_0(K)$.

Part 1 applies on the shifted half-plane $\mathbb{H}_{s(M, \delta)}$. We set $a = i(s(M, \delta) - M)$, hence $|a| \le 3\delta$. By Lemma~\ref{lem:4.3}(1) we have a uniform $L^2$-bound on $\widetilde{h}_\delta(\mathbb{H}_{s(M, \delta)})$ in $H^{-1-\nu/2}(K')$ for $K \Subset K' \Subset \mathbb{H}_{s(M, \delta)}$. With the Fourier multiplier bound
\[
\|\tau_a \varphi - \varphi\|_{H^{1+\nu/2}(\mathbb{C})}
  \le C |a|^{\min(1, \nu/2)} \|\varphi\|_{H^{1+\nu}(\mathbb{C})},
\]
we remove the $O(\delta)$ shift. When we let $\eta \downarrow 0$ we obtain joint convergence in $\mathcal{C}^{\pm}(\widehat{\mathbb{C}}) \times H^{-1-\nu}_0(K)$, and hence in
\[
\mathcal{C}^{\pm}(\widehat{\mathbb{C}})
  \times \bigl(H^{-1-\nu}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R}\bigr).
\]

To check M\"obius invariance we fix $\Psi \in \mathrm{PSL}_2(\mathbb{C})$ and $\varphi \in C_{c,0}^\infty(\mathbb{C})$ supported away from $\Psi(\infty)$. By fixed-point avoidance and Fubini, almost surely all loops $\gamma \in \mathcal{L}(\mathbb{C})$ are zero-area Jordan curves that do not hit $\{\infty, \Psi^{-1}(\infty)\}$. Here $\Psi(\operatorname{int}(\gamma)) = \operatorname{ext}(\Psi(\gamma))$ if $\Psi^{-1}(\infty) \in \operatorname{int}(\gamma)$, and $|\Psi(\gamma)| = 0$ and $\int_{\mathbb{C}} \varphi = 0$. By conformal change of variables we therefore get
\[
\varphi_\Psi(z) := |\Psi'(z)|^2 \varphi(\Psi(z)),
\qquad
I_{\Psi(\gamma)}(\varphi)
  = \varepsilon_\Psi(\gamma)\, I_\gamma(\varphi_\Psi),
\]
where $\varphi_\Psi \in C_{c,0}^\infty(\mathbb{C})$ vanishes near $\infty$ and $\Psi^{-1}(\infty)$, and $\varepsilon_\Psi(\gamma)$ is $+1$ if $\Psi^{-1}(\infty) \notin \operatorname{int}(\gamma)$ and $-1$ otherwise. By Lemma~\ref{lem:4.1}(2) the $L^2$-limit $\Gamma_{\mathbb{C}}(\varphi)$ does not depend on the chosen finite $\mathcal{L}(\mathbb{C})$-measurable exhaustion. For the signed action $\Psi \cdot (\gamma, \sigma) := (\Psi\gamma, \varepsilon_\Psi(\gamma)\sigma)$ we therefore have
\[
\bigl\langle \Gamma_{\mathbb{C}}(\Psi \cdot
    \mathcal{L}^{\pm}(\mathbb{C})),\, \varphi\bigr\rangle
  = \bigl\langle \Gamma_{\mathbb{C}}(\mathcal{L}^{\pm}(\mathbb{C})),\,
    \varphi_\Psi\bigr\rangle
  \qquad \text{in } L^2
\]
for all $\varphi \in C_{c,0}^\infty(\mathbb{C} \setminus \{\Psi(\infty)\})$. Write $\Psi(z) = (az + b)/(cz + d)$ with $ad - bc = 1$. Then
\[
\log|\Psi(z) - \Psi(w)| - \log|z - w|
  = -\log|cz + d| - \log|cw + d|.
\]
The right-hand side is a sum of one-variable functions, so it drops out of the logarithmic energy pairing of mean-zero densities, and $\varphi \mapsto \varphi_\Psi$ is an exact logarithmic-energy isometry. By cutting out a shrinking smooth radial bump around $\Psi(\infty)$ and restoring zero mass with a bump away from $\Psi(\infty)$, we extend this identity in logarithmic energy to all $\varphi \in C_{c,0}^\infty(\mathbb{C})$. By Theorem~2 and \cite[Theorem 1]{KW16}, $\mathcal{L}(\mathbb{C})$ is $\mathrm{PSL}_2(\mathbb{C})$-invariant, and multiplying conditionally i.i.d. fair signs by $\varepsilon_\Psi(\gamma)$ does not change their law. Hence the joint law of $(\mathcal{L}^{\pm}(\mathbb{C}), \Gamma_{\mathbb{C}})$ is $\mathrm{PSL}_2(\mathbb{C})$-invariant.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~4(1)]
We take either $\Omega = \mathbb{H}$ with $\Omega_\delta = \mathbb{H}_\delta$, or a fixed simple rectilinear Jordan polygon $\Omega \subsetneq \mathbb{C}$ marked at the midpoint $x_{\mathrm{ref}}$ of an open horizontal or vertical boundary edge $I \subset \partial\Omega$ with its standard coarse-grid roundings $(P_\delta, r_\delta)$ ($r_\delta$ nearest $x_{\mathrm{ref}}$). By \cite[Theorem 1.1]{Ope26} and Theorem~1(1) on $\mathbb{H}$, and by Theorem~3(3) and Theorem~1(2b) on polygons (putting $P_\delta := \mathbb{H}_\delta$ when $\Omega = \mathbb{H}$), we already have global curve convergence alongside local filled convergence and joint GFF convergence:
\[
\bigl(\mathcal{L}_\delta^{\pm}(P_\delta),\,
  \widetilde{h}_\delta(P_\delta)\bigr)
  \;\Longrightarrow\;
  \bigl(\mathcal{L}^{\pm}(\Omega),\, \Gamma_\Omega\bigr).
\]
Along strictly inward sequences the curve limit holds in $\mathcal{S}^{\pm}(\Omega)$ as well. Since $\Omega$ is a fixed rectilinear polygon with macroscopic one-sided neighborhoods along $I$, we follow Lemma~\ref{lem:4.3}(1) and join any compact $K' \Subset \Omega$ by disjoint dual paths to disjoint accessible subintervals $J_k \subset I \setminus \{x_{\mathrm{ref}}\}$ with
\[
\operatorname{dist}\bigl(J_k,\, \partial\Omega \setminus I\bigr)
  \ge c(K') > 0
\]
uniformly in $\delta$. Combining \cite[Theorem 13]{Ken00} with local odd reflection across $I$ at those separated endpoints as in Lemma~\ref{lem:3.2}, we see that all hypotheses of \cite[Lemmas 2.3, 2.6, 2.8, and 2.12, and eq. (2.17)]{BI25} hold on $(P_\delta, r_\delta)$. When $I$ is vertical we rotate coordinates and take the horizontal shift in the rotated frame for the two-point regularization, using \cite[Theorem 1.1]{MWW15} for the transformation of the limiting centered field. We fix nested relatively compact open sets $K \Subset K' \Subset \widetilde{K} \Subset \Omega$ and a scale
\[
K \Subset K' \Subset \widetilde{K} \Subset \Omega,
\qquad
0 < \varepsilon
  < \tfrac{1}{4}\operatorname{dist}(K', \partial\widetilde{K}),
\]
so that once $\delta$ is small, the rounded faces $f_\delta(z)$ and $f_\delta(z + \varepsilon)$ are distinct and lie in $\widetilde{K}$ for every $z \in K'$.

On bounded domains we pass from curve convergence to count convergence (both at separated points and in the $K'$ integral) through a filled exhaustion window $\overline{W} \Subset \Omega$ that contains $\overline{\widetilde{K}}$. By Theorem 3(2a) and continuum disk finiteness, every loop in $\overline{W}$ is inside a fixed compact subset of $\Omega$ with probability arbitrarily close to $1$. In a joint Skorokhod realization along any sequence we choose compact sets $L_j$ so that for small $\delta$,
\[
\mathbb{P}\bigl(\exists\,\gamma \in
    \mathcal{L}_\delta^{\overline{W}, \mathrm{fill}}
    : \gamma \not\subset L_j\bigr) \le 2^{-j},
\qquad
\mathbb{P}\bigl(\exists\,\gamma \in
    \mathcal{L}^{\overline{W}, \mathrm{fill}}
    : \gamma \not\subset L_j\bigr) \le 2^{-j}.
\]
On both confined sets, Euclidean and spherical matching distances are comparable up to an $L_j$-dependent factor. As $\delta \downarrow 0$ and then $j \to \infty$, we deduce convergence in probability in Euclidean matching distance with the same joint coordinates, and along a subsequence we have almost-sure Euclidean convergence. On $\mathbb{H}$ every loop enclosing two marks has disk diameter at least their disk separation, so winding stability at the finitely many limiting marks and this lower bound yield count convergence in both cases. Here we define
\[
\begin{aligned}
\phi_\delta^\varepsilon(x) &:= N_\delta(x, x + \varepsilon)
  - \mathbb{E}\bigl[N_\delta(x, x + \varepsilon)\bigr],\\
\phi^\varepsilon(x; \mathcal{L}) &:= N(x, x + \varepsilon; \mathcal{L})
  - \mathbb{E}\bigl[N(x, x + \varepsilon; \mathcal{L})\bigr].
\end{aligned}
\]
By \cite[Corollary 4.1 and Lemma 4.2]{BI25} we bound the local Sobolev error by
\[
\begin{aligned}
\mathbb{E}\bigl[\|\phi_\delta
    - \phi_\delta^\varepsilon\|_{H^{-1-\nu}(K)}^2\bigr]
  &\le C_{K, K', \nu}
    \iint_{K' \times K'} \bigl|\operatorname{Cov}\bigl(
      (\phi_\delta - \phi_\delta^\varepsilon)(x),\\
  &\qquad\qquad\qquad\qquad
      (\phi_\delta - \phi_\delta^\varepsilon)(y)\bigr)\bigr|\,dx\,dy.
\end{aligned}
\]

Continuing from the four-point covariance identity~(5.1) and alternating sum in Section~5.1, we now carry out the three analytic steps.

\emph{(i) Pointwise limit as $\delta \downarrow 0$ at fixed $\varepsilon > 0$.} For Lebesgue-a.e. $(x, y) \in K' \times K'$ none of the four cross distances vanishes:
\[
x - y \notin \{0, \varepsilon, -\varepsilon\},
\qquad
\min\bigl(|a - c|,\, |a - d|,\, |b - c|,\, |b - d|\bigr) > 0.
\]
Even when $a = b$ or $c = d$, any triple drawn from $\{a, b, c, d\}$ has diameter bounded below for small $\delta$, and in \cite[eq. (2.17)]{BI25} the logarithmic power $\lfloor(n - 3)/2\rfloor$ is $0$ for $n = 4$. By Lemma 4.3(1) on every cross pair we obtain
\[
F_\delta(a, b, c, d) \;\xrightarrow{\delta \downarrow 0}\; 0,
\qquad
\mathcal{K}_\delta(p, q) \;\xrightarrow{\delta \downarrow 0}\;
  G(p, q) := \frac{2}{\pi} G_\Omega(p, q).
\]

In the bracketed sum on the right of (5.1), every count involves at least one cross pair at positive distance. We have curve convergence by \cite[Theorem 1.1]{Ope26} on $\mathbb{H}$ and by Theorem 3(2) on $P_\delta$ on a filled continuity window containing $\widetilde{K}$, so with almost-sure point avoidance the tuple of cross counts and $N_{abcd}$ converges in law to the $\mathrm{CLE}_4(\Omega)$ counts. Since $N_{abcd}$ is dominated by any cross-pair count and \cite[Lemma 2.12]{BI25} at $j = 4$ gives uniform $L^4$-bounds at distinct cross points, by uniform integrability we deduce as $\delta \downarrow 0$ that
\[
\begin{aligned}
C_{\delta; u, v}(x, y) \;\longrightarrow\; C_{u, v}(x, y)
  &:= G(a, c) G(b, d) + G(a, d) G(b, c) \\
  &\quad - \mathbb{E}\bigl[N(a, c) N(b, d)
    + N(a, d) N(b, c) - 2 N(a, b, c, d)\bigr].
\end{aligned}
\]

\emph{(ii) Uniform $L^1$ domination at fixed $\varepsilon > 0$.} Here we work on the enlarged compact $\widetilde{K}$. Whenever a cross pair $a, c \in \widetilde{K}$ satisfies $|a - c| \ge 4\delta$, the rounded faces $f_\delta(a)$ and $f_\delta(c)$ are distinct and \cite[Lemma 2.12]{BI25} bounds $\mathbb{E}[N_{ac}^2]$. When $|a - c| < 4\delta$, we pick a dual face $a'$ adjacent to $f_\delta(a)$ at distance $\delta$. Since the joining dual edge crosses at most one loop, we have $N_{ac} \le N_\delta(a) \le N_\delta(a, a') + 1$, and by \cite[Lemma 2.12]{BI25} (or equivalently \cite[eq. (2.6), Lemma 2.6, and Lemma 2.8]{BI25}) we derive
\[
\mathbb{E}[N_{ac}^2] \le C\bigl(1 + |\log|a - c||^2\bigr)
  \quad (|a - c| \ge 4\delta),
\qquad
\mathbb{E}\bigl[N_\delta(a)^2\bigr] \le C\bigl(1 + \log^2\delta\bigr).
\]

Now we split $(K')^2$ along the three narrow strips where $\min(|x - y|, |x - y + \varepsilon|, |x - y - \varepsilon|) < 4\delta$. By Cauchy--Schwarz on the one-point counts, $|C_{\delta; u, v}|$ integrates to $O(\delta^2 (1 + \log^2\delta)) \to 0$ across these strips. Away from them every cross distance is at least $4\delta$. There \cite[eq. (2.17)]{BI25} bounds $F_\delta$ uniformly on $(K')^2$, and by Cauchy--Schwarz with \cite[Lemma 2.8 and Lemma 2.12]{BI25} we bound
\[
\bigl|C_{\delta; u, v}(x, y)\bigr|
  \;\le\; C\biggl(1 + \sum_{w \in \{0, \pm\varepsilon\}}
    \bigl|\log|x - y + w|\bigr|^2\biggr).
\]
Since $\log^4$ is locally integrable in $\mathbb{R}^2$, this majorant has uniformly bounded $L^2(K' \times K')$ norm, hence uniform integrability holds and we conclude that $C_{\delta; u, v} \to C_{u, v}$ in $L^1(K' \times K')$ as $\delta \downarrow 0$.

\emph{(iii) Cancellation as $\varepsilon \downarrow 0$.} Here we take distinct points $x \neq y$ in $K'$. Almost surely, only finitely many loops of $\mathcal{L}$ have fill meeting $\widetilde{K}$ and diameter at least $|x - y|/2$, and none of them passes through $x$ or $y$. As $\varepsilon \downarrow 0$, all four cross counts and the fourfold count therefore converge almost surely:
\[
N(a, c),\, N(b, d),\, N(a, d),\, N(b, c),\, N(a, b, c, d)
  \;\xrightarrow{\varepsilon \downarrow 0}\; N(x, y)
  \qquad \text{a.s.}
\]
By \cite[Theorem 1.3]{MWW15} at $j = 4$, their products are uniformly integrable at fixed distinct points. The same translated log-square majorant dominates all four continuum kernels uniformly in $L^2(K' \times K')$, so as $\varepsilon \downarrow 0$ we obtain
\[
C_{u, v}(x, y) \;\xrightarrow{\varepsilon \downarrow 0}\;
  2 G(x, y)^2 - 2\mathbb{E}\bigl[N(x, y)^2\bigr]
  + 2\mathbb{E}\bigl[N(x, y)\bigr]
  \qquad \text{in } L^1(K' \times K').
\]
Hence $C_{0, 0} - C_{0, \varepsilon} - C_{\varepsilon, 0} + C_{\varepsilon, \varepsilon} \to 0$ in $L^1(K' \times K')$. Combining all three steps, we find functions $\alpha(\varepsilon) \to 0$ as $\varepsilon \downarrow 0$ and $\beta(\varepsilon, \delta) \to 0$ as $\delta \downarrow 0$ at fixed $\varepsilon$ such that
\[
\mathbb{E}\bigl[\|\phi_\delta
    - \phi_\delta^\varepsilon\|_{H^{-1-\nu}(K)}^2\bigr]
  \;\le\; C_{K, K', \nu}\bigl(\alpha(\varepsilon)
    + \beta(\varepsilon, \delta)\bigr). \tag{5.2}
\]

Now pick $\varepsilon \in (0, \frac{1}{4}\operatorname{dist}(K', \partial\widetilde{K}))$. By Theorem 1(1)--(2) and Skorokhod's theorem, we realize $(\mathcal{L}_\delta^{\pm}, \widetilde{h}_\delta) \to (\mathcal{L}^{\pm}, \Gamma_\Omega)$ almost surely, passing to the further subsequence above for Euclidean window convergence if needed. For $\delta < \varepsilon/4$ and any $x \in K$, the rounded faces $f_\delta(x)$ and $f_\delta(x + \varepsilon)$ are distinct and lie in $\widetilde{K}$. Any loop contributing to $N_\delta(x, x + \varepsilon)$ has fill meeting $\widetilde{K}$ and satisfies a uniform diameter lower bound. On $\mathbb{H}$, convexity of the disk-image hull and local uniform continuity of $F^{-1}$ give a positive disk-diameter lower bound as well. For Lebesgue-a.e. $x \in K$, we therefore get
\[
\operatorname{diam}(\gamma) \ge \varepsilon - O(\delta)
  \ge \frac{\varepsilon}{2},
\qquad
N_\delta(x, x + \varepsilon)
  \;\xrightarrow{\delta \downarrow 0}\;
  N(x, x + \varepsilon; \mathcal{L})
  \quad \text{a.s.}
\]
By \cite[Lemma 2.12]{BI25} and Vitali's convergence theorem on $K \times \Omega_{\mathrm{prob}}$, there is $\delta_0(K, \varepsilon) > 0$ such that
\[
\sup_{0 < \delta < \delta_0(K, \varepsilon),\; x \in K}
  \mathbb{E}\bigl[N_\delta(x, x + \varepsilon)^4\bigr] < \infty,
\qquad
\mathbb{E}\bigl[\|\phi_\delta^\varepsilon
  - \phi^\varepsilon(\mathcal{L})\|_{L^2(K)}^2\bigr]
  \;\xrightarrow{\delta \downarrow 0}\; 0.
\]
Since $L^2(K) \hookrightarrow H^{-1-\nu}(K)$ is continuous, the subsequence criterion gives for any admissible $\varepsilon > 0$ that
\[
\bigl(\mathcal{L}_\delta^{\pm},\, \widetilde{h}_\delta,\,
  \phi_\delta^\varepsilon\bigr)
  \;\Longrightarrow\;
  \bigl(\mathcal{L}^{\pm},\, \Gamma_\Omega,\,
    \phi^\varepsilon(\mathcal{L})\bigr).
\]
By \cite[Proposition 4.2 and Corollary 4.1]{BI25}, $\mathbb{E}[\|\phi^\varepsilon(\mathcal{L}) - \phi(\mathcal{L})\|_{H^{-1-\nu}(K)}^2] \to 0$ as $\varepsilon \downarrow 0$. Combining this with (5.2), we get Part 1 on $H^{-1-\nu}(K)$ by the convergence-together theorem. Exhausting $\Omega$ by $K_n \uparrow \Omega$ extends it to $H^{-1-\nu}_{\mathrm{loc}}(\Omega)$.
\end{proof}

\begin{proof}[Proof of Theorem 4(2)]
\emph{Construction and stationarity of the continuum relative nesting field $\phi^{\mathrm{rel}}\allowbreak (\mathcal{L}(\mathbb{C}))$.} Fix $r_0 > 0$ and put $K = B(0, r_0)$. For $t \in (0, 1)$ and $\mathcal{L}(\mathbb{C}) \sim \mathrm{CLE}_4(\widehat{\mathbb{C}})$, we define
\[
N_t^{\mathrm{rel}}(x; 0; \mathcal{L}(\mathbb{C}))
  := \sum_{\gamma \in \mathcal{L}(\mathbb{C})}
    \Bigl(\mathbf{1}_{\{\{x, x + t\} \subset \operatorname{int}(\gamma)\}}
    - \mathbf{1}_{\{\{0, t\} \subset \operatorname{int}(\gamma)\}}\Bigr)
  \qquad (x \in K).
\]
Any contributing loop meets $\overline{B(0, r_0 + 1)}$ and has Euclidean diameter at least $t$. By compactness, its spherical chordal diameter has a positive lower bound depending only on $(r_0, t)$, so only finitely many loops enter the sum. Given $\eta > 0$, we choose
\[
R_0 := \max(2 r_0 + 2,\, 10/\eta),
\qquad
M > \max\bigl(2 r_0 + 2,\, M_*(R_0, \eta)\bigr).
\]
By Lemma~\ref{lem:2.3}(2), we couple $\mathcal{L}(\mathbb{C})$ and $\mathcal{L}(\mathbb{H}_M)$ so that on an event $\mathcal{F}_{\mathrm{sep}}$ of probability at least $1 - \eta$, they share a separating loop $\gamma_*$ enclosing $B(0, R_0)$ and have the exact same loops inside $\operatorname{int}(\gamma_*)$. On $\mathcal{F}_{\mathrm{sep}}$, loops surrounding $\gamma_*$ cancel out for all $t \in (0, 1)$. For any $\varphi \in C_{c,0}^\infty(K)$, we therefore get
\[
\begin{aligned}
\bigl\langle N_t^{\mathrm{rel}}(\cdot; 0; \mathcal{L}(\mathbb{C})),\,
  \varphi\bigr\rangle
  &= \bigl\langle N(x, x + t; \mathcal{L}(\mathbb{H}_M)),\,
    \varphi\bigr\rangle \\
  &= \bigl\langle \phi^t(\mathcal{L}(\mathbb{H}_M)),\, \varphi\bigr\rangle
    + \int_K \varphi(x)\,\mathbb{E}_{\mathbb{H}_M}
      \bigl[N(x, x + t)\bigr]\,dx.
\end{aligned} \tag{5.3}
\]
By \cite[p. 6]{MWW15} and \cite[eq. (2.3) and Lemma 2.8]{BI25},
\[
\begin{aligned}
\mathbb{E}_{\mathbb{H}_M}\bigl[N(x, x + t)\bigr]
  &= \frac{2}{\pi} G_{\mathbb{H}_M}(x, x + t)
   = \frac{1}{\pi^2}\log\frac{|2i(M + \operatorname{Im} x) - t|}{t} \\
  &= \frac{1}{\pi^2}\log\frac{2M}{t}
   + \frac{1}{\pi^2}\log\left|1 + \frac{\operatorname{Im} x}{M}
     + \frac{it}{2M}\right|.
\end{aligned}
\]

Since $\varphi \in C_{c,0}^\infty(K)$ has mean zero, the constant $\pi^{-2}\log(2M/t)$ integrates to zero. The remaining deterministic drift converges uniformly on $K$ as $t \downarrow 0$:
\[
g_{M, t}(x)
  := \frac{1}{\pi^2}\log\left|1 + \frac{\operatorname{Im} x}{M}
    + \frac{it}{2M}\right|
  \;\xrightarrow{t \downarrow 0}\;
  g_M(x) := \frac{1}{\pi^2}
    \log\left(1 + \frac{\operatorname{Im} x}{M}\right),
\]
with $\sup_{x \in K,\, t \in (0, 1)} |g_{M, t}(x)| \le C(r_0 + 1)/M$. By \cite[Proposition 4.2 and Corollary 4.1]{BI25}, $\phi^t(\mathcal{L}(\mathbb{H}_M)) \to \phi(\mathcal{L}(\mathbb{H}_M))$ in $L^2(H^{-1-\nu}(K))$ as $t \downarrow 0$. Taking $M$ large first, we see that
\[
\bigl\{N_t^{\mathrm{rel}}(\cdot; 0; \mathcal{L}(\mathbb{C}))|_{C_{c,0}^\infty(K)}\bigr\}_{t \in (0, 1)}
\]
is Cauchy in probability in $H^{-1-\nu}_0(K)$ as $t \downarrow 0$. Its limit is an $\mathcal{L}(\mathbb{C})$-measurable distribution $\phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C})) \in H^{-1-\nu}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R}$, which we realize consistently on nested balls using a fixed smooth mass-one bump. A translation shifts $N_t^{\mathrm{rel}}$ only by an additive constant (a change of basepoint), and a positive dilation by $a > 0$ rescales $t$ to $t/a$, which drops out as $t \downarrow 0$. Together with translation and dilation invariance of $\mathrm{CLE}_4(\widehat{\mathbb{C}})$ \cite{KW16}, this shows that the law of $\phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C}))$ is invariant under translations and positive dilations of $\mathbb{C}$.

On $\mathcal{F}_{\mathrm{sep}}$ with matched signs inside $\gamma_*$, we also have $\rho_{\widehat{\mathbb{C}}}^{\pm}(\mathcal{L}^{\pm}(\mathbb{H}_M), \mathcal{L}^{\pm}(\mathbb{C})) \le \eta/5$, $\Gamma_{\mathbb{H}_M} = \Gamma_{\mathbb{C}}$ on $C_{c,0}^\infty(K)$, and
\[
\Bigl\|\phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C}))
  - \phi(\mathcal{L}(\mathbb{H}_M))\Bigr\|_{H^{-1-\nu}_0(K)}
  = \|g_M\|_{H^{-1-\nu}_0(K)}
  \le \frac{C_{K, \nu}(r_0 + 1)}{M}
  \;\xrightarrow{M \to \infty}\; 0. \tag{5.4}
\]
On every fixed ball $K = B(0, r_0)$, sending $M \to \infty$ yields
\[
\begin{aligned}
\Bigl(\mathcal{L}^{\pm}(\mathbb{H}_M),\;
  &\Gamma_{\mathbb{H}_M}\big|_{C_{c,0}^\infty(K)},\;
  \phi(\mathcal{L}(\mathbb{H}_M))\big|_{C_{c,0}^\infty(K)}\Bigr) \\
  &\;\Longrightarrow\;
  \Bigl(\mathcal{L}^{\pm}(\mathbb{C}),\;
  \Gamma_{\mathbb{C}}\big|_{C_{c,0}^\infty(K)},\;
  \phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C}))
    \big|_{C_{c,0}^\infty(K)}\Bigr)
\end{aligned}
\]
in $\mathcal{C}^{\pm}(\widehat{\mathbb{C}}) \times (H^{-1-\nu}_0(K))^2$.

\emph{Shifted half-plane discrete coupling, uniform drift bound, and stationarity elimination.} Fix $r_0 > 0$, $K = B(0, r_0)$, and $\eta \in (0, 1)$. Using Lemma 2.2(2) we pick $R_1 > 2 r_1$ so that the limsup of the crossing probability is at most $\eta/10$, with parameters
\[
r_1 := \max(2 r_0,\, 10/\eta),
\qquad
M \ge \max\bigl(4 r_0,\, M_0(\eta/8) \cdot 2 R_1\bigr).
\]
For all small $\delta$, the discrete coupling event $\mathcal{E}_1 \cap \mathcal{E}_2$ from the proof of Theorem~2 holds with probability at least $1 - \eta/4$. Whenever it occurs, all loops hitting $B(0, r_1) \supset K$ remain inside $B(0, R_1) \subset B(0, 2 R_1)$ and carry identical signs in $\mathcal{L}_\delta^{\pm}(\mathbb{C})$ and $\mathcal{L}_\delta^{\pm}(\mathbb{H}_{s(M, \delta)})$. Any loop missing $K$ contributes only a constant on $K$, which integrates to zero against $\varphi \in C_{c,0}^\infty(K)$. Thus on $\mathcal{E}_1 \cap \mathcal{E}_2$ the pathwise identities in $H^{-1-\nu}_0(K)$ hold:
\[
\begin{aligned}
\widetilde{h}_\delta(\mathbb{C})\big|_{C_{c,0}^\infty(K)}
  &= \widetilde{h}_\delta(\mathbb{H}_{s(M, \delta)})
    \big|_{C_{c,0}^\infty(K)},\\
\phi_\delta^{\mathrm{rel}}(\mathbb{C})\big|_{C_{c,0}^\infty(K)}
  &= \phi_\delta(\mathbb{H}_{s(M, \delta)})\big|_{C_{c,0}^\infty(K)}
    + d_{\delta, M}\big|_{C_{c,0}^\infty(K)},
\end{aligned} \tag{5.5}
\]
where $d_{\delta, M}(x) := \mathbb{E}_{\mathbb{H}_{s(M, \delta)}}[N_\delta(x)] - \mathbb{E}_{\mathbb{H}_{s(M, \delta)}}[N_\delta(0)]$.

Here we rescale $\mathbb{H}_{s(M, \delta), \delta} + i\, s(M, \delta) = \mathbb{H}_\delta$ by $1/s(M, \delta)$ and put $\delta' := \delta / s(M, \delta)$. Since $s(M, \delta) \ge M$, if $|x| \le M/4$ then $i + x / s(M, \delta)$ lies in $\overline{B(i, 1/4)} \subset \mathbb{H}$. By \cite[eq. (2.3) and Lemma 2.8]{BI25} on $\overline{B(i, 1/4)} \subset \mathbb{H}$, uniformly for $|x| \le M/4$ and $\delta' \in (0, 1/10)$,
\[
\mathbb{E}_{\mathbb{H}_{\delta'}}
  \bigl[N_{\delta'}(i + x / s(M, \delta))\bigr]
  = \frac{1}{\pi^2}\log\frac{1}{\delta'} + O(1).
\]
Subtracting the values at $x$ and $0$ cancels $\pi^{-2}\log(1/\delta')$. There is therefore a universal constant $C_0 < \infty$, independent of $\delta$ and $M$, such that
\[
\sup_{|x| \le M / 4} \bigl|d_{\delta, M}(x)\bigr| \;\le\; C_0
  \qquad \bigl(M \ge 4 r_0,\; \delta \in (0, M/10)\bigr). \tag{5.6}
\]
Let $\delta_n \downarrow 0$ be any mesh sequence. Outside $B(0, M/4)$ we extend $d_{\delta, M}$ by $0$, so $\|d_{\delta, M}\|_{L^\infty(\mathbb{C})} \le C_0$ on $\mathbb{C}$. Fix $M > 4 r_0$ and shift the unshifted half-plane triple of Theorem 4(1) downward by $s(M, \delta) \to M$. Next we combine continuity of translations on compactly supported windows $K \Subset K' \Subset \mathbb{H}_M$ with tightness in $H^{-1-\nu/2}(K')$ from Part 1 at exponent $\nu/2$ on a buffered translated window. As $\delta \downarrow 0$, this yields
\[
\begin{aligned}
\Bigl(\mathcal{L}_\delta^{\pm}(\mathbb{H}_{s(M, \delta)}),\;
  &\widetilde{h}_\delta(\mathbb{H}_{s(M, \delta)})
    \big|_{C_{c,0}^\infty(K)},\;
  \phi_\delta(\mathbb{H}_{s(M, \delta)})
    \big|_{C_{c,0}^\infty(K)}\Bigr) \\
  &\;\Longrightarrow\;
  \Bigl(\mathcal{L}^{\pm}(\mathbb{H}_M),\;
  \Gamma_{\mathbb{H}_M}\big|_{C_{c,0}^\infty(K)},\;
  \phi(\mathcal{L}(\mathbb{H}_M))
    \big|_{C_{c,0}^\infty(K)}\Bigr).
\end{aligned}
\]
On growing balls $K_k = B(0, r_k)$ with $r_k \uparrow \infty$, we combine this fixed-$M$ limit with the continuum $M \to \infty$ limit and the discrete coupling (5.5). In diagonal blocks we pick a slowly diverging sequence $M_n \to \infty$. Specifically, we hold $M^{(k)}$ fixed until both the fixed-$M^{(k)}$ weak distance to the continuum $M^{(k)}$-limit and the coupling failure probability on $K_k$ are below $2^{-k}$. Passing to a subsequence gives two properties at once:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item for every fixed ball $K = B(0, r_0)$, all coupling errors in (5.5) vanish and
\[
\begin{aligned}
\Bigl(\mathcal{L}_{\delta_n}^{\pm}(\mathbb{H}_{s(M_n, \delta_n)}),\;
  &\widetilde{h}_{\delta_n}(\mathbb{H}_{s(M_n, \delta_n)})
    \big|_{C_{c,0}^\infty(K)},\;
  \phi_{\delta_n}(\mathbb{H}_{s(M_n, \delta_n)})
    \big|_{C_{c,0}^\infty(K)}\Bigr) \\
  &\;\Longrightarrow\;
  \Bigl(\mathcal{L}^{\pm}(\mathbb{C}),\;
  \Gamma_{\mathbb{C}}\big|_{C_{c,0}^\infty(K)},\;
  \phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C}))
    \big|_{C_{c,0}^\infty(K)}\Bigr);
\end{aligned}
\]
\item $d_{\delta_n, M_n}$ converges weak-$^*$ in $L^\infty(\mathbb{C})$ to a deterministic function $d \in L^\infty(\mathbb{C})$ with $\|d\|_{L^\infty(\mathbb{C})} \le C_0$, and strongly in $H^{-1-\nu}_0(K)$ for every ball $K$ by Rellich--Kondrachov compactness of $L^2(K) \hookrightarrow H^{-1-\nu}(K)$.
\end{itemize}
By (5.5), along this subsequence we have in $\mathcal{C}^{\pm}(\widehat{\mathbb{C}}) \times (H^{-1-\nu}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R})^2$:
\[
\bigl(\mathcal{L}_{\delta_n}^{\pm}(\mathbb{C}),\;
  \widetilde{h}_{\delta_n}(\mathbb{C}),\;
  \phi_{\delta_n}^{\mathrm{rel}}(\mathbb{C})\bigr)
  \;\Longrightarrow\;
  \bigl(\mathcal{L}^{\pm}(\mathbb{C}),\;
  \Gamma_{\mathbb{C}},\;
  \phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C})) + d\bigr). \tag{5.7}
\]
Here we fix $w \in \mathbb{C}$ and approximate it by even lattice shifts $w_n \in 2\delta_n\mathbb{Z}^2$. By translation invariance of the maximal-entropy double-dimer measure under $w_n$ and basepoint independence of $\langle \phi_{\delta_n}^{\mathrm{rel}}(\mathbb{C}), \varphi\rangle$ for $\varphi \in C_{c,0}^\infty(\mathbb{C})$, the law of $\phi_{\delta_n}^{\mathrm{rel}}(\mathbb{C})$ is invariant under $\tau_{w_n}$. When we pass to the limit in (5.7), we see that $\phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C})) + d$ is $\tau_w$-invariant in law.

From the first step, $\phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C}))$ is already $\tau_w$-invariant in law. For any $\varphi \in C_{c,0}^\infty(\mathbb{C})$ we set $X := \langle \phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C})), \varphi\rangle + \langle d, \varphi\rangle$, so stationarity gives
\[
X \;\stackrel{d}{=}\; X + \langle \tau_w d - d, \varphi\rangle.
\]
If we compare characteristic functions in a neighborhood of $t = 0$ where $\mathbb{E}[e^{itX}] \neq 0$, we deduce that $\langle \tau_w d - d, \varphi\rangle = 0$ for every $\varphi \in C_{c,0}^\infty(\mathbb{C})$, hence $\tau_w d - d = c(w)$ almost everywhere for some constant $c(w) \in \mathbb{R}$. When we repeat the shift $m$ times we obtain
\[
\bigl|m\, c(w)\bigr|
  = \bigl\|\tau_{mw} d - d\bigr\|_{L^\infty(\mathbb{C})}
  \le 2 C_0
  \qquad (m \ge 1).
\]
Hence $c(w) = 0$ for all $w \in \mathbb{C}$, so $\tau_w d = d$ almost everywhere for every $w \in \mathbb{C}$. Thus $d$ is constant almost everywhere and vanishes in $H^{-1-\nu}_{\mathrm{loc}}(\mathbb{C})/\mathbb{R}$. Since every mesh sequence $\delta_n \downarrow 0$ has a further subsequence converging to $(\mathcal{L}^{\pm}(\mathbb{C}), \Gamma_{\mathbb{C}}, \phi^{\mathrm{rel}}(\mathcal{L}(\mathbb{C})))$, the full mesh limit holds.
\end{proof}

\begin{proof}[Proof of Theorem 4(3)--(4)]
\emph{Part 3.} We prove the two diameter-threshold claims first. On $\mathbb{H}$ with Euclidean diameters, suppose $\mathbb{P}(\exists\,\gamma \in \mathrm{CLE}_4(\mathbb{H}) : \operatorname{diam}(\gamma) = \varepsilon_0) = p > 0$ for some $\varepsilon_0 > 0$. By exact scale invariance $\mathrm{CLE}_4(\mathbb{H}) \stackrel{d}{=} a\,\mathrm{CLE}_4(\mathbb{H})$ and Fubini over $a \in [1, 2]$, we have
\[
\mathbb{E}\!\left[\int_1^2 \mathbf{1}\bigl\{\exists\,\gamma :
  \operatorname{diam}(\gamma) = a\varepsilon_0\bigr\}\,da\right]
  = p > 0.
\]
That is impossible since $\mathrm{CLE}_4(\mathbb{H})$ is almost surely countable, so its set of diameters has Lebesgue measure zero.

On $\mathbb{C}$ with spherical chordal diameters $\operatorname{diam}_{\widehat{\mathbb{C}}}(\gamma)$, we fix $\varepsilon \in (0, 2)$. Here we apply a random similarity $z \mapsto (z - a)/t$, where $(a, t)$ has a smooth compactly supported density on $\mathbb{C} \times (0, \infty)$ independent of $\mathrm{CLE}_4(\widehat{\mathbb{C}})$. By similarity invariance, Fubini, and countability of $\mathrm{CLE}_4(\widehat{\mathbb{C}})$, it is enough to check that for any fixed compact Jordan curve $\gamma \subset \mathbb{C}$, the level set
\[
L_\varepsilon(\gamma)
  := \bigl\{(a, t) \in \mathbb{C} \times (0, \infty) :
    \operatorname{diam}_{\widehat{\mathbb{C}}}
      \bigl((\gamma - a)/t\bigr) = \varepsilon\bigr\}
\]
has Lebesgue measure zero. Suppose $(a_0, t_0)$ is a Lebesgue density point of $L_\varepsilon(\gamma)$. Then we choose $z_1 \neq z_2 \in \gamma$ attaining the maximum chordal distance $\varepsilon$ for $w_j(a, t) := (z_j - a)/t$, and we set
\[
f(a, t)
  := d_{\widehat{\mathbb{C}}}\bigl(w_1(a, t), w_2(a, t)\bigr)^2
  = \frac{4 |z_1 - z_2|^2 t^2}
    {(t^2 + |z_1 - a|^2)(t^2 + |z_2 - a|^2)}.
\]
Then $f$ is smooth and satisfies $f(a, t) \le \varepsilon^2$ on $L_\varepsilon(\gamma)$ with equality at $(a_0, t_0)$. A nonzero gradient would rule out an open cone at $(a_0, t_0)$ and contradict density, so $\nabla_{(a, t)} f(a_0, t_0) = 0$. From $\partial_t \log f = 0$ we obtain $|w_1||w_2| = 1$, and from $\nabla_a \log f = 0$ we find
\[
\frac{w_1}{1 + |w_1|^2} + \frac{w_2}{1 + |w_2|^2} = 0.
\]
Hence $w_2 = -1/\overline{w_1}$. The points $w_1$ and $w_2$ are therefore antipodal on $\widehat{\mathbb{C}}$, so $\varepsilon = d_{\widehat{\mathbb{C}}}(w_1, w_2) = 2$, which contradicts $\varepsilon \in (0, 2)$. Thus no $\varepsilon \in (0, 2)$ is an atom for $\operatorname{diam}_{\widehat{\mathbb{C}}}$. At the strict threshold $\varepsilon = 2$, whether or not $2$ is an atom, we already have
\[
\bigl\{\gamma \in \mathcal{L}(\mathbb{C}) :
  \operatorname{diam}_{\widehat{\mathbb{C}}}(\gamma) > 2\bigr\}
  = \emptyset,
\]
which settles the spherical case $\varepsilon \ge 2$.

Here we fix any remaining $\varepsilon > 0$ outside the at most countable set of diameter atoms, a trace continuity compact $K \Subset \Omega$, a continuous weight $\psi \in C_c(\Omega)$ supported in a filled continuity open set $W \Subset \Omega$, and a finite tuple $z_1, \dots, z_r \in \Omega$. For $\mathcal{L}$ we work on the full-probability event where all loops are pairwise disjoint simple Jordan curves, no loop touches $K$ unless it meets $\operatorname{int}(K)$, and no loop's filled interior touches $\partial W$ unless it meets $W$. On this same event no loop $\gamma \in \mathcal{L}$ hits $\infty$ on $\mathbb{C}$, and every loop satisfies
\[
\operatorname{diam}(\gamma) \neq \varepsilon,
\qquad
|\gamma| = 0,
\qquad
\gamma \cap \{z_1, \dots, z_r\} = \emptyset.
\]
Only finitely many loops of $\mathcal{L}$ enter any of the three selected subcollections. On $\mathbb{H}$, a loop whose fill meets $K$, $\overline{W}$, or $\{z_1, \dots, z_r\}$ and whose Euclidean diameter exceeds $\varepsilon$ has disk diameter at least $c > 0$, by convexity of its disk-image hull as in Theorem 4(1). On $\mathbb{C}$, spherical macroscopic finiteness yields
\[
\#\bigl\{\gamma \in \mathcal{L}(\mathbb{C}) :
  \operatorname{diam}_{\widehat{\mathbb{C}}}(\gamma) > \varepsilon\bigr\}
  < \infty.
\]

In the joint Skorokhod realization of Parts 1 and 2 we use disk convergence on $\mathbb{H}$ and spherical convergence on $\mathbb{C}$. On bounded $\Omega$ we pass from any subsequence to a further almost surely convergent one. Here we use the Euclidean convergence in probability on a larger filled window containing a neighborhood of $K \cup \overline{W} \cup \{z_1, \dots, z_r\}$ that we established in the proof of Theorem~4(1) above. Along these realizations, near-optimal partial matchings pair up the finite subcollections bijectively.

Contact with $K$ stabilizes by trace continuity of $K$, fill contact with $\overline{W}$ stabilizes by filled continuity of $W$ with zero entries kept in the $\psi$-weighted multiset, and enclosure stabilizes by winding stability, so that
\[
f_{\delta_k}(z_j) \longrightarrow z_j
  \quad (1 \le j \le r),
\qquad
\mathbf{1}_{\operatorname{int}(\gamma_k)}(z)
  \longrightarrow \mathbf{1}_{\operatorname{int}(\gamma)}(z)
  \quad (z \notin \gamma).
\]
On $\mathbb{C}$ the finitely many matched limiting loops do not hit $\infty$, so they and their approximants lie inside a common planar ball $B(0, R_*)$ for all large $k$. By dominated convergence, absolute winding, and $|\gamma| = 0$ we get
\[
\begin{aligned}
\operatorname{Area}\bigl(\operatorname{int}(\gamma_k)\bigr)
  &= \int_{B(0, R_*)} \mathbf{1}_{\operatorname{int}(\gamma_k)}(z)\,dz
  \;\longrightarrow\;
  \operatorname{Area}\bigl(\operatorname{int}(\gamma)\bigr),\\
\int_{\operatorname{int}(\gamma_k)} \psi
  &\;\longrightarrow\; \int_{\operatorname{int}(\gamma)} \psi.
\end{aligned}
\]
By the subsequence criterion all three functionals converge jointly with the curve and field coordinates, which finishes Part 3.

\emph{Part 4.} Conformal invariance of $(\mathcal{L}^{\pm}, \Gamma_\Omega, \phi(\mathcal{L}))$ follows from \cite{SW12}, Lemma 4.1(1), and \cite[Theorem 1.1]{MWW15}. Here we condition on all loops and signs of generations $1, \dots, n$. By \cite[Section 1.2 and recursive $M = 1$ uniqueness in Proposition 1]{ASW19} we have both the nested continuum domain Markov property for signed descendant loops strictly inside distinct generation-$n$ interiors with $(\Gamma_\Omega - h_n)|_U$ and the mutual measurability $\sigma(\mathcal{L}^{\pm}) = \sigma(\Gamma_\Omega)$. When we combine these facts with \cite[Theorem 1.1]{MWW15} and \cite[Proposition 4.2]{BI25}, we deduce
\[
\sigma\bigl(\phi(\mathcal{L})\bigr)
  \subseteq \sigma(\mathcal{L})
  \subsetneq \sigma(\mathcal{L}^{\pm})
  = \sigma(\Gamma_\Omega).
\]
The inclusion $\sigma(\mathcal{L}) \subsetneq \sigma(\Gamma_\Omega)$ is strict since $\sigma(\mathcal{L}^{\pm})$ contains the independent fair sign of a measurably selected loop of $\mathcal{L}$, such as the outermost loop surrounding a fixed interior point.
\end{proof}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\begingroup
\raggedright

\endgroup

\end{document}